\documentclass[reqno, 10pt]{amsart}

\usepackage{amsmath,amssymb,amsthm,amsfonts,mathrsfs}
\usepackage{fullpage}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{makecell}
\usepackage{listings}
\usepackage{bbm}

\definecolor{codegreen}{rgb}{0,0.6,0}
\definecolor{codegray}{rgb}{0.5,0.5,0.5}
\definecolor{codepurple}{rgb}{0.58,0,0.82}
\definecolor{backcolour}{rgb}{0.95,0.95,0.92}

\lstdefinestyle{mystyle}{
  backgroundcolor=\color{backcolour},   commentstyle=\color{codegreen},
  keywordstyle=\color{magenta},
  numberstyle=\tiny\color{codegray},
  stringstyle=\color{codepurple},
  basicstyle=\ttfamily\footnotesize,
  breakatwhitespace=false,         
  breaklines=true,                 
  captionpos=b,                    
  keepspaces=true,                 
  numbers=left,                    
  numbersep=5pt,                  
  showspaces=false,                
  showstringspaces=false,
  showtabs=false,                  
  tabsize=2
}

\usepackage{listings}
\usepackage[colorlinks=true,
linkcolor=violet,
anchorcolor=blue,
citecolor=violet
]{hyperref}
\allowdisplaybreaks 

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{conjecture*}{Conjecture}
\newtheorem*{theorem*}{Theorem}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem*{remark*}{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\cC}{\mathcal{C}}

\newcommand{\cE}{\mathcal{E}}

\newcommand{\cS}{\mathcal{S}}

\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cU}{\mathcal{U}}

\newcommand{\ov}[1]{\overline{#1}}

\newcommand{\dd}{\mathrm{d}}

\newcommand{\wh}[1]{\widehat{#1}}

\newcommand{\pmat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\newcommand{\spmat}[1]{\left(\begin{smallmatrix}#1\end{smallmatrix}\right)}

\usepackage{colonequals}
\author{\textbf{Runbo Li}}
\address{Department of Mathematics, Imperial College London, London SW7 2AZ, UK}
\email{runbo.li26@imperial.ac.uk, runbo.li.carey@gmail.com}

\makeatletter
\@namedef{subjclassname@2020}{\textup{}2020 Mathematics Subject Classification}
\makeatother

\title[]{Bombieri--Vinogradov up to $1/2 + 2^{-2^{319}}$ with fixed residue classes}

\begin{document}

\begin{abstract}
For fixed $a \neq 0$, we prove that
$$
\sum_{\substack{q \leqslant x^{1/2 + 2^{-2^{319}}} \\ (q, a) = 1}} \left| \pi(x; q, a) - \frac{\pi(x)}{\varphi(q)} \right| \ll \frac{x}{(\log x)^A}.
$$
Very recently, Pouly proved such an estimate with the level $x^{1/2 + \eta}$ for some unspecified $\eta > 0$. We give a complete account of Pouly's argument, in which we correct a counting step in the amplification, and we keep track of all the exponents. The size of the exponent is governed by the bilinear estimate of Pei for Gowers averages of order seven, whose saving exponent we bound explicitly.
\end{abstract}

\maketitle

\tableofcontents

\newpage
\section{Introduction}

\subsection{Background}
For coprime integers $a$ and $q > 1$, let $\pi(x; q, a)$ denote the number of primes $p \leqslant x$ with $p \equiv a \pmod q$. The famous Bombieri--Vinogradov theorem \cite{BombieriBV} \cite{VinogradovBV} states that for every $A > 0$ there is $B = B(A)$ such that
\begin{equation}\label{eq:BV}
\sum_{q \leqslant x^{1/2} (\log x)^{-B} } \max_{(a, q) = 1} \left| \pi(x; q, a) - \frac{\pi(x)}{\varphi(q)} \right| \ll \frac{x}{(\log x)^A}.
\end{equation}
The Elliott--Halberstam conjecture \cite{ElliottHalberstam} predicts that the range of summation may be extended to $q \leqslant x^{1 - \varepsilon}$, but no estimate of the strength of \eqref{eq:BV} is known with $x^{1/2}$ replaced by $x^{1/2 + \delta}$ for any $\delta > 0$.

Beginning with the work of Fouvry and Iwaniec \cite{FouvryIwaniec} \cite{FouvryA1} and of Bombieri, Friedlander and Iwaniec \cite{BFI} \cite{BFI2} \cite{BFI3}, one has nevertheless been able to go beyond $x^{1/2}$ for a fixed non-zero residue class $a$, provided that the absolute values in \eqref{eq:BV} are replaced by weights with suitable factorization properties, or that the moduli are restricted. For example, Maynard \cite{MaynardLargeModuliI} proved that the primes are equidistributed in a fixed residue class on average over all moduli of size $x^{1/2 + \delta}$ which have a conveniently sized factor, and we refer to \cite{MaynardLargeModuliI} \cite{LRBMultilinear1} for further results and references.

Very recently, Pouly \cite{Pouly} improved the Bombieri--Vinogradov theorem with fixed residue classes, without any restriction on the factorization of the moduli, by showing that there exists an $\eta > 0$ such that for fixed $a \neq 0$,
$$
\sum_{\substack{q \leqslant x^{1/2 + \eta} \\ (q, a) = 1}} \left| \pi(x; q, a) - \frac{\pi(x)}{\varphi(q)} \right| \ll \frac{x}{(\log x)^A}.
$$
The value of $\eta$ is not specified in \cite{Pouly}.

\subsection{Main Results}
The main purpose of this paper is to prove the following explicit version of Pouly's theorem.
\begin{theorem}\label{thm:main}
Let $a$ be a fixed non-zero integer and let $A > 0$. Then,
$$
\sum_{\substack{q \leqslant x^{1/2 + 2^{-2^{319}}} \\ (q, a) = 1}} \left| \pi(x; q, a) - \frac{\pi(x)}{\varphi(q)} \right| \ll_{a, A} \frac{x}{(\log x)^A}.
$$
\end{theorem}
\begin{remark*}
The proof in Section~\ref{sec:primes} gives the stronger estimate
$$
\sum_{\substack{q \leqslant x^{1/2 + 2^{-2^{319}}} \\ (q, a) = 1}} \max_{2 \leqslant y \leqslant x} \left| \pi(y; q, a) - \frac{\pi(y)}{\varphi(q)} \right| \ll_{a, A} \frac{x}{(\log x)^A},
$$
and the same bound holds with $\psi(y; q, a) - y/\varphi(q)$ in place of $\pi(y; q, a) - \pi(y)/\varphi(q)$. The implied constants are ineffective, because we use the Siegel--Walfisz theorem.
\end{remark*}

The main arithmetic input is an estimate for the product of three sequences in a short list of residue classes, in which two of the sequences are grouped into a convolution and the moduli are slightly larger than the square root of the length. To state it, we need some notation. For $q \geqslant 1$, a residue $b \pmod q$ with $(b, q) = 1$ and $W \geqslant 1$, we put
$$
P_{q, W}(l; b) := \frac{1}{\varphi(q)} \sum_{\substack{\chi (\operatorname{mod} q) \\ \operatorname{cond}(\chi) \leqslant W}} \ov{\chi(b)} \chi(l),
$$
where $\operatorname{cond}(\chi)$ denotes the conductor of $\chi$. All characters vanish at integers which are not coprime to their modulus, so that $P_{q, 1}(l; b) = \mathbbm{1}_{(l, q) = 1}/\varphi(q)$. For $R \geqslant 1$ let
$$
\mathcal{R}_q(R) := \left\{ a \ov{c} (\operatorname{mod} q) : 1 \leqslant |a| \leqslant R, \ 1 \leqslant c \leqslant R, \ (a c, q) = 1 \right\}.
$$
Fix a finite set $\cE$ of triples of integers. We denote by $\cJ$ the family of all sets of triples $(u, v, n)$ of positive integers which are obtained by restricting each monomial $u^i v^j n^k$, $(i, j, k) \in \cE$, to an arbitrary interval, with either convention at each endpoint. In particular, we can restrict $u v$ or $u v n$ to intervals, and these intervals may depend on the modulus $q$.

\begin{theorem}[Central estimate]\label{thm:central}
Let $0 < \gamma < 1/2$. There exist $\nu, \omega, \kappa, \sigma > 0$ depending only on $\gamma$ with the following property. Let $U, V, N \geqslant 1$, put $M = U V$, $Y = \sqrt{M N}$ and $W = M^{\omega}$, and suppose that
\begin{equation}\label{eq:centralrange}
\min(U, V) \geqslant M^{\gamma}, \qquad Y^{1 - \nu} \leqslant M, N \leqslant Y^{1 + \nu}.
\end{equation}
Let $\alpha_u, \beta_v, \xi_n$ be $1$-bounded complex sequences supported on $u \sim U$, $v \sim V$ and $n \sim N$ respectively. Then
\begin{equation}\label{eq:central}
\sum_{q \leqslant Y^{1 + \nu}} \max_{\substack{b \in \mathcal{R}_q(Y^{\kappa}) \\ \mathcal{I} \in \cJ}} \left| \sum_{(u, v, n) \in \mathcal{I}} \alpha_u \beta_v \xi_n \left(\mathbbm{1}_{u v n \equiv b (\operatorname{mod} q)} - P_{q, W}(u v n; b) \right) \right| \ll_{\gamma, \cE} Y^{2 - \sigma}.
\end{equation}
Moreover, for $\gamma = 1/5$ one may take $\nu = 2^{7 - 2^{319}}$.
\end{theorem}

The projection $P_{q, W}$ cannot be replaced by the coprime average for arbitrary coefficients. For instance, a fixed non-principal character of small conductor on each of $u$, $v$ and $n$ can have a constant product on the residue class. For sequences which satisfy a Siegel--Walfisz condition the projection can be removed. We say that a complex sequence $(\alpha_n)$ supported on $n \sim N$ satisfies the \textit{Siegel--Walfisz condition} if there is a constant $B_0 > 0$ such that for every interval $\mathcal{I} \subseteq (N, 2N]$, every $d, k \geqslant 1$, $(b, k) = 1$ and every $A > 1$ we have
\begin{equation}\label{eq:SW}
\left|\sum_{\substack{n \in \mathcal{I} \\ n \equiv b (\operatorname{mod} k) \\ (n, d) = 1 }} \alpha_n - \frac{1}{\varphi(k)} \sum_{\substack{n \in \mathcal{I} \\ (n, d k) = 1}} \alpha_n \right| \ll_A \frac{N \tau(d)^{B_0}}{(\log N)^A}.
\end{equation}
\begin{corollary}\label{cor:SW}
Let the notation and the assumptions be as in Theorem~\ref{thm:central}, except that $\alpha_u, \beta_v, \xi_n$ are now complex sequences with $|\alpha_u| \leqslant \tau(u)^{B_0}$, $|\beta_v| \leqslant \tau(v)^{B_0}$ and $|\xi_n| \leqslant \tau(n)^{B_0}$. Suppose that one of these three sequences satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then for every $A > 0$, we have
$$
\sum_{q \leqslant Y^{1 + \nu}} \max_{\substack{b \in \mathcal{R}_q(Y^{\kappa}) \\ \mathcal{I} \in \cJ}} \left| \sum_{(u, v, n) \in \mathcal{I}} \alpha_u \beta_v \xi_n \left(\mathbbm{1}_{u v n \equiv b (\operatorname{mod} q)} - \frac{\mathbbm{1}_{(u v n, q) = 1}}{\varphi(q)} \right) \right| \ll \frac{Y^2}{(\log Y)^A},
$$
where the implied constant depends on $\gamma$, $\cE$, $B_0$, $A$ and the constants in \eqref{eq:SW}.
\end{corollary}

\subsection{The explicit exponent}
Our proofs of Theorems~\ref{thm:main} and \ref{thm:central} follow the argument of Pouly \cite{Pouly}, and we give all the details. One counting step in the amplification argument of \cite{Pouly} has to be corrected: if the direction of one of the linear forms which arise after the third application of Cauchy--Schwarz inequality is prescribed, then one of the variables of the second copy is not determined, and the multiplicity is larger by a small power of the amplification length than stated in \cite{Pouly}. This is Lemma~\ref{lem:recur} below. The correction does not affect the final power saving.

The exponent $2^{-2^{319}}$ comes from the induction on the order of the Gowers norm in Section~\ref{sec:uniformity}. At the order $s$, this induction uses the bilinear estimate of Pei [\cite{Pei}, Theorem 1.2], whose saving is $X^{-\varepsilon_{s - 2}/2^s}$ in the notation of \cite{Pei}. Pei showed that
$$
2^{-s} \varepsilon_{s - 2} \geqslant 2^{-2^{2^{s + 3}}} \min(c, \gamma),
$$
where $X^{-c}$ is the bound for the Gowers norm of order $s - 1$ which is assumed (see [\cite{Pei}, Corollary C.1]). We need the order $s = 7$, and this bound would lead to the exponent $2^{-2^{1025}}$. In Appendix~\ref{app:explicit} we bound the parameters in [\cite{Pei}, Appendix C] more closely, and we find that the bound $2^{-2^{1025}}$ may be replaced by $2^{-2^{319}}$. All other losses in the argument are polynomial, and they only affect the exponent by bounded factors. We have made no attempt to optimise the exponent.

\subsection*{Notation}
Throughout this paper, we always suppose that $x$ and $Y$ are sufficiently large real numbers, $a$ is a fixed non-zero integer and $\varepsilon$ is a sufficiently small positive real number. We use both Landau and Vinogradov notations, and the notation $A \ll x^{o(1)} B$ means that $A \ll_{\epsilon} x^{\epsilon} B$ for every fixed $\epsilon > 0$. We write $e(t) := \exp(2 \pi i t)$, $e_q(t) := e(t/q)$, and $n \sim N$ for $N < n \leqslant 2N$. As usual, $\tau$, $\varphi$, $\mu$ denote the divisor function, Euler's totient function and the M\"obius function, $P^{-}(n)$ denotes the least prime factor of $n$ (with $P^{-}(1) = \infty$), and $(m,n)$, $[m,n]$ denote the greatest common divisor and the least common multiple. If $(n,c)=1$, then $\ov{n}$ denotes an inverse of $n$ modulo $c$; for complex numbers a bar denotes complex conjugation, and $\cC$ denotes the operator of complex conjugation. A sequence is called \textit{$1$-bounded} if all its terms have modulus at most $1$. For a real number $\theta$, $\|\theta\|$ denotes the distance from $\theta$ to the nearest integer. For a finite abelian group $G$ and $f : G \to \C$ we write $\E_{x \in G} f(x) := |G|^{-1} \sum_{x \in G} f(x)$. For a prime $p$ we identify an integer function supported on $(-p/2, p/2)$ with a function on $\F_p$, by means of the centred representatives, and for $f : \F_p \to \C$ we put
$$
\wh{f}(\xi) := \E_{x \in \F_p} f(x) e_p(-\xi x).
$$
For $f$ supported on the integers we also write $\wh{f}(\theta) := \sum_{n} f(n) e(-n \theta)$ for $\theta \in \R/\Z$; the meaning will always be clear from the context.

\section{Outline}\label{sec:outline}
\subsection{Paper structure}
Preliminary lemmas, including the bilinear estimate of Pei with its explicit exponent, are collected in Section~\ref{sec:prelim}. Sections~\ref{sec:amplification}--\ref{sec:periodic} contain the proof of Theorem~\ref{thm:central} and Corollary~\ref{cor:SW}. In Section~\ref{sec:amplification} we prove a power saving for the count of $m n \equiv a \pmod q$ when the weight of $m$ has a small Gowers norm of order seven, assuming an estimate for sums over pairs of integer columns with a fixed determinant, which is proved in Section~\ref{sec:bases}. In Sections~\ref{sec:model}--\ref{sec:uniformity} we construct a model for a convolution and prove that the difference between the convolution and its model has a small Gowers norm of order seven. In Section~\ref{sec:periodic} we evaluate the contribution of the model. Sections~\ref{sec:selection}--\ref{sec:primes} contain the deduction of Theorem~\ref{thm:main}. Finally, in Appendix~\ref{app:explicit} we compute the exponent.

\subsection{The proof of Theorem \ref{thm:central}}
We describe the proof of Theorem~\ref{thm:central} in a simplified situation, ignoring coprimality conditions and factors $Y^{o(1)}$. Consider the sum
$$
\sum_{q \sim Q} \left| \sum_{m n \equiv a (\operatorname{mod} q)} F(m) \xi_n \right|, \qquad M = N = Q = Y,
$$
where $F$ is a $1$-bounded weight. For each $n$ there are $O(1)$ integers $m \sim M$ in the residue class $a \ov{n} \pmod q$, so the trivial bound is $Y^2$, and an interval count with an error of one for each $n$ would already exhaust the main term. Following Duke, Friedlander and Iwaniec \cite{DFI97}, we amplify the congruence by auxiliary primes $p$ of size $L = Y^{\lambda}$ and apply Cauchy--Schwarz inequality. Writing the two moduli as $g s$ and $g t$, we are led to the equation
$$
s p - t \ell = r n
$$
with two primes $p, \ell \sim L$ and a small integer $r$. A second application of Cauchy--Schwarz inequality, in which the prime $\ell$ is kept common to the two copies, gives two such equations. Each copy carries a pair of arguments of $F$, say $(m, m_2)$ and $(m', m'_2)$, and we obtain two integer columns $X = (m, m')^{t}$ and $B = (b, b')^{t}$ with
$$
\det(X, B) = a d, \qquad d = \frac{r' m - r m'}{s}.
$$
The common prime makes $d$ an integer of size at most $L^{1 + o(1)}$. The number of possible matrices $(X, B)$ is therefore of size $Y^2 L^2$, whereas the second square has $Y^2 L^3$ terms. This difference pays for a third application of Cauchy--Schwarz inequality, which removes $F(m) \ov{F(m')}$ and leaves four linear forms in the column $B$, namely the arguments $m_2$ and $m'_2$ of two different terms. After removing the terms in which two of these four forms are proportional, we are left with sums of the shape
$$
\sum_{\det(B, X) = D} W(B, X) \prod_{i = 1}^{4} f_i(\lambda_i(B))
$$
with a fixed small determinant $D$. Such sums are estimated in Section~\ref{sec:bases}: we average over a family of bounded changes of basis $g$ of rational matrices with denominator a prime $p_1 = Y^{\rho}$, correct the second column by a shear which keeps it integral, and remove it by Cauchy--Schwarz inequality. This leaves eight linear forms in one column, and the resulting average is bounded by the Gowers norm of order seven of $F$.

We then write the convolution $C = \alpha * \beta$ as $C = F + G$, where $G$ is a model built from Ramanujan sums of small modulus and a smooth cutoff in the logarithm of the variable. The model reproduces the large Fourier coefficients of $C$, and so $F = C - G$ has small Fourier coefficients. An induction on the order of the Gowers norm, based on the bilinear estimate of Pei \cite{Pei} for the convolution $C$ and on a bound for the mass of the multiplicative expansion of $G$, shows that $F$ has a small Gowers norm of order seven. The contribution of $F$ is then bounded by the above argument, while the contribution of $G$ is evaluated in Section~\ref{sec:periodic} by means of the bounds of Bettin and Chandee \cite{BettinChandee} for trilinear forms with Kloosterman fractions.

\section{Preliminary Lemmas}\label{sec:prelim}
In this section we collect the lemmas which will be used in later sections.

\subsection{Gowers norms}
Let $G$ be a finite abelian group and let $j \geqslant 1$. For $f : G \to \C$ we define
\begin{equation}\label{eq:gowers}
\|f\|_{U^j(G)}^{2^j} := \E_{x, h_1, \ldots, h_j \in G} \prod_{\omega \in \{0,1\}^j} \cC^{|\omega|} f(x + \omega \cdot h),
\end{equation}
where $|\omega| = \omega_1 + \cdots + \omega_j$ and $\omega \cdot h = \omega_1 h_1 + \cdots + \omega_j h_j$. Thus $\|f\|_{U^1(G)} = |\E_x f(x)|$. For $y \in G$ we put $\Delta_y f(x) := f(x + y) \ov{f(x)}$, and for $h = (h_1, \ldots, h_k)$ we write $\Delta_h := \Delta_{h_1} \cdots \Delta_{h_k}$. For a compactly supported bounded measurable function $f : \R \to \C$ we define $\|f\|_{U^j(\R)}$ by \eqref{eq:gowers}, with the average replaced by the integral with respect to Lebesgue measure.
\begin{lemma}\label{lem:gowersbasic}
Let $G$ be a finite abelian group, let $j \geqslant 1$ and let $f, f_{\omega} : G \to \C$.

$\operatorname{(i)}$. We have
$$
\left| \E_{x, h_1, \ldots, h_j \in G} \prod_{\omega \in \{0,1\}^j} \cC^{|\omega|} f_{\omega}(x + \omega \cdot h) \right| \leqslant \prod_{\omega \in \{0,1\}^j} \|f_{\omega}\|_{U^j(G)}.
$$
The same holds on $\R$.

$\operatorname{(ii)}$. We have $\|f\|_{U^j(G)} \leqslant \|f\|_{U^{j+1}(G)} \leqslant \max_x |f(x)|$.

$\operatorname{(iii)}$. If $j \geqslant 2$ and $\phi$ is a character of $G$, then $\|f \phi\|_{U^j(G)} = \|f\|_{U^j(G)}$. Consequently, if $g = \sum_{\phi} c_{\phi} \phi$, then $\|f g\|_{U^j(G)} \leqslant \|f\|_{U^j(G)} \sum_{\phi} |c_{\phi}|$.

$\operatorname{(iv)}$. We have $\E_{y \in G} \|\Delta_y f\|_{U^j(G)}^{2^j} = \|f\|_{U^{j+1}(G)}^{2^{j+1}}$.

$\operatorname{(v)}$. If $G = \F_p$, then $\|f\|_{U^2(\F_p)}^4 = \sum_{\xi \in \F_p} |\wh{f}(\xi)|^4$, and $\|f(c \cdot + e)\|_{U^j(\F_p)} = \|f\|_{U^j(\F_p)}$ for $c \in \F_p^{\times}$ and $e \in \F_p$.
\end{lemma}
\begin{proof}
These facts are standard. Part (i) is the Gowers--Cauchy--Schwarz inequality, which follows from $j$ applications of Cauchy--Schwarz inequality on pairs of opposite faces of the cube. Parts (ii), (iii) and (iv) follow directly from the definition \eqref{eq:gowers} and part (i), and part (v) follows from Parseval's identity and the definition.
\end{proof}

The following lemma is a form of the generalized von Neumann theorem.
\begin{lemma}\label{lem:vonNeumann}
Let $p$ be a prime, $k \geqslant 2$, and let $L_1, \ldots, L_k : \F_p^2 \to \F_p$ be pairwise linearly independent linear forms. Then for all $1$-bounded functions $f_1, \ldots, f_k$ on $\F_p$ we have
$$
\left| \E_{v \in \F_p^2} \prod_{i = 1}^{k} f_i(L_i(v)) \right| \leqslant \|f_1\|_{U^{k-1}(\F_p)}.
$$
\end{lemma}
\begin{proof}
For $k = 2$ the map $v \mapsto (L_1(v), L_2(v))$ is a bijection, so the average equals $\E f_1 \cdot \E f_2$, and the claim follows. Let $k \geqslant 3$, and choose $w \neq 0$ with $L_k(w) = 0$. Replacing $v$ by $v + t w$ and averaging over $t \in \F_p$, Cauchy--Schwarz inequality in $v$ gives
\begin{align}
\nonumber \left| \E_{v} \prod_{i = 1}^{k} f_i(L_i(v)) \right|^2 \leqslant&\ \E_{v} \left| \E_{t} \prod_{i = 1}^{k - 1} f_i(L_i(v) + t L_i(w)) \right|^2 \\
\nonumber =&\ \E_{y} \E_{v} \prod_{i = 1}^{k - 1} \Delta_{y L_i(w)} f_i(L_i(v)).
\end{align}
The forms $L_1, \ldots, L_{k-1}$ are pairwise independent, and $L_1(w) \neq 0$ since $L_1$ and $L_k$ are independent. By the induction hypothesis, H\"older's inequality and Lemma~\ref{lem:gowersbasic} (iv), (v), the last expression is
$$
\leqslant \E_{y} \|\Delta_{y L_1(w)} f_1\|_{U^{k-2}(\F_p)} \leqslant \left(\E_{y} \|\Delta_{y} f_1\|_{U^{k-2}(\F_p)}^{2^{k-2}}\right)^{1/2^{k-2}} = \|f_1\|_{U^{k-1}(\F_p)}^{2}.
$$
\end{proof}

\subsection{The bilinear estimate of Pei}
We now state the bilinear estimate of Pei with its explicit exponent. For $j \geqslant 1$ put
$$
\ell_j := 2^j, \qquad t_j := \binom{2^{\ell_j}}{2}, \qquad P_j := 2^{4^{\ell_j} - \ell_j - 1},
$$
and for $1 \leqslant k \leqslant t_j$ put
$$
S_k := \frac{k(k+1)}{2}, \qquad n_k := k (S_k + 2), \qquad J_k := \binom{k + 1}{2} (2k - 1)^2, \qquad \beta_k := \frac{1}{100 k (S_k + 1)(k + J_k)}
$$
and
\begin{equation}\label{eq:Gk}
G_k := \prod_{l = k}^{n_k - 1} \left( 2 + \binom{l}{k - 1} \right).
\end{equation}
Define $\rho_{t_j} := P_j$ and $\rho_{k - 1} := 3 \rho_k + 3$ for $k = t_j, \ldots, 1$. Starting with $D_0 := 0$, put for $1 \leqslant k \leqslant t_j$
$$
a_k := 2 \rho_k + \frac{3}{2} D_{k-1} + 4, \qquad L_k := 1 + 2^k G_k (\rho_k + a_k), \qquad D_k := 2 + k J_k L_k.
$$
Finally put
\begin{equation}\label{eq:Aj}
D_j^{*} := D_{t_j}, \qquad H_j := \max_{1 \leqslant k \leqslant t_j} \frac{L_k}{\beta_k}, \qquad A_j := \max\left(H_j,\ 3 D_j^{*} + 2 P_j + 5 \right).
\end{equation}
For $c > 0$ and $0 < \gamma \leqslant 1/2$ define
\begin{equation}\label{eq:Peieps}
\varepsilon_0(c, \gamma) := \min\left(3c, \frac{1}{4}\right), \qquad \varepsilon_j(c, \gamma) := \min\left(\frac{\gamma}{H_j},\ \frac{\varepsilon_{j-1}(c, \gamma)}{3 D_j^{*} + 2 P_j + 5}\right) \quad (j \geqslant 1).
\end{equation}

\begin{theorem}\label{thm:Pei} ([\cite{Pei}, Theorem 1.2 and Appendix C]).
Let $s \geqslant 3$ be an integer, $0 < \gamma \leqslant 1/2$ and $c > 0$, and put $\varepsilon := \varepsilon_{s-2}(c, \gamma)$. Let $X$ be large, let $p$ be a prime and let $M, N \geqslant 1$ satisfy
$$
X^{\gamma} \leqslant M \leqslant N, \qquad X^{1 - \varepsilon} \leqslant M N \leqslant X, \qquad X^{1 - \varepsilon} \leqslant p \leqslant X^{1 + \varepsilon}.
$$
Let $c_1, \ldots, c_s$ be distinct elements of $\F_p$, and let $f_1, \ldots, f_s$ be $1$-bounded functions on $\F_p$. Suppose that $\|f_i\|_{U^{s-1}(\F_p)} \leqslant X^{-c}$ for some $i$. Then for all $1$-bounded sequences $\alpha_m, \beta_n$ we have
$$
\frac{1}{M N} \sum_{m \sim M} \sum_{n \sim N} \alpha_m \beta_n \E_{x \in \F_p} \prod_{i = 1}^{s} f_i(x + c_i m n) \ll_{s, \gamma, c} X^{-\varepsilon/2^s}.
$$
Moreover, we have
\begin{equation}\label{eq:Peibound}
\frac{\varepsilon_{s-2}(c, \gamma)}{2^{s}} \geqslant \frac{\min(c, \gamma)}{2^{s + 3} \prod_{j = 1}^{s - 2} A_j}.
\end{equation}
\end{theorem}
\begin{proof}
The first assertion is [\cite{Pei}, Theorem 1.2], with the exponent $\varepsilon = \varepsilon_{s-2}(c, \gamma)$ defined in [\cite{Pei}, Appendix C]. The bound \eqref{eq:Peibound} is established in the proof of [\cite{Pei}, Corollary C.1]: by \eqref{eq:Peieps} we have $\varepsilon_j \geqslant A_j^{-1} \min(\gamma, \varepsilon_{j-1})$ for $j \geqslant 1$ and $\varepsilon_0 \geqslant \min(c, \gamma)/8$.
\end{proof}

\begin{lemma}\label{lem:PeiAj} ([\cite{Pei}, proof of Corollary C.1]).
For every $j \geqslant 1$ we have
$$
\log_2 A_j \leqslant \log_2 \left(1000 t_j^7\right) + 6 t_j + \sum_{k = 1}^{t_j} \left(7 + 5 \log_2 k + k + \log_2 G_k \right)
$$
and $\log_2 A_j \leqslant 2^{16 \cdot 2^j}$.
\end{lemma}
\begin{proof}
In the proof of [\cite{Pei}, Corollary C.1] it is shown that $\log_2 \rho_0 \leqslant 6 t_j$, that $\rho_0 + D_k \leqslant 128 k^5 2^k G_k (\rho_0 + D_{k-1})$ for $1 \leqslant k \leqslant t_j$, and that $A_j \leqslant 1000 t_j^7 (\rho_0 + D_{t_j})$. Taking logarithms gives the first inequality. The second inequality is proved there by means of the bound $\log_2 G_k \leqslant 400 k^4 \log_2(2k)$.
\end{proof}

\subsection{Exponential sums and the large sieve}
\begin{lemma}[Weil bound]\label{lem:weilchar} ([\cite{LidlNiederreiter}, Theorem 5.41]).
Let $\chi$ be a multiplicative character of order $m > 1$ of $\F_p$, and let $f \in \F_p[x]$ be a polynomial which is not of the form $c g^m$ with $c \in \F_p$ and $g \in \F_p[x]$. If $f$ has $d$ distinct roots in its splitting field, then
$$
\left| \sum_{x \in \F_p} \chi(f(x)) \right| \leqslant (d - 1) \sqrt{p}.
$$
\end{lemma}

\begin{lemma}[Kloosterman sums]\label{lem:kloosterman} ([\cite{IwaniecKowalski}, Corollary 11.12]).
For integers $h, k$ and $q \geqslant 1$ we have
$$
\left| \sum_{\substack{x (\operatorname{mod} q) \\ (x, q) = 1}} e_q(h x + k \ov{x}) \right| \leqslant \tau(q) (h, k, q)^{1/2} q^{1/2}.
$$
\end{lemma}

\begin{lemma}[Multiplicative large sieve]\label{lem:largesieve} ([\cite{IwaniecKowalski}, Theorem 7.13]).
For $D, N \geqslant 1$, an interval $\mathcal{I}$ of length $N$ and complex numbers $(a_n)_{n \in \mathcal{I}}$ we have
$$
\sum_{d \leqslant D} \frac{d}{\varphi(d)} \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} \left| \sum_{n \in \mathcal{I}} a_n \chi(n) \right|^2 \leqslant (D^2 + N) \sum_{n \in \mathcal{I}} |a_n|^2,
$$
where $\sideset{}{^{*}}\sum$ denotes a sum over primitive characters.
\end{lemma}

\begin{lemma}[Trilinear forms with Kloosterman fractions]\label{lem:BC} ([\cite{BettinChandee}, Theorem 1]).
Let $\vartheta \neq 0$ be an integer and $A, M, N \geqslant 1$. Let $\alpha_m, \beta_n, \nu_a$ be complex sequences supported on $[M/2, M]$, $[N/2, N]$ and $[A/2, A]$ respectively. Then for every $\epsilon > 0$,
\begin{align}
\nonumber \sum_{a} \sum_{\substack{m, n \\ (m, n) = 1}} \alpha_m \beta_n \nu_a e\left(\vartheta \frac{a \ov{m}}{n} \right) \ll_{\epsilon} &\ \|\alpha\|_2 \|\beta\|_2 \|\nu\|_2 \left(1 + \frac{|\vartheta| A}{M N}\right)^{1/2} \\
\nonumber &\ \times \left((A M N)^{7/20 + \epsilon} (M + N)^{1/4} + (A M N)^{3/8 + \epsilon} (A N + A M)^{1/8} \right),
\end{align}
where $\ov{m}$ denotes the inverse of $m$ modulo $n$.
\end{lemma}

For a positive integer $m$ and an integer $t$ with $(t, m) = 1$, we write
$$
\operatorname{Kl}_3(t; m) := \frac{1}{m} \sum_{\substack{b_1, b_2, b_3 (\operatorname{mod} m) \\ b_1 b_2 b_3 \equiv t (\operatorname{mod} m)}} e_m(b_1 + b_2 + b_3).
$$
\begin{lemma}[Hyper-Kloosterman sums]\label{lem:Kl3} ([\cite{MaynardLargeModuliI}, Lemmas 20.1 and 20.2]).
Let $m$ be square-free and $(t, m) = 1$.

$\operatorname{(i)}$. We have $|\operatorname{Kl}_3(t; m)| \leqslant 3^{\omega(m)}$.

$\operatorname{(ii)}$. Let $J \geqslant 1$ and let $\Phi$ be a fixed smooth function supported in a compact subinterval of $(0, \infty)$. Then for integers $k \neq k'$ with $(k k', m) = 1$ we have
$$
\sum_{(l, m) = 1} \Phi\left(\frac{l}{J}\right) \operatorname{Kl}_3(t l k; m) \ov{\operatorname{Kl}_3(t l k'; m)} \ll m^{o(1)} \left(1 + \frac{J}{m}\right) m^{1/2} (k - k', m)^{1/2}.
$$
\end{lemma}
\begin{proof}
Part (i) is Deligne's bound for hyper-Kloosterman sums of prime modulus together with the Chinese remainder theorem. Part (ii) is [\cite{MaynardLargeModuliI}, Lemma 20.2] with $s = m$ and $r_1 = r_2 = 1$; see also [\cite{Polymath8a}, Corollary 6.26].
\end{proof}

\subsection{Type-I, Type-II and Type-II$_3$ estimates}
For complex sequences $\eta_k, \lambda_l, \alpha_m$ supported on $k \sim K$, $l \sim L$, $m \sim M$ we write
$$
\Delta_{\eta, \lambda, \alpha}(q) := \sum_{k \sim K} \sum_{l \sim L} \sum_{m \sim M} \eta_k \lambda_l \alpha_m \left(\mathbbm{1}_{k l m \equiv a (\operatorname{mod} q)}-\frac{\mathbbm{1}_{(k l m, q) = 1}}{\varphi(q)} \right).
$$
In the following four lemmas, $A > 0$, $B_0 > 0$, $\varepsilon > 0$, $z_0 := x^{1/(\log\log x)^3}$, and the implied constants depend on $a$, $A$, $B_0$, $\varepsilon$ and the constants in \eqref{eq:SW}.
\begin{lemma}\label{lem:Maynard86} ([\cite{MaynardLargeModuliI}, Lemma 8.6]).
Let $K, L, M, Q \geqslant 1$ satisfy $K L M \asymp x$, $\min(K, L, M) > x^{\varepsilon}$ and
$$
x^{1/2 - \varepsilon/2} < Q < x^{127/224 - 10 \varepsilon}, \qquad Q x^{\varepsilon} \leqslant K L \leqslant x^{4/7 - \varepsilon}, \qquad L \leqslant K \leqslant (L K)^{3/4}.
$$
Let $\eta_k, \lambda_l, \alpha_m$ be complex sequences with $|\eta_n|, |\lambda_n|, |\alpha_n| \leqslant \tau(n)^{B_0}$, assume that $\eta_k$ and $\lambda_l$ are supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and that $\eta_k$ satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then
$$
\sum_{\substack{q \sim Q \\ (q,a) = 1}} \left| \Delta_{\eta, \lambda, \alpha}(q) \right| \ll \frac{x}{(\log x)^A}.
$$
\end{lemma}

\begin{lemma}\label{lem:Maynard85} ([\cite{MaynardLargeModuliI}, Lemma 8.5], [\cite{BFI2}, Theorem 5$^{*}$]).
Let $K, L, M, Q \geqslant 1$ satisfy $K L M \asymp x$, $\min(K, L, M) > x^{\varepsilon}$ and
$$
Q x^{\varepsilon} < K L, \qquad K^3 Q < L x^{1 - \varepsilon}, \qquad K Q^2 < L x^{1 - \varepsilon}.
$$
Let $\eta_k, \alpha_m$ be complex sequences with $|\eta_n|, |\alpha_n| \leqslant \tau(n)^{B_0}$, and let $\mathcal{I}_L \subseteq [L, 2L]$ be an interval. Then
$$
\sum_{\substack{q \sim Q \\ (q,a) = 1}} \left| \sum_{k \sim K} \sum_{m \sim M} \sum_{\substack{l \in \mathcal{I}_L \\ P^{-}(l) \geqslant z_0}} \eta_k \alpha_m \left(\mathbbm{1}_{k l m \equiv a (\operatorname{mod} q)}-\frac{\mathbbm{1}_{(k l m, q) = 1}}{\varphi(q)} \right) \right| \ll \frac{x}{(\log x)^A}.
$$
\end{lemma}

\begin{lemma}\label{lem:Maynard83} ([\cite{MaynardLargeModuliI}, Proposition 8.3]).
Let $K, L, M, Q \geqslant 1$ satisfy $K L M \asymp x$, $\min(K, L, M) > x^{\varepsilon}$ and
\begin{align}
\nonumber &\ x^{1/2} (\log x)^{-A} < Q < x^{7/10 - \varepsilon}, \qquad Q x^{\varepsilon} < K L, \qquad Q K < x^{1 - 2\varepsilon}, \\
\nonumber &\ K L Q^{1/7} < x^{153/224 - 10 \varepsilon}, \qquad K L^4 Q < x^{57/32 - 10 \varepsilon}.
\end{align}
Let $\eta_k, \lambda_l, \alpha_m$ be complex sequences with $|\eta_n|, |\lambda_n|, |\alpha_n| \leqslant \tau(n)^{B_0}$, assume that $\eta_k$ and $\lambda_l$ are supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and that $\eta_k$ satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then
$$
\sum_{\substack{q \sim Q \\ (q,a) = 1}} \left| \Delta_{\eta, \lambda, \alpha}(q) \right| \ll \frac{x}{(\log x)^A}.
$$
\end{lemma}

\begin{lemma}\label{lem:FR} ([\cite{FouvryRadziwill1}, Corollary 1.1 (iii)]).
Let $M, N, Q \geqslant 1$ satisfy $M N \asymp x$ and
$$
\exp\left((\log x)^{\varepsilon}\right) \leqslant N \leqslant x^{101/630 - \varepsilon}, \qquad Q \leqslant x^{53/105 - \varepsilon}.
$$
Let $\alpha_m, \beta_n$ be real sequences supported on $m \sim M$ and $n \sim N$ with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$, and assume that $\beta_n$ satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then
$$
\sum_{\substack{q \leqslant Q \\ (q,a) = 1}} \left| \sum_{m \sim M} \sum_{n \sim N} \alpha_m \beta_n \left(\mathbbm{1}_{m n \equiv a (\operatorname{mod} q)}-\frac{\mathbbm{1}_{(m n, q) = 1}}{\varphi(q)} \right) \right| \ll \frac{x}{(\log x)^A}.
$$
\end{lemma}

We also use the Siegel--Walfisz theorem [\cite{IwaniecKowalski}, Corollary 5.29] and the Bombieri--Vinogradov theorem [\cite{IwaniecKowalski}, Theorem 17.1] in the usual form.

\section{Three applications of Cauchy--Schwarz inequality}\label{sec:amplification}
In this section we prove a power saving for the count of the solutions of $m n \equiv a \pmod q$ when the weight of $m$ has a small Gowers norm of order seven, assuming Lemma~\ref{lem:column} below, which is proved in Section~\ref{sec:bases}. For a prime $p_0$ we use the identification of integer functions supported on $(-p_0/2, p_0/2)$ with functions on $\F_{p_0}$ described in the notation.
\begin{proposition}\label{prop:raw}
Let $0 < c \leqslant 1/10$ and $C_0 > 10$, and put
\begin{equation}\label{eq:rawparams}
\lambda := 2^{-27} c, \qquad \nu_0 := 2^{-17} \lambda, \qquad \kappa_0 := 2^{-10} \lambda, \qquad \sigma_0 := 2^{-12} \lambda.
\end{equation}
Let $Y$ be large and let $M, N, Q \geqslant 1$ satisfy $Y^{1 - \nu_0} \leqslant M, N, Q \leqslant Y^{1 + \nu_0}$. Let $p_0$ be a prime with $10 M < p_0 < C_0 M$, and let $a$ be an integer with $1 \leqslant |a| \leqslant Y^{\kappa_0}$. Let $F$ and $\xi$ be $1$-bounded functions supported on $m \sim M$ and $n \sim N$ respectively. If $\|F\|_{U^7(\F_{p_0})} \leqslant Y^{-c}$, then
\begin{equation}\label{eq:raw}
\cS := \sum_{\substack{q \sim Q \\ (q, a) = 1}} \left| \sum_{m n \equiv a (\operatorname{mod} q)} F(m) \xi_n \right| \ll_{c, C_0} Y^{2 - \sigma_0}.
\end{equation}
\end{proposition}
The parameter $Y$ need not be equal to $\sqrt{M N}$. The proof reduces Proposition~\ref{prop:raw} to the following estimate. The height of a rational number is the maximum of the absolute value of its numerator and its positive denominator in lowest terms. For $v, w \in \Z^2$ we write $\|v\|$ for the Euclidean norm and $\det(v, w)$ for the determinant of the matrix with columns $v$ and $w$.
\begin{lemma}\label{lem:column}
Let $0 < c \leqslant 1/10$ and let $J \geqslant 1$ be an integer. Put $\delta_1 := 2^{-20} c$ and $\sigma_1 := 2^{-12} c$. Let $Y$ be large and let $2 \leqslant H_1 \leqslant Y^{\delta_1}$. Let $D$, $m_0$ be integers and $p_0$ a prime with
$$
1 \leqslant |D| \leqslant H_1, \qquad 1 \leqslant m_0 \leqslant H_1, \qquad \frac{Y}{H_1} \leqslant p_0 \leqslant Y H_1.
$$
For $v, w \in \Z^2$ let $W(v, w)$ be a $1$-bounded function of the residues of $v$ and $w$ modulo $m_0$, multiplied by the indicator function of an intersection of at most $J$ half-spaces in $\R^4$, open or closed, whose normal vectors have integer coordinates of modulus at most $H_1$ and whose thresholds are arbitrary. Assume that $W(v, w) = 0$ unless
$$
\frac{Y}{H_1} \leqslant \|v\| \leqslant Y H_1, \qquad \|w\| \leqslant Y H_1.
$$
Let $\lambda_1, \ldots, \lambda_4$ be pairwise non-proportional linear forms on $\Q^2$ whose coefficients are rational numbers of height at most $H_1$, and let $f_1, \ldots, f_4$ be $1$-bounded functions supported on the integers in $(-p_0/2, p_0/2)$. If $\|f_1\|_{U^7(\F_{p_0})} \leqslant Y^{-c}$, then
\begin{equation}\label{eq:column}
\sum_{\substack{v, w \in \Z^2 \\ \det(v, w) = D}} W(v, w) \prod_{i = 1}^4 f_i(\lambda_i(v)) \ll_{c, J} Y^{2 - \sigma_1}.
\end{equation}
\end{lemma}
Here $f_i(\lambda_i(v)) = 0$ if $\lambda_i(v)$ is not an integer.

In the rest of this section we prove Proposition~\ref{prop:raw}, assuming Lemma~\ref{lem:column}. We put
$$
L := Y^{\lambda}, \qquad H := L^{1/1000}, \qquad E := L^{1/100000}.
$$
Since $2^{-17} < 10^{-5}$ and $2^{-10} < 10^{-3}$, we have $Y^{\nu_0} \leqslant E$ and $|a| \leqslant Y^{\kappa_0} \leqslant H$. In particular, the ratios of any two of $M, N, Q, Y$ are at most $E^2$.

\subsection{The first square}
Let $\gamma_q$ be complex numbers of modulus at most one, supported on $q \sim Q$ with $(q, a) = 1$, such that
$$
\cS = \sum_{q} \gamma_q \sum_{m n \equiv a (\operatorname{mod} q)} F(m) \xi_n.
$$
On the support we have $(n, q) = 1$. For each $n \sim N$ let $\mathcal{P}_n$ be the set of primes $p \sim L$ with $p \nmid n$, so that $|\mathcal{P}_n| \gg L/\log L$. We insert the average over $p \in \mathcal{P}_n$ and group the terms according to the reduced residue class $h \equiv q p \pmod n$. By Cauchy--Schwarz inequality over $n$ and $h$ we obtain
\begin{equation}\label{eq:firstsquare}
|\cS|^2 \leqslant \left(\sum_{n \sim N} \frac{\varphi(n)}{|\mathcal{P}_n|^2}\right) \sum_{n \sim N} \sum_{\substack{h (\operatorname{mod} n) \\ (h, n) = 1}} \left| \sum_{\substack{q \sim Q,\ p \in \mathcal{P}_n \\ q p \equiv h (\operatorname{mod} n)}} \gamma_q \sum_{m n \equiv a (\operatorname{mod} q)} F(m) \right|^2,
\end{equation}
and the first factor is $\ll Y^{o(1)} N^2/L^2$. We expand the square. We call the moduli $q_1, q_2$, the primes $p, \ell$, and the two arguments of $F$ by $m$ and $m_2$; thus $m n \equiv a \pmod{q_1}$, $m_2 n \equiv a \pmod{q_2}$ and $q_1 p \equiv q_2 \ell \pmod n$. For given $n$ and $q_i$ the number of possible $m$ or $m_2$ is at most $M/Q + 1 \leqslant 2 E^2$.

The terms with $q_1 p = q_2 \ell$ contribute $\ll Y^{o(1)} N Q L E^4$, by the divisor bound. Otherwise $n$ divides the non-zero integer $q_1 p - q_2 \ell$, so it has $\ll Y^{o(1)}$ possible values, and the total number of terms is $\ll Y^{o(1)} Q^2 L^2 E^4$. The terms with $p = \ell$ or $(q_1 q_2, p \ell) > 1$ contribute $\ll Y^{o(1)} Q^2 L E^4$, by counting multiples, and we discard them. For the remaining terms we write
\begin{equation}\label{eq:rdef}
q_1 = g s, \qquad q_2 = g t, \qquad (s, t) = 1, \qquad s p - t \ell = r n.
\end{equation}
Here we have used $(g, n) = 1$, and $r$ is a non-zero integer with $|r| < 4 Q L/(g N) \leqslant 4 L E^2/g$. Since $(s, t) = 1$, $p \neq \ell$ and $(s t, p \ell) = 1$, we have $(s p, t \ell) = 1$, and hence
$$
(r n, s t p \ell) = 1.
$$
The terms with $g > H$ contribute $\ll Y^{o(1)} \sum_{g > H} (Q/g)^2 L^2 E^4 \ll Y^{o(1)} Q^2 L^2 E^4/H$, and we discard them.

We further restrict the summation to
\begin{equation}\label{eq:regular}
|r| \geqslant \frac{L}{H}, \qquad (m, r) \leqslant H.
\end{equation}
To bound the cost, fix $g \leqslant H$, $s$ and $m$. Since $(m, g s) = 1$, the congruence $m n \equiv a \pmod{g s}$ leaves at most $2 E^2$ values of $n$. Given also $\ell$ and $r$, the congruence $s p \equiv r n \pmod \ell$ leaves at most two values of $p$, and then $t = (s p - r n)/\ell$ is fixed and there are at most $2 E^2$ values of $m_2$. The number of rejected non-zero $r$ is $\ll Y^{o(1)} L E^2/H$, by counting the integers $|r| < L/H$ and the multiples of the divisors of $m$ larger than $H$. Summing over $g \leqslant H$, $s$, $m$ and $\ell$, the cost is
$$
\ll Y^{o(1)} \sum_{g \leqslant H} \frac{Q}{g} \cdot M \cdot L \cdot \frac{L E^2}{H} \cdot E^4 \ll Y^{o(1)} \frac{Q M L^2 E^6}{H}.
$$
Let $\mathcal{W}$ denote the sum of the remaining terms, with their coefficients. Since $N^2 \leqslant Y^2 E^2$ and $N Q, Q^2, Q M \leqslant Y^2 E^2$, we have proved that
\begin{equation}\label{eq:firstloss}
\frac{|\cS|^2}{Y^4} \ll Y^{o(1)} \left( \frac{E^{10}}{H} + \frac{E^2 |\mathcal{W}|}{Y^2 L^2} \right).
\end{equation}

\subsection{The second square with a common prime}
For coprime $s$ and $t$ let $u$ and $v$ be the unique integers with
$$
s u - t v = a, \qquad 1 \leqslant u \leqslant t.
$$
Then $|v| \leqslant 2 s \leqslant 4 Q/g$. We reduce the congruences $m n \equiv a \pmod s$ and $m_2 n \equiv a \pmod t$ by means of \eqref{eq:rdef}. Since $\ell m n \equiv \ell a \pmod s$ and $r v n = v(s p - t \ell) \equiv - t v \ell \equiv \ell a \pmod s$, and since $(n, s) = 1$, we have $\ell m \equiv r v \pmod s$. Similarly $p m_2 \equiv r u \pmod t$. Hence there are integers $j$ and $k$ with
\begin{equation}\label{eq:jk}
\ell m = j s + r v, \qquad p m_2 = k t + r u, \qquad |j|, |k| \ll L g E^2.
\end{equation}
Conversely, for integers $j, k, m, m_2, n$ satisfying \eqref{eq:rdef} and \eqref{eq:jk}, we have the identities
$$
s (v p - u \ell + j n) = \ell (m n - a), \qquad t (v p - u \ell + k n) = p (m_2 n - a),
$$
and so the two original congruences $m n \equiv a \pmod{g s}$ and $m_2 n \equiv a \pmod{g t}$ are equivalent to
\begin{equation}\label{eq:lifts}
g \ell \mid v p - u \ell + j n, \qquad g p \mid v p - u \ell + k n.
\end{equation}
We do not assume that $(g, s t) = 1$.

We now apply Cauchy--Schwarz inequality, keeping $g, s, t$ and the prime $\ell$ outside. Write $z = (p, r, j, k)$ for the inner variables, and let $B_z := F(m) \ov{F(m_2)}$ if all the conditions hold and $B_z := 0$ otherwise, where $n$, $m$ and $m_2$ are given by \eqref{eq:rdef} and \eqref{eq:jk}. There are $\ll Q^2 L$ choices of $(g, s, t, \ell)$, and hence
\begin{equation}\label{eq:secondsquare}
|\mathcal{W}|^2 \ll Q^2 L \mathcal{V}, \qquad \mathcal{V} := \sum_{g, s, t, \ell} \left| \sum_{z} B_z \right|^2.
\end{equation}
We denote the variables of the second copy by $z' = (p', r', j', k')$, and the corresponding arguments by $n'$, $m'$ and $m'_2$. Both copies have the same $g$, $s$, $t$, $u$, $v$ and $\ell$. For given $g, s, t, \ell, p$ the number of possible $n$ is at most the number of divisors of $s p - t \ell$. Thus there are $\ll Y^{o(1)} Q^2 L^2 E^4$ choices of $(g, s, t, \ell, z)$, and $\ll Y^{o(1)} Q^2 L^3 E^8 \leqslant Y^{2 + o(1)} L^3 E^{10}$ terms in the expansion of $\mathcal{V}$.

\subsection{An integral minor}
We define
\begin{equation}\label{eq:minor}
d := \frac{j r' - j' r}{\ell} = \frac{r' m - r m'}{s}, \qquad b := j t + r u, \qquad b' := j' t + r' u.
\end{equation}
The two fractions agree by \eqref{eq:jk}, and since $(s, \ell) = 1$, $d$ is an integer with $|d| \ll L E^4$. We restrict the summation in $\mathcal{V}$ to the terms with
\begin{equation}\label{eq:transverse}
|d| > \frac{L}{H^4}, \qquad r k' - r' k \neq 0.
\end{equation}
To bound the cost, fix $g, s, t, \ell$ and $z$. For each $d$, the equation $r' m - r m' = s d$ determines $r'$ modulo $|r|/(m, r) \geqslant L/H^2$, by \eqref{eq:regular}. This leaves $\ll H^2 E^2$ values of $r'$, and each of them determines $m'$. Since $(g s, a) = 1$, there are at most $2 E^2$ values of $n'$ with $m' n' \equiv a \pmod{g s}$. Now $p' = (t \ell + r' n')/s$ is determined, and there are at most $2 E^2$ values of $m'_2$. Thus the terms with $|d| \leqslant L/H^4$, including $d = 0$, give $\ll L E^6/H^2$ values of $z'$. If $r k' = r' k$, then \eqref{eq:jk} gives $r p' m'_2 = r' p m_2$. Since $(p', r') = 1$, the prime $p'$ divides $p m_2$, and this leaves $\ll Y^{o(1)}$ values of $p'$, $\ll Y^{o(1)}$ values of $n'$ and at most $4 E^4$ values of $(m', m'_2)$. Writing $\mathcal{V}_{*}$ for the restricted sum, we obtain
\begin{equation}\label{eq:secondloss}
|\mathcal{V} - \mathcal{V}_{*}| \ll Y^{2 + o(1)} \frac{L^3 E^{12}}{H^2}.
\end{equation}

We put $X := (m, m')^{t}$ and $B := (b, b')^{t}$. The matrix identity
$$
\pmat{\ell m & b \\ \ell m' & b'} = \pmat{j & r \\ j' & r'} \pmat{s & t \\ v & u}
$$
and \eqref{eq:minor} give
\begin{equation}\label{eq:det}
\det(X, B) = a d, \qquad s b = t \ell m + a r, \qquad s b' = t \ell m' + a r',
\end{equation}
and
\begin{equation}\label{eq:recover}
s = \frac{r' m - r m'}{d}, \qquad v = \frac{j m' - j' m}{d}, \qquad t = \frac{r' b - r b'}{\ell d}, \qquad u = \frac{j b' - j' b}{\ell d}.
\end{equation}
In particular, $b, b' \asymp L M$, since $s, t \asymp Q/g$ and $|a r| + |a r'| \ll H L E^2/g$.

\subsection{The third square}
We first count the matrices $(X, B)$. For fixed $X$ put $h := (m, m')$. The integer $d$ must satisfy $h \mid a d$ and $|d| \ll L E^4$, so there are $\ll L E^4 |a|/h$ possible values of $d \neq 0$. For each of them, the possible $B$ lie in a coset of $\Z X/h$, and there are $\ll L h$ of them in the box $b, b' \ll L M$. Summing over $X$ and using $|a| \leqslant H$ and $M^2 \leqslant Y^2 E^2$, we see that there are $\ll Y^{2} L^2 E^6 H$ possible matrices $(X, B)$.

For a fixed matrix $(X, B)$, the integer $d = \det(X, B)/a$ is determined. We call a choice
$$
\pi = (g, \ell, z, z')
$$
admissible for $(X, B)$ if \eqref{eq:recover} and the formulas above give a term of $\mathcal{V}_{*}$ satisfying all the conditions; this term is unique. The remaining two arguments of $F$ are linear forms in $B$:
\begin{align}
\nonumber m_2 = L_{\pi, 1}(B) :=&\ \frac{b + (k - j) t}{p} = \frac{(k r' - r j') b + r (j - k) b'}{p \ell d}, \\
\nonumber m'_2 = L_{\pi, 2}(B) :=&\ \frac{b' + (k' - j') t}{p'} = \frac{(k' - j') r' b + (j r' - k' r) b'}{p' \ell d}.
\end{align}
The determinant of the two rows of numerator coefficients is $\ell d (k r' - k' r)$, which is non-zero by \eqref{eq:transverse}. We apply Cauchy--Schwarz inequality to remove $F(m) \ov{F(m')}$, and we obtain
\begin{equation}\label{eq:thirdsquare}
|\mathcal{V}_{*}|^2 \ll Y^2 L^2 E^6 H \cdot \cU, \qquad \cU := \sum_{X, B} \left| \sum_{\pi \text{ admissible}} \ov{F(L_{\pi, 1}(B))} F(L_{\pi, 2}(B)) \right|^2.
\end{equation}

\subsection{How often can a direction recur?}
The following lemma corrects the corresponding count in \cite{Pouly}, where the variable $k'$ below was regarded as determined.
\begin{lemma}\label{lem:recur}
Fix a matrix $(X, B)$ and a non-zero vector $y_0 \in \Z^2$. The number of admissible $\pi$ such that the vector of numerator coefficients of $L_{\pi, 1}$, or of $L_{\pi, 2}$, is proportional to $y_0$ is
\begin{equation}\label{eq:multiplicity}
\ll Y^{o(1)} H^9 E^4.
\end{equation}
\end{lemma}
\begin{proof}
Consider first the form $L_{\pi, 1}$, and let $(A, C)$ be the primitive vector proportional to $y_0$. Then
$$
(k r' - r j', r(j - k)) = h_0 (A, C), \qquad p \ell d m_2 = h_0 (A b + C b')
$$
for some non-zero integer $h_0$, and $A b + C b' \neq 0$. If $p \nmid h_0$, then $p$ divides the fixed non-zero integer $A b + C b'$. If $p \mid h_0$, then $p \mid j - k$, since $(p, r) = 1$, and then $p \mid b$ by \eqref{eq:jk} and \eqref{eq:minor}. Thus there are $\ll Y^{o(1)}$ values of $p$. Next, by \eqref{eq:det} and \eqref{eq:rdef},
$$
s(p m - b) = r(m n - a), \qquad (s, r) = 1,
$$
and $m n \neq a$. Hence $r$ divides the non-zero integer $p m - b$, which leaves $\ll Y^{o(1)}$ values of $r$.

Now both $r' m \equiv r m'$ and $r' b \equiv r b'$ hold modulo $|d|$, by \eqref{eq:recover}. They determine $r'$ in at most one class modulo $|d|/(m, b, d)$. By \eqref{eq:det} and \eqref{eq:regular}, $(m, b)$ divides $(m, a r)$, so that
$$
(m, b) \leqslant |a| (m, r) \leqslant H^2.
$$
Since $|d| > L/H^4$ and $|r'| \ll L E^2$, there are $\ll H^6 E^2$ values of $r'$. The prime $\ell$ divides the non-zero integer $r' b - r b' = \ell d t$, which leaves $\ll Y^{o(1)}$ values of $\ell$. As above, $r'$ divides $p' m' - b'$, and since $|r'|/(m', r') \geqslant L/H^2$, this leaves $O(H^2)$ values of $p'$. Finally $g \leqslant H$. The moduli $s$ and $t$ are now given by \eqref{eq:recover}, without using $j$ and $j'$, and they determine $u$ and $v$. Then $j = (\ell m - r v)/s$ and $j' = (\ell m' - r' v)/s$ are determined. The prescribed direction gives
$$
k (C r' + A r) = r (A j + C j').
$$
If $C r' + A r = 0$, then also $A j + C j' = 0$, so that $(A, C)$ would be orthogonal to both $(r, r')$ and $(j, j')$, which forces $j r' - j' r = \ell d = 0$. Hence $k$ is determined. The variable $k'$ is not determined by $(X, B)$ and the direction, since $m'_2$ is not an entry of $(X, B)$. However, by \eqref{eq:lifts} for the second copy, $k'$ lies in a single residue class modulo $g p'$, because $n' = (s p' - t \ell)/r'$ is coprime to $g p'$. Since $|k'| \ll L g E^2$, there are $O(E^2)$ values of $k'$. Altogether we obtain \eqref{eq:multiplicity} for $L_{\pi, 1}$. Interchanging the two copies changes the sign of $d$ and gives the same bound for $L_{\pi, 2}$.
\end{proof}

In the expansion of $\cU$ there are $\ll Y^{2 + o(1)} L^3 E^{10}$ pairs of a matrix $(X, B)$ and an admissible choice $\pi$, by the count after \eqref{eq:secondsquare}. For each of the four possible pairings of a form of $\pi$ with a form of the second choice $\widetilde{\pi}$, we apply Lemma~\ref{lem:recur} to $\widetilde{\pi}$. Hence the terms in which a form of $\widetilde{\pi}$ is proportional to a form of $\pi$ contribute
\begin{equation}\label{eq:thirdloss}
\ll Y^{2 + o(1)} L^3 E^{14} H^9
\end{equation}
to $\cU$.

\subsection{Reading the conditions in the new coordinates}
For the rest of $\cU$ we fix $d$ and two admissible choices $\pi$ and $\widetilde{\pi}$ such that no two of the four forms $L_{\pi, 1}, L_{\pi, 2}, L_{\widetilde{\pi}, 1}, L_{\widetilde{\pi}, 2}$ are proportional. Since $|d| \ll L E^4$, $g \leqslant H$, $p, p', \ell \leqslant 2L$, $|r|, |r'| \ll L E^2$ and $|j|, |k|, |j'|, |k'| \ll L H E^2$, there are at most $L^{40}$ such triples $(d, \pi, \widetilde{\pi})$. We then sum over the matrices $(X, B)$ with $\det(B, X) = - a d$. It is important that no conditions with large moduli remain on the columns.

The formulas \eqref{eq:recover} give $s u - t v = a$ for both choices, by the determinant. Requiring $(g s t, a) = 1$ then ensures $(s, t) = 1$. All the other conditions on $g, s, t$ are size restrictions or coprimality conditions with fixed integers, such as $p$, $p'$, $\ell$, $r$ and $r'$. The integrality of $s, t, u, v$, of $n = (s p - t \ell)/r$ and $n' = (s p' - t \ell)/r'$, of the arguments $m_2$ and $m'_2$, and the conditions \eqref{eq:lifts} for both copies, are congruence conditions on $(X, B)$. All of them, as well as \eqref{eq:regular} for both copies, are congruence conditions modulo divisors of
$$
a g \ell^2 d r r' p p'.
$$
In particular, $(n, g s t) = (n', g s t) = 1$ hold automatically. Conversely, these conditions, the size conditions (including $1 \leqslant u \leqslant t$) and the conditions on $\pi$ itself recover the terms of \eqref{eq:thirdsquare} exactly. The same holds for $\widetilde{\pi}$.

Thus all the conditions are given by a common modulus $m_0 \leqslant L^{15}$ and by at most $50$ linear inequalities with integer coefficients of modulus at most $L^{4}$. The four forms have coefficients of height at most $L^4$. Moreover $b, b' \asymp L M$, $m, m' \sim M$, $|a d| \ll H L E^4$ and $10 M < p_0 < C_0 M$. Hence Lemma~\ref{lem:column} applies with $v = B$, $w = X$, $D = -a d$, $J = 50$ and $H_1 = L^{60}$, and with the functions $\ov{F}, F, F, \ov{F}$, which all have the same Gowers norms. Indeed $H_1 = Y^{60 \lambda} \leqslant Y^{\delta_1}$, since $60 \cdot 2^{-27} < 2^{-20}$. Since $40 \lambda \leqslant \sigma_1/2$, the total contribution of these triples to $\cU$ is
$$
\ll L^{40} Y^{2 - \sigma_1} \ll Y^{2 - \sigma_1/2} \leqslant Y^2.
$$

\subsection{Completion of the proof}
By \eqref{eq:thirdloss} and the preceding bound we have $\cU \ll Y^{2 + o(1)} L^3 E^{14} H^9$. Together with \eqref{eq:thirdsquare}, \eqref{eq:secondloss} and \eqref{eq:secondsquare}, this gives
\begin{align}
\nonumber \mathcal{V} \ll&\ Y^{2 + o(1)} L^3 \left( L^{-1/2} E^{10} H^5 + \frac{E^{12}}{H^2} \right), \\
\nonumber \frac{|\mathcal{W}|}{Y^2 L^2} \ll&\ Y^{o(1)} \left( L^{-1/4} E^{6} H^{5/2} + \frac{E^{7}}{H} \right),
\end{align}
where we used $Q^2 \leqslant Y^2 E^2$. By \eqref{eq:firstloss}, we obtain
$$
\frac{|\cS|^2}{Y^4} \ll Y^{o(1)} \left( \frac{E^{10}}{H} + L^{-1/4} E^8 H^{5/2} \right) \ll Y^{o(1)} L^{-9/10000}.
$$
Since $L = Y^{\lambda}$ and $9/20000 > 2^{-12}$, this gives \eqref{eq:raw}. Now the proof of Proposition~\ref{prop:raw}, assuming Lemma~\ref{lem:column}, is completed.

\section{Four forms on one column}\label{sec:bases}
In this section we prove Lemma~\ref{lem:column}. For a primitive column $v$ of size $Y$, the complements $w$ with $\det(v, w) = D$ form an arithmetic progression with difference $v$, so that a box of size $Y$ may contain only $O(1)$ of them, and the sum over $w$ gives no saving by itself. Following Pouly \cite{Pouly}, who uses a construction of lattices from \cite{Thrubwell}, we create an average over bounded changes of basis, and then we remove the complement by Cauchy--Schwarz inequality.

Throughout this section, the constants implied by $\ll$ and $O(\cdot)$ may depend on $c$ and $J$, and $\|g\|$ denotes the Euclidean operator norm of a real $2 \times 2$ matrix $g$. We put
$$
\rho := \frac{c}{100}, \qquad \alpha := \frac{c}{1000}, \qquad H := H_1^2,
$$
and we fix a prime $p_1 \in [Y^{\rho}, 2 Y^{\rho}]$. Since $H \leqslant Y^{2 \delta_1} = Y^{2^{-19} c}$ and $c \leqslant 1/10$, we have
\begin{equation}\label{eq:p1size}
H^{20} < p_1, \qquad H^{5} p_1^{2} < Y^{1/2}.
\end{equation}

\subsection{Reduction to primitive columns}
Let $h$ be the content of $v$, that is, the greatest common divisor of its coordinates, and write $v = h v_0$. Then $h$ divides $D$, so that $h \leqslant H_1$ and there are $O(Y^{o(1)})$ possible values of $h$. For a fixed $h$, the part of the sum \eqref{eq:column} with content $h$ is a sum of the same type over pairs $(v_0, w)$ with $v_0$ primitive, with $D/h$ in place of $D$, with $W(h v_0, w)$ in place of $W(v, w)$ and with the forms $h \lambda_i$ in place of $\lambda_i$. The new data satisfy the hypotheses of Lemma~\ref{lem:column} with $H$ in place of $H_1$, except that $v_0$ is now restricted to primitive vectors with $Y/H \leqslant \|v_0\| \leqslant Y H$. Thus it is enough to show that, under the hypotheses of Lemma~\ref{lem:column} with $H$ in place of $H_1$, we have
\begin{equation}\label{eq:primitive}
\cS_0 := \sum_{\substack{v, w \in \Z^2 \\ \det(v, w) = D \\ v \text{ primitive}}} W(v, w) \prod_{i = 1}^4 f_i(\lambda_i(v)) \ll Y^{2 + o(1)} \left( H^3 Y^{-\alpha} + H^9 Y^{\alpha - \rho/2} + H^9 Y^{\alpha + 7 \rho - c/2} \right).
\end{equation}
Indeed, since $H \leqslant Y^{2^{-19} c}$, the right-hand side of \eqref{eq:primitive} is
$$
\ll Y^{2 + o(1)} \left( Y^{(3 \cdot 2^{-19} - 10^{-3}) c} + Y^{(9 \cdot 2^{-19} - 4 \cdot 10^{-3}) c} + Y^{(9 \cdot 2^{-19} - 0.429) c} \right) \ll Y^{2 - 2^{-11} c},
$$
and summing over $h$ we obtain \eqref{eq:column} with $\sigma_1 = 2^{-12} c$.

\subsection{A family of bounded bases}
For $K \geqslant 1$ let $\mathcal{G}_K$ be the set of matrices $g \in \operatorname{SL}_2(\Q) \setminus \operatorname{SL}_2(\Z)$ such that $p_1 g$ has integer entries and $\max(\|g\|, \|g^{-1}\|) \leqslant K$. Since $g^{-1}$ is the adjugate matrix of $g$, the set $\mathcal{G}_K$ is stable under inversion. For $v \in \Z^2$ with $v \not\equiv 0 \pmod{p_1}$ we say that $g \in \mathcal{G}_K$ is \textit{admissible at} $v$ if
$$
g v \in \Z^2, \qquad g v \not\equiv 0 \pmod{p_1},
$$
and we denote by $d_K(v)$ the number of such $g$. Since $g v = (p_1 g) v/p_1$, admissibility at $v$ depends only on $v \bmod p_1^2$, and so does $d_K(v)$. If $v$ is primitive and $g$ is admissible at $v$, then $g v$ is primitive. Indeed, if $e$ is the content of $g v$, then $e$ divides the content of $p_1 v = (p_1 g^{-1}) (g v)$, which is $p_1$, and $e \neq p_1$ since $g v \not\equiv 0 \pmod{p_1}$.
\begin{lemma}\label{lem:degree}
Let $K_0 := 30$. For all $v \in \Z^2$ with $v \not\equiv 0 \pmod{p_1}$ we have
\begin{equation}\label{eq:degree}
\frac{p_1}{2} \leqslant d_{K_0}(v) \ll p_1.
\end{equation}
Moreover, for every $g \in \mathcal{G}_{K_0}$ there are $O(1)$ elements $g' \in \mathcal{G}_{K_0}$ with $g'^{-1} \Z^2 = g^{-1} \Z^2$.
\end{lemma}
\begin{proof}
Put $\Gamma := \Z v + p_1 \Z^2$, which has index $p_1$ in $\Z^2$. If $g$ is admissible at $v$, then $\Lambda := g^{-1} \Z^2$ is a lattice of covolume one, which contains $v$ and $p_1 \Z^2 = g^{-1} (p_1 g) \Z^2$. Hence $\Lambda$ contains $\Gamma$ with index $p_1$, and so $\Gamma \subseteq \Lambda \subseteq p_1^{-1} \Gamma$. The lattices $\Lambda$ with $\Gamma \subseteq \Lambda \subseteq p_1^{-1} \Gamma$ and $[\Lambda : \Gamma] = p_1$ correspond to the $p_1 + 1$ lines of the $\F_{p_1}$-plane $p_1^{-1} \Gamma/\Gamma$. Two of them are excluded, namely $\Z^2$, since $g \notin \operatorname{SL}_2(\Z)$, and $\Gamma + \Z v/p_1$, since $g v \not\equiv 0 \pmod{p_1}$. These two lattices are distinct, since $v/p_1 \notin \Z^2$. Conversely, let $\Lambda$ be one of the remaining $p_1 - 1$ lattices, and let $g$ be a matrix such that the columns of $g^{-1}$ form an oriented basis of $\Lambda$. Then $p_1 g^{-1}$ is integral, since $p_1 \Lambda \subseteq \Gamma \subseteq \Z^2$, and so is its adjugate matrix $p_1 g$. Moreover $g v \in g \Lambda = \Z^2$, $g v \not\equiv 0 \pmod{p_1}$ and $g \notin \operatorname{SL}_2(\Z)$. Thus $g$ is admissible at $v$ as soon as $\max(\|g\|, \|g^{-1}\|) \leqslant K_0$.

Let $\Lambda$ be one of these lattices, and suppose that $\Lambda$ contains a vector $b/p_1$ with $0 < \|b/p_1\| < 1/10$. Then $b \in p_1 \Lambda \subseteq \Gamma$ and $b \notin p_1 \Gamma$, since $\Gamma \subseteq \Z^2$, so that $\Lambda = \Gamma + \Z b/p_1$ is determined by $b$. Moreover $0 < \|b\| < p_1/10$ and $b \bmod p_1$ lies on the line of $v \bmod p_1$. If, say, the first coordinate of $v$ is not divisible by $p_1$, then the first coordinate of $b$ determines the second one modulo $p_1$, and hence uniquely. Therefore at most $p_1/5 + 1$ of the lattices have a non-zero vector of length less than $1/10$. If $\Lambda$ has no such vector, let $e_1$ be a shortest non-zero vector of $\Lambda$, so that $1/10 \leqslant \|e_1\| \leqslant 2$ by Minkowski's theorem, and choose $e_2 \in \Lambda$ with $\det(e_1, e_2) = 1$ and $|\langle e_1, e_2 \rangle| \leqslant \|e_1\|^2/2$. Then $\|e_2\|^2 \leqslant \|e_1\|^{-2} + \|e_1\|^2/4 \leqslant 101$, and the matrix with columns $e_1, e_2$ and its inverse, which is its adjugate, have norms at most $11 < K_0$. Hence at least $p_1 - 2 - p_1/5 \geqslant p_1/2$ lattices contribute at least one admissible $g$ each, which proves the lower bound in \eqref{eq:degree}. If $g, g' \in \mathcal{G}_{K_0}$ satisfy $g'^{-1} \Z^2 = g^{-1} \Z^2$, then $g' g^{-1} \in \operatorname{SL}_2(\Z)$ has norm at most $K_0^2$, which leaves $O(1)$ possibilities for $g'$. This proves the second assertion and the upper bound in \eqref{eq:degree}.
\end{proof}

From now on we write $\mathcal{G} := \mathcal{G}_{K_0}$ and $d(v) := d_{K_0}(v)$. The number of elements of $\mathcal{G}$ is $O(p_1^4)$, since the entries of $p_1 g$ are integers of modulus at most $K_0 p_1$.

\subsection{Separated columns}
Let $l_1, \ldots, l_4$ be primitive integral row vectors proportional to the coefficient vectors of $\lambda_1, \ldots, \lambda_4$. Since the coefficients of $\lambda_i$ are rational numbers of height at most $H$, we have $\|l_i\| \leqslant 2 H^2$. We say that $v \in \Z^2$ is \textit{separated} if there is no non-zero $u \in \Z^2$ with $\|u\| \leqslant 2 K_0 H^2$ and $u \cdot v \equiv 0 \pmod{p_1}$.
\begin{lemma}\label{lem:separated}
$\operatorname{(i)}$. For $R \geqslant p_1$, the number of $v \in \Z^2$ with $\|v\|_{\infty} \leqslant R$ which are not separated is $\ll H^4 R^2/p_1$.

$\operatorname{(ii)}$. Let $v$ be separated, and let $g, g' \in \mathcal{G}$ be admissible at $v$ with $g^{-1} \Z^2 \neq g'^{-1} \Z^2$. Then the eight linear forms $\lambda_i \circ g$ and $\lambda_i \circ g'$, $1 \leqslant i \leqslant 4$, are pairwise non-proportional.
\end{lemma}
\begin{proof}
(i). There are $O(H^4)$ vectors $u \neq 0$ with $\|u\| \leqslant 2 K_0 H^2$, and they are non-zero modulo $p_1$ by \eqref{eq:p1size}. For each of them, the number of $v$ with $\|v\|_{\infty} \leqslant R$ and $u \cdot v \equiv 0 \pmod{p_1}$ is at most $(2R + 1)(2R/p_1 + 1) \ll R^2/p_1$.

(ii). For a lattice $\Lambda_0 \subseteq \R^2$ let $\Lambda_0^{*}$ denote the dual lattice of row vectors $y$ with $y \cdot x \in \Z$ for all $x \in \Lambda_0$. Put $\Lambda := g^{-1} \Z^2$, $\Lambda' := g'^{-1} \Z^2$ and $\Gamma := \Z v + p_1 \Z^2$, so that $\Lambda^{*} = \Z^2 g$ and $\Lambda'^{*} = \Z^2 g'$. The forms $\lambda_i \circ g$ and $\lambda_j \circ g$ with $i \neq j$ are not proportional, since $g$ is invertible, and the same holds for $g'$. Suppose that $\lambda_i \circ g$ and $\lambda_j \circ g'$ are proportional. Then the rows $l_i g$ and $l_j g'$, which are primitive in $\Lambda^{*}$ and $\Lambda'^{*}$ respectively and have length at most $2 K_0 H^2$, lie on a common line $\mathcal{L}$. By the proof of Lemma~\ref{lem:degree}, $\Lambda$ and $\Lambda'$ correspond to different lines of $p_1^{-1} \Gamma/\Gamma$, so that $\Lambda + \Lambda' = p_1^{-1} \Gamma$. Dually, we have
$$
\Lambda^{*} \cap \Lambda'^{*} = p_1 \Gamma^{*}, \qquad p_1 \Gamma^{*} \subseteq \Lambda^{*}, \Lambda'^{*} \subseteq \Gamma^{*}.
$$
Let $y_0$ be a generator of $\mathcal{L} \cap \Gamma^{*}$. Since $p_1$ is a prime, each of $\mathcal{L} \cap \Lambda^{*}$ and $\mathcal{L} \cap \Lambda'^{*}$ is generated by $y_0$ or by $p_1 y_0$, and they cannot both be generated by $y_0$, because $y_0 \notin p_1 \Gamma^{*}$. Hence $l_i g$ or $l_j g'$ is a non-zero element of $p_1 \Gamma^{*}$ of length at most $2 K_0 H^2$. But
$$
p_1 \Gamma^{*} = \left\{ u \in \Z^2 : u \cdot v \equiv 0 \pmod{p_1} \right\},
$$
and this contradicts the assumption that $v$ is separated.
\end{proof}

\subsection{Making the second column integral}
A change of basis which preserves the integrality of $v$ need not preserve that of $w$. For example, take $p_1$ odd, $D = 1$, $v = (1, p_1)^{t}$, $w = (0, 1)^{t}$ and $g = \spmat{1 & 1/p_1 \\ 0 & 1}$. Then $g v = (2, p_1)^{t}$ and $g w = (1/p_1, 1)^{t}$, and adding $\frac{p_1 - 1}{2 p_1} g v$ to $g w$ gives the integral vector $(1, (p_1 + 1)/2)^{t}$. In general we correct the second column as follows.
\begin{lemma}\label{lem:shear}
Let $v \in \Z^2$ with $v \not\equiv 0 \pmod{p_1}$, let $g \in \mathcal{G}$ be admissible at $v$, and put $v' := g v$. There is a unique integer $z = z_D(v, g) \in [0, p_1)$ such that
\begin{equation}\label{eq:shear}
w' := g w + \frac{z}{p_1} v' \in \Z^2
\end{equation}
for every $w \in \Z^2$ with $\det(v, w) \equiv D \pmod{p_1}$, and $z$ depends only on $D$, $g$ and $v \bmod p_1^2$. If $v$ is primitive, then $w \mapsto w'$ is a bijection from the set of $w \in \Z^2$ with $\det(v, w) = D$ onto the set of $w' \in \Z^2$ with $\det(v', w') = D$, and its inverse is $w' \mapsto g^{-1} w' - (z/p_1) v$.
\end{lemma}
\begin{proof}
Put $A := p_1 g$. Since $\det(v', A w) = p_1 \det(v, w) \equiv 0 \pmod{p_1}$ and $v' \not\equiv 0 \pmod{p_1}$, there is a unique $z \in [0, p_1)$ with $A w + z v' \equiv 0 \pmod{p_1}$, which is \eqref{eq:shear}. If $\tilde{w}$ is another solution of $\det(v, \tilde{w}) \equiv D \pmod{p_1}$, then $\tilde{w} - w \equiv t v \pmod{p_1}$ for some integer $t$, and $A(\tilde{w} - w) \equiv t A v = t p_1 v' \equiv 0 \pmod{p_1}$. Hence $z$ does not depend on $w$. It depends only on $D$, $g$ and $v \bmod p_1^2$, since $v' = A v/p_1$ modulo $p_1$ is determined by $v \bmod p_1^2$.

We have $\det(v', w') = \det(g v, g w) = \det(v, w)$. Let $v$ be primitive, so that $v'$ is primitive, and $g^{-1}$ is admissible at $v'$. If $\det(v, w) = D$, then $g^{-1} w' = w + (z/p_1) v$. By the first part, applied to $v'$ and $g^{-1}$, there is $z^{*} \in [0, p_1)$ such that $g^{-1} w' + (z^{*}/p_1) v \in \Z^2$ for all $w' \in \Z^2$ with $\det(v', w') = D$. Taking $w'$ as above, we obtain $((z + z^{*})/p_1) v \in \Z^2$, so that $z^{*} \equiv -z \pmod{p_1}$, since $v$ is primitive. Thus $g^{-1} w' - (z/p_1) v \in \Z^2$ for all integral $w'$ with $\det(v', w') = D$, and the two maps are inverse to each other.
\end{proof}

\subsection{An average over the bases}
For $v$ primitive and $g$ admissible at $v$, we write $w'$ for the vector \eqref{eq:shear} with $z = z_D(v, g)$, and we put
$$
\mathcal{T}(v', w') := W(v', w') \prod_{i = 1}^4 f_i(\lambda_i(v')).
$$
Then
\begin{equation}\label{eq:reverse}
\cS_0 = \sum_{\substack{v, w \in \Z^2 \\ \det(v, w) = D \\ v \text{ primitive}}} \sum_{\substack{g \in \mathcal{G} \\ g \text{ admissible at } v}} \frac{\mathcal{T}(g v, w')}{d(g v)}.
\end{equation}
Indeed, the map $(v, w, g) \mapsto (g v, w')$ takes the triples on the right-hand side to pairs $(v', w')$ with $v'$ primitive and $\det(v', w') = D$. Given such a pair, the triples in its preimage correspond to the elements $g^{*} \in \mathcal{G}$ admissible at $v'$, via $g = g^{*-1}$, $v = g^{*} v'$, and $w$ is then determined by Lemma~\ref{lem:shear}. Hence each pair $(v', w')$ has exactly $d(v')$ preimages.

If $\mathcal{T}(v', w') \neq 0$, then $Y/H \leqslant \|v'\| \leqslant Y H$ and $\|w'\| \leqslant Y H$, so that all its preimages satisfy
$$
\frac{Y}{K_0 H} \leqslant \|v\| \leqslant 2 K_0 H Y, \qquad \|w\| = \left\|g^{-1} \left(w' - \frac{z}{p_1} v'\right)\right\| \leqslant 2 K_0 H Y.
$$
We restrict the right-hand side of \eqref{eq:reverse} to these ranges. For a primitive $v$ with $\|v\| \geqslant Y/(K_0 H)$, the number of $w$ with $\det(v, w) = D$ and $\|w\| \leqslant 2 K_0 H Y$ is at most $4 K_0 H Y/\|v\| + 1 \leqslant 5 K_0^2 H^2$, since these $w$ form an arithmetic progression with difference $v$.

\subsection{Rounding the complement}
Write $W = W_0 \mathbbm{1}_{\mathcal{Z}}$, where $W_0$ is a $1$-bounded function of the residues of $v$ and $w$ modulo $m_0$, and $\mathcal{Z}$ is the intersection of at most $J$ half-spaces. For $w \in \Z^2$ let $\varpi(w)$ consist of the residue class of $w$ modulo $m_0$ and of the integer vector $\lfloor w/Y^{1 - \alpha} \rfloor$, taken coordinatewise, and put $w^{\varpi} := Y^{1 - \alpha} \lfloor w/Y^{1 - \alpha} \rfloor$. In \eqref{eq:reverse} we replace $\mathcal{T}(g v, w')$ by
$$
W_0(g v, w') \mathbbm{1}_{\mathcal{Z}}\left(g v, g w^{\varpi} + \frac{z}{p_1} g v \right) \prod_{i = 1}^4 f_i(\lambda_i(g v)),
$$
and we call $\cS_1$ the resulting sum. Since $p_1 > m_0$ is a prime, the residues of $g v = (p_1 g) v/p_1$ and $w' = ((p_1 g) w + z g v)/p_1$ modulo $m_0$ are determined by $g$, $z$ and the residues of $v$ and $w$ modulo $m_0$. Hence, for fixed $v$ and $g$, the new summand depends on $w$ only through $\varpi(w)$.

We bound the cost of the replacement. Let $n = (n_1, n_2) \in \Z^2 \times \Z^2$ be the normal vector of one of the half-spaces. If $n_2 = 0$, the corresponding condition is unchanged. Otherwise, since $\|g(w - w^{\varpi})\| \leqslant 2 K_0 Y^{1 - \alpha}$, the condition can change only if the integer $n_1 \cdot v' + n_2 \cdot w'$ lies within $4 K_0 H Y^{1 - \alpha}$ of the threshold, which leaves $O(H Y^{1 - \alpha})$ values for it. The images $(v', w')$ of the triples under consideration satisfy $\|v'\|, \|w'\| \leqslant 10 K_0^2 H Y$. We claim that for every non-zero $n \in \Z^4$ with coordinates of modulus at most $H$ and every integer $k_0$, the number of $(v', w') \in \Z^4$ with
$$
\det(v', w') = D, \qquad \|v'\|, \|w'\| \leqslant 10 K_0^2 H Y, \qquad n \cdot (v', w') = k_0
$$
is $\ll H^2 Y^{1 + o(1)}$. To see this, write the matrix with columns $v', w'$ as $\spmat{x_1 & x_2 \\ x_3 & x_4}$. Permuting the rows or the columns changes the determinant only by a sign, so we may assume that the form is $b x_1 + b_2 x_2 + b_3 x_3 + b_4 x_4$ with $b \neq 0$ and $x_1 x_4 - x_2 x_3 = \pm D$. Put
$$
X_1 := b^2 x_1 + b b_2 x_2 + b b_3 x_3 + b_2 b_3 x_4, \qquad X_2 := b x_2 + b_3 x_4, \qquad X_3 := b x_3 + b_2 x_4.
$$
Then
$$
X_1 x_4 - X_2 X_3 = b^2 (x_1 x_4 - x_2 x_3) = \pm b^2 D, \qquad X_1 = b k_0 - (b b_4 - b_2 b_3) x_4.
$$
For each of the $O(H Y)$ values of $x_4$, the integer $X_1$, and hence the product $X_2 X_3$, is determined. If $X_2 X_3 \neq 0$, the divisor bound leaves $Y^{o(1)}$ possibilities for $(X_2, X_3)$, which determine $x_1, x_2, x_3$. If $X_2 X_3 = 0$, then $x_4$ divides $b^2 D \neq 0$, which leaves $Y^{o(1)}$ possibilities for $x_4$, and one of $X_2, X_3$ vanishes while the other one takes $O(H^2 Y)$ values. This proves the claim. Since every pair $(v', w')$ receives the total weight $\sum 1/d(v') = 1$ from its preimages in \eqref{eq:reverse}, we conclude that
\begin{equation}\label{eq:rounding}
\cS_0 - \cS_1 \ll J \cdot H Y^{1 - \alpha} \cdot H^2 Y^{1 + o(1)} \ll H^3 Y^{2 - \alpha + o(1)}.
\end{equation}

\subsection{Removing the complement}
For $v \in \Z^2$, $g \in \mathcal{G}$ and a value $\varpi$ of the above data, we define $c_{\varpi, g}(v) := 0$ if $v \equiv 0 \pmod{p_1}$ or if $g$ is not admissible at $v$, and otherwise
$$
c_{\varpi, g}(v) := \frac{1}{d(g v)} W_0(g v, w') \mathbbm{1}_{\mathcal{Z}}\left(g v, g w^{\varpi} + \frac{z_D(v, g)}{p_1} g v\right),
$$
where the residue of $w'$ modulo $m_0$ is computed from $\varpi$ as above. This agrees with the summand of $\cS_1$ for primitive $v$. By Lemma~\ref{lem:degree} we have
\begin{equation}\label{eq:cbounds}
|c_{\varpi, g}(v)| \leqslant \frac{2}{p_1}, \qquad \sum_{g \in \mathcal{G}} |c_{\varpi, g}(v)| \ll 1.
\end{equation}
Moreover, on each residue class of $v$ modulo $m_0 p_1^3$, the function $c_{\varpi, g}(v)$ is a constant times the indicator function of an intersection of at most $J$ half-planes, since $v \bmod p_1^3$ determines $g v = (p_1 g) v/p_1$ modulo $p_1^2$, and hence $d(g v)$, while $v \bmod p_1^2$ determines the admissibility and $z_D(v, g)$. Put
$$
\Sigma(v, \varpi) := \sum_{g \in \mathcal{G}} c_{\varpi, g}(v) \prod_{i = 1}^4 f_i(\lambda_i(g v)).
$$
By the end of the previous subsection, each $v$ in $\cS_1$ has at most $5 K_0^2 H^2$ complements $w$, so that
$$
|\cS_1| \leqslant 5 K_0^2 H^2 \sum_{\|v\|_{\infty} \leqslant 2 K_0 H Y} \max_{\varpi} |\Sigma(v, \varpi)|.
$$
The number of values of $\varpi$ for $\|w\| \leqslant 2 K_0 H Y$ is $O(m_0^2 H^2 Y^{2 \alpha}) = O(H^4 Y^{2 \alpha})$. By Cauchy--Schwarz inequality, the bound $\max_{\varpi} |\Sigma(v, \varpi)|^2 \leqslant \sum_{\varpi} |\Sigma(v, \varpi)|^2$ and positivity, we obtain
\begin{equation}\label{eq:baseCS}
|\cS_1|^2 \ll H^6 Y^2 \sum_{\varpi} \sum_{\|v\|_{\infty} \leqslant 2 K_0 H Y} |\Sigma(v, \varpi)|^2.
\end{equation}

\subsection{Eight forms}
Fix $\varpi$ and expand
$$
|\Sigma(v, \varpi)|^2 = \sum_{g, g' \in \mathcal{G}} c_{\varpi, g}(v) \ov{c_{\varpi, g'}(v)} \prod_{i = 1}^4 f_i(\lambda_i(g v)) \ov{f_i(\lambda_i(g' v))}.
$$
By Lemma~\ref{lem:separated} (i) with $R = 2 K_0 H Y$ and by \eqref{eq:cbounds}, the columns $v$ which are not separated contribute $O(H^6 Y^2/p_1)$. By Lemma~\ref{lem:degree} and \eqref{eq:cbounds}, the pairs with $g^{-1} \Z^2 = g'^{-1} \Z^2$ contribute $O(1/p_1)$ for each $v$, and hence $O(H^2 Y^2/p_1)$ in total.

For the remaining terms we fix $g, g' \in \mathcal{G}$ with $g^{-1} \Z^2 \neq g'^{-1} \Z^2$ and a residue class of $v$ modulo $m_0 p_1^3$. There are $O(p_1^8)$ pairs $(g, g')$ and $m_0^2 p_1^6 \leqslant H^2 p_1^6$ classes, and the property of being separated depends only on the class. Then $c_{\varpi, g}(v) \ov{c_{\varpi, g'}(v)}$ is a constant of modulus at most one times the indicator function of an intersection of at most $2J$ half-planes. By Lemma~\ref{lem:separated} (ii), the eight forms $\lambda_i \circ g$, $\lambda_i \circ g'$ are pairwise non-proportional over $\Q$. Their coefficients are rational numbers whose numerators are at most $2 K_0 H^2 p_1$ and whose denominators are at most $H^2 p_1$ in absolute value. Hence the determinants of pairs of them are non-zero rational numbers with numerators at most $8 K_0^2 H^4 p_1^2$ and denominators at most $H^4 p_1^2$, and by \eqref{eq:p1size} these are less than $Y/H \leqslant p_0$. Therefore the reductions of the eight forms modulo $p_0$ are pairwise linearly independent linear forms $L_1, \ldots, L_8 : \F_{p_0}^2 \to \F_{p_0}$, where $L_1$ is the reduction of $\lambda_1 \circ g$.

The integrality of each of the eight values $\lambda_i(g v)$, $\lambda_i(g' v)$ is a congruence condition on $v$, and $f_i$ vanishes outside the integers in $(-p_0/2, p_0/2)$. Thus we may insert the indicator functions of these congruences and of the $16$ inequalities $|\lambda_i(g v)| < p_0/2$, $|\lambda_i(g' v)| < p_0/2$ without changing the sum. On the resulting support, $\lambda_i(g v)$ is the centred representative of $L(v \bmod p_0)$, where $L$ is the reduction of $\lambda_i \circ g$, and similarly for $g'$. We cover the box $\|v\|_{\infty} \leqslant 2 K_0 H Y$ by $O(H^4)$ rectangles $\mathcal{B} = I_1 \times I_2$, where $I_1, I_2$ are intervals containing at most $p_0$ integers each; this is possible since $p_0 \geqslant Y/H$. On each rectangle we remove all the conditions on $v$ by Fourier expansion, as follows.
\begin{itemize}
\item A congruence $N(v) \equiv r \pmod{k}$ with an integral linear form $N$ is detected by additive characters modulo $k$, with coefficients of total modulus one.
\item A half-plane $N(v) \geqslant \vartheta$ (or $N(v) > \vartheta$), where we may assume that $N$ is an integral linear form, is detected by the finite Fourier series modulo an integer $T > 2 \max_{v} |N(v)| + 2$ of the indicator function of an interval. Since $T$ may be taken of polynomial size in $Y$, the coefficients have total modulus $O(\log Y)$.
\item After these expansions, the summand is a linear combination of terms
$$
e(\vartheta_1 v_1 + \vartheta_2 v_2) \mathbbm{1}_{\mathcal{B}}(v) \prod_{k = 1}^8 F_k(L_k(v \bmod p_0))
$$
with real $\vartheta_1, \vartheta_2$ and $1$-bounded functions $F_k$ on $\F_{p_0}$, where $F_1 = f_1$. Since $I_j$ contains at most $p_0$ integers, the function $x \mapsto e(\vartheta_j \tilde{x}) \mathbbm{1}_{I_j}(\tilde{x})$ on $\F_{p_0}$, where $\tilde{x}$ denotes the representative of $x$ in $I_j$ when it exists, is well defined, and its Fourier coefficients have total modulus $O(\log p_0)$ by summing a geometric series.
\end{itemize}
The total cost of these expansions is $(\log Y)^{O(J)}$. For each additive character $\psi$ of $\F_{p_0}^2$ we have $\psi(x) = \psi_2(L_2(x)) \psi_3(L_3(x))$ for some additive characters $\psi_2, \psi_3$ of $\F_{p_0}$, since $L_2$ and $L_3$ are linearly independent. Absorbing $\psi_2, \psi_3$ into $F_2, F_3$ and applying Lemma~\ref{lem:vonNeumann} with $k = 8$, we see that each complete sum over $x \in \F_{p_0}^2$ is at most $p_0^2 \|f_1\|_{U^7(\F_{p_0})} \leqslant H^2 Y^{2 - c}$ in absolute value. Hence, for each $\varpi$, the remaining terms contribute
$$
\ll p_1^8 \cdot H^2 p_1^6 \cdot H^4 \cdot (\log Y)^{O(J)} \cdot H^2 Y^{2 - c} \ll H^8 p_1^{14} Y^{2 - c + o(1)}.
$$
Inserting these bounds into \eqref{eq:baseCS}, we obtain
$$
|\cS_1|^2 \ll H^6 Y^2 \cdot H^4 Y^{2 \alpha} \left( \frac{H^6 Y^2}{p_1} + H^8 p_1^{14} Y^{2 - c + o(1)} \right) \ll H^{18} Y^{4 + 2 \alpha + o(1)} \left(Y^{-\rho} + Y^{14 \rho - c}\right),
$$
since $p_1 \asymp Y^{\rho}$. Together with \eqref{eq:rounding}, this proves \eqref{eq:primitive}. Now the proof of Lemma~\ref{lem:column} is completed.

\section{A model for a convolution}\label{sec:model}
A convolution $C = \alpha * \beta$ of two sequences may have large Fourier coefficients near rationals with small denominators. Following Pouly \cite{Pouly}, we construct a model $G$ for $C$ which retains these frequencies, while averaging in the logarithm of the variable. The model has two descriptions: an additive one, which is useful in arithmetic progressions, and a multiplicative one, which gives a bound for the total mass of its expansion into characters and Mellin frequencies.

Throughout Sections~\ref{sec:model}--\ref{sec:uniformity}, $X$ is large, $0 < \gamma < 1/2$, $s \geqslant 3$ is an integer, $B_0 \geqslant 0$, and $U, V \geqslant 1$ satisfy $U V = X$ and $\min(U, V) \geqslant X^{\gamma}$. Let $\alpha_u$ and $\beta_v$ be complex sequences supported on $u \sim U$ and $v \sim V$, with $|\alpha_u| \leqslant \tau(u)^{B_0}$ and $|\beta_v| \leqslant \tau(v)^{B_0}$, and put
$$
C(n) := \sum_{u v = n} \alpha_u \beta_v.
$$
Thus $C$ is supported on $(X, 4X]$ and $|C(n)| \leqslant X^{o(1)}$. We fix $b_0$ with
\begin{equation}\label{eq:modelrange}
0 < b_0 < \min\left( \frac{\gamma}{10}, \frac{1}{100 \cdot 2^{s}} \right), \qquad R := X^{b_0}, \qquad T := R^2.
\end{equation}
The constants implied by $\ll$ and $O(\cdot)$ in Sections~\ref{sec:model}--\ref{sec:uniformity} may depend on $\gamma$, $s$, $b_0$, $B_0$ and on the fixed functions $\Psi$ and $\Phi$ below.

Let $\Psi$ be a fixed smooth function supported in $(1/2, 5)$ with $0 \leqslant \Psi \leqslant 1$ and $\Psi = 1$ on $[1, 4]$, and let $\Phi$ be a fixed smooth function supported in $(-1, 1)$ with $|\Phi| \leqslant 1$ and $\Phi(0) = 1$. We put
$$
\mathcal{K}(w) := \int_{-1}^{1} \Phi(t) e(t w) \dd t, \qquad \mathcal{K}_T(w) := T \mathcal{K}(T w) = \int_{-T}^{T} \Phi\left(\frac{t}{T}\right) e(t w) \dd t.
$$
Then $\mathcal{K}$ is a Schwartz function and $\int_{\R} \mathcal{K}(w) \dd w = \Phi(0) = 1$. For $k \geqslant 1$ we write
$$
\mathfrak{c}_k(n) := \sideset{}{^{*}}\sum_{h (\operatorname{mod} k)} e_k(h n)
$$
for the Ramanujan sum, where $\sideset{}{^{*}}\sum$ denotes a sum over reduced residues. For $n > 0$ we define
\begin{equation}\label{eq:model}
G(n) := \Psi\left(\frac{n}{X}\right) \sum_{k \leqslant R} \sum_{y \geqslant 1} \frac{C(y)}{y} \mathfrak{c}_k(n - y) \mathcal{K}_T\left(\log \frac{n}{y}\right),
\end{equation}
and we put $G(n) := 0$ for $n \leqslant 0$.
\begin{proposition}\label{prop:model}
Let $p_0$ be a prime with $1000 (s + 1) X < p_0 < 2000 (s + 1) X$. Then
\begin{equation}\label{eq:basicmodel}
\max_{n} |G(n)| \leqslant X^{o(1)}, \qquad \sup_{\theta \in \R/\Z} \left| \wh{C}(\theta) - \wh{G}(\theta) \right| \leqslant X^{1 + o(1)} R^{-1/2},
\end{equation}
and for $2 \leqslant j \leqslant s$ we have
\begin{equation}\label{eq:modelU}
\|C - G\|_{U^j(\F_{p_0})} \ll X^{-c_j},
\end{equation}
where $c_2 := b_0/5$ and
\begin{equation}\label{eq:cj}
c_j := \frac{c_{j-1}}{2^{2j + 5} \prod_{i = 1}^{j - 2} A_i} \qquad (3 \leqslant j \leqslant s),
\end{equation}
with $A_i$ defined in \eqref{eq:Aj}. Moreover, if $\mathcal{I}$ is an interval, then \eqref{eq:basicmodel} and \eqref{eq:modelU} remain true, with an additional factor $O(\log X)$ on the right-hand sides, when $C$ and $G$ are replaced by $C \mathbbm{1}_{\mathcal{I}}$ and $G \mathbbm{1}_{\mathcal{I}}$.
\end{proposition}
We prove \eqref{eq:basicmodel} in this section, and \eqref{eq:modelU} in Section~\ref{sec:uniformity}. The last assertion follows from the first ones. Indeed, both functions are supported on $(X/2, 5X) \subseteq (0, p_0)$, and on this range $\mathbbm{1}_{\mathcal{I}}$ is the indicator function of an interval of $\F_{p_0}$, which is a linear combination of additive characters of $\F_{p_0}$ with coefficients of total modulus $O(\log X)$. Thus the assertion for $\wh{C} - \wh{G}$ follows by translating $\theta$, and the assertion for the Gowers norms follows from Lemma~\ref{lem:gowersbasic} (iii).

\subsection{Fourier approximation}
For real $y \in [X, 4X]$ and $\theta \in \R$ we put
$$
D_y(\theta) := \frac{1}{y} \int_0^{\infty} \Psi\left(\frac{v}{X}\right) \mathcal{K}_T\left(\log \frac{v}{y}\right) e(-\theta v) \dd v, \qquad E_y(\theta) := e(y \theta) D_y(\theta).
$$
\begin{lemma}\label{lem:arch}
For every fixed integer $B \geqslant 1$ and for $X \leqslant y \leqslant 4X$ we have
\begin{equation}\label{eq:arch}
|D_y(\theta)| \ll_B \left(1 + \frac{X |\theta|}{T}\right)^{-B}, \qquad |E_y(\theta)| + y \left| \frac{\partial}{\partial y} E_y(\theta) \right| \ll 1, \qquad E_y(\theta) = 1 + O\left( \frac{1 + X|\theta|}{T} \right).
\end{equation}
\end{lemma}
\begin{proof}
The function $v \mapsto y^{-1} \Psi(v/X) \mathcal{K}_T(\log(v/y))$ has $L^1$ norm $O(1)$, and its $B$-th derivative has $L^1$ norm $O_B((T/X)^B)$, by the rapid decay of $\mathcal{K}$ and its derivatives. Integration by parts $B$ times gives the first bound. For the other bounds we substitute $w = T \log(v/y)$, which gives
$$
E_y(\theta) = \int_{\R} \mathcal{K}(w) \Psi\left(\frac{y e^{w/T}}{X}\right) e^{w/T} e\left(-\theta y (e^{w/T} - 1)\right) \dd w.
$$
On the support of the integrand $e^{w/T}$ lies between two positive constants, so that $|w| \ll T$. On the oscillatory factor, the operator $y \partial_y$ is equal to $T (1 - e^{-w/T}) \partial_w$. Integrating by parts in $w$ and using $T |1 - e^{-w/T}| \ll |w|$, we obtain the bound for $y \partial_y E_y(\theta)$. Finally, since $\Psi(y/X) = 1$ and $\int \mathcal{K} = 1$, the mean value theorem gives $E_y(\theta) - 1 \ll \int |\mathcal{K}(w)| (1 + X|\theta|) |w| T^{-1} \dd w \ll (1 + X|\theta|)/T$.
\end{proof}

We now prove the second estimate in \eqref{eq:basicmodel}. Let $\xi \in \R$. We expand $\mathfrak{c}_k$ and apply Poisson summation to the sum over $n$. Since $y \theta \equiv y \xi - y h/k \pmod 1$ for $\theta \in \xi - h/k + \Z$, we obtain
\begin{equation}\label{eq:poismodel}
\wh{G}(\xi) = \sum_{k \leqslant R} \sideset{}{^{*}}\sum_{h (\operatorname{mod} k)} \sum_{\theta \in \xi - h/k + \Z} \sum_{y} C(y) e(-y \xi) E_y(\theta).
\end{equation}
Distinct fractions $h/k$ with $k \leqslant R$ are separated by at least $R^{-2}$ modulo one, and $2 R^3/X < R^{-2}$. Hence at most one pair of a fraction $h/k$ and an element $\theta \in \xi - h/k + \Z$ satisfies $|\theta| \leqslant R^3/X$. For all other pairs we have $X|\theta|/T \geqslant R$, and by Lemma~\ref{lem:arch} with $B = 3$ their total contribution to \eqref{eq:poismodel} is $\ll X^{1 + o(1)} R^{2} \cdot R^{-3} = X^{1 + o(1)} R^{-1}$.

Suppose first that there is a pair with $|\theta| \leqslant 2R/X$. By Lemma~\ref{lem:arch}, its term is
$$
\sum_{y} C(y) e(-y \xi) \left(1 + O\left(\frac{R}{T}\right)\right) = \wh{C}(\xi) + O\left(X^{1 + o(1)} R^{-1}\right),
$$
and so $\wh{G}(\xi) - \wh{C}(\xi) \ll X^{1 + o(1)} R^{-1}$.

Otherwise, let $h/d$ be a reduced fraction with $1 \leqslant d \leqslant \lfloor X/R \rfloor$ and $|\xi - h/d| \leqslant 1/(d \lfloor X/R \rfloor)$, which exists by Dirichlet's theorem. If $d \leqslant R$, then $\xi - h/d$ would be a lift with $|\xi - h/d| \leqslant 2R/X$, so that $d > R$. For every $Z' > 0$, Cauchy--Schwarz inequality in $v$ gives
\begin{align}
\nonumber \left| \sum_{y \leqslant Z'} C(y) e(-y \xi) \right|^2 \leqslant&\ X^{o(1)} V \sum_{u, u' \sim U} \left| \sum_{\substack{v \sim V \\ u v, u' v \leqslant Z'}} e(-(u - u') v \xi) \right| \\
\nonumber \leqslant&\ X^{1 + o(1)} \left( V + \sum_{1 \leqslant h' \leqslant 2U} \min\left(V, \|h' \xi\|^{-1}\right) \right) \\
\nonumber \ll&\ X^{2 + o(1)} \left( \frac{1}{U} + \frac{1}{V} + \frac{1}{d} + \frac{d}{X} \right),
\end{align}
since the conditions $u v, u' v \leqslant Z'$ define an interval of $v$, and since the points $h' \xi$ with $h'$ in an interval of length $d/2$ are separated by at least $1/(2d)$ modulo one. As $d > R$, $d \leqslant X/R$ and $\min(U, V) \geqslant X^{\gamma} \geqslant R$, this is $\ll X^{2 + o(1)} R^{-1}$. In particular $\wh{C}(\xi) \ll X^{1 + o(1)} R^{-1/2}$. By partial summation and Lemma~\ref{lem:arch}, the same bound holds for the term in \eqref{eq:poismodel} with $|\theta| \leqslant R^3/X$, if it exists. Hence $\wh{G}(\xi) \ll X^{1 + o(1)} R^{-1/2}$, and the second estimate in \eqref{eq:basicmodel} follows.

\subsection{The multiplicative expansion}
In the following lemma, $\sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)}$ denotes a sum over primitive characters modulo $d$, including the trivial character of modulus one.
\begin{lemma}\label{lem:mellin}
There are measurable functions $B_{l, \chi} : [-T, T] \to \C$, defined for $l \leqslant R$ and for primitive characters $\chi$ modulo $d \leqslant R/l$, such that for every $n > 0$,
\begin{equation}\label{eq:mellin}
G(n) = \Psi\left(\frac{n}{X}\right) \sum_{\substack{l \leqslant R \\ l \mid n}} \sum_{d \leqslant R/l} \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} \int_{-T}^{T} B_{l, \chi}(t) \chi\left(\frac{n}{l}\right) e(t \log n) \dd t,
\end{equation}
and
\begin{equation}\label{eq:mass}
\max_{l \leqslant R} \sum_{d \leqslant R/l} \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} \int_{-T}^{T} |B_{l, \chi}(t)| \dd t \leqslant X^{o(1)}.
\end{equation}
\end{lemma}
By \eqref{eq:mellin}, \eqref{eq:mass} and the divisor bound, we have $|G(n)| \leqslant \tau(n) X^{o(1)} \leqslant X^{o(1)}$, which is the first estimate in \eqref{eq:basicmodel}. Clearly, \eqref{eq:mass} continues to hold if the functions $B_{l, \chi}$ are restricted to any measurable subset of the parameters.

We need a hybrid form of the multiplicative large sieve.
\begin{lemma}\label{lem:hybrid}
Let $T R^2 \leqslant N_1 \leqslant 4X$, and let $a_n$ be complex numbers supported on $n \sim N_1$ with $|a_n| \leqslant X^{o(1)}$. Then
\begin{equation}\label{eq:hybrid}
\sum_{d \leqslant R} \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} \int_{-T}^{T} \left| \sum_{n \sim N_1} \frac{a_n}{n} \chi(n) e(-t \log n) \right|^2 \dd t \leqslant X^{o(1)}.
\end{equation}
\end{lemma}
\begin{proof}
Let $\phi$ be the indicator function of $[0, 1/(3T)]$. Its Fourier transform $\wh{\phi}(t) = \int \phi(\sigma) e(-t \sigma) \dd \sigma$ satisfies $|\wh{\phi}(t)| \gg 1/T$ for $|t| \leqslant T$. For a fixed character $\chi$, the function $t \mapsto \wh{\phi}(t) \sum_n a_n n^{-1} \chi(n) e(-t \log n)$ is the Fourier transform of $\sigma \mapsto \sum_n a_n n^{-1} \chi(n) \phi(\sigma - \log n)$. By Plancherel's theorem, the left-hand side of \eqref{eq:hybrid} is
$$
\ll T^2 \int_{\R} \sum_{d \leqslant R} \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} \left| \sum_{\sigma - 1/(3T) \leqslant \log n \leqslant \sigma} \frac{a_n}{n} \chi(n) \right|^2 \dd \sigma.
$$
For each $\sigma$ the inner sum is over an interval of length $O(N_1/T)$, so that Lemma~\ref{lem:largesieve} bounds the sum over $d$ and $\chi$ by $O(R^2 + N_1/T)$ times the corresponding sum of $|a_n/n|^2$. Since each $n$ belongs to the interval for a set of $\sigma$ of measure $1/(3T)$, the left-hand side of \eqref{eq:hybrid} is
$$
\ll T (R^2 + N_1/T) \sum_{n \sim N_1} \frac{|a_n|^2}{n^2} \leqslant X^{o(1)} \frac{T R^2 + N_1}{N_1} \leqslant X^{o(1)}.
$$
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:mellin}]
For $k = d r$ and a primitive character $\chi$ modulo $d$, we put
$$
F_{k, \chi}(n) := \sideset{}{^{*}}\sum_{h (\operatorname{mod} k)} \chi(h) e_k(h n).
$$
The characters modulo $k$ are in bijection with the pairs $(d, \chi)$ with $d \mid k$ and $\chi$ primitive modulo $d$, so that the orthogonality of characters on the reduced residues modulo $k$ gives
$$
\mathfrak{c}_k(n - y) = \frac{1}{\varphi(k)} \sum_{d r = k} \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} F_{k, \chi}(n) \ov{F_{k, \chi}(y)}.
$$
We claim that
\begin{equation}\label{eq:gauss}
F_{d r, \chi}(n) = \tau(\chi) \sum_{\substack{l \mid r \\ l \mid n}} l \mu\left(\frac{r}{l}\right) \chi\left(\frac{r}{l}\right) \ov{\chi}\left(\frac{n}{l}\right),
\end{equation}
where $\tau(\chi)$ is the Gauss sum, so that $|\tau(\chi)|^2 = d$, also for $d = 1$. Indeed, since $\chi(h) = 0$ unless $(h, d) = 1$, we may replace the condition $(h, dr) = 1$ by $(h, r) = 1$, which we detect by M\"obius inversion. Writing $h = (r/l) h'$ with $l \mid r$, the sum over $h' (\operatorname{mod} d l)$ of $\chi(h') e_{d l}(h' n)$ vanishes unless $l \mid n$, in which case it equals $l \tau(\chi) \ov{\chi}(n/l)$. We do not need to assume that $(d, r) = 1$.

We insert \eqref{eq:gauss} into both factors and $\mathcal{K}_T(\log(n/y)) = \int_{-T}^{T} \Phi(t/T) e(t \log n - t \log y) \dd t$ into \eqref{eq:model}, and we replace $\chi$ by $\ov{\chi}$. This gives \eqref{eq:mellin}, where $B_{l, \chi}(t)$ is $\Phi(t/T)$ times
$$
\sum_{\substack{r \leqslant R/d \\ l \mid r}} \frac{d \, l \, \mu(r/l) \ov{\chi}(r/l)}{\varphi(d r)} \sum_{e \mid r} e \, \mu\left(\frac{r}{e}\right) \chi\left(\frac{r}{e}\right) \sum_{e \mid y} \frac{C(y)}{y} \ov{\chi}\left(\frac{y}{e}\right) e(-t \log y).
$$
To prove \eqref{eq:mass}, it suffices to show that for every $l \leqslant R$,
\begin{equation}\label{eq:masssum}
\sum_{\substack{r \leqslant R \\ l \mid r}} \sum_{d \leqslant R/r} \frac{d l}{\varphi(d r)} \sum_{e \mid r} e \sideset{}{^{*}}\sum_{\chi (\operatorname{mod} d)} \int_{-T}^{T} \left| \sum_{e \mid y} \frac{C(y)}{y} \chi\left(\frac{y}{e}\right) e(-t \log y) \right| \dd t \leqslant X^{o(1)}.
\end{equation}
In the innermost sum we write $y = u v$, $e_1 := (u, e)$ and $e_2 := e/e_1$. Then $u = e_1 u'$ with $(u', e_2) = 1$, and the condition $e \mid u v$ is equivalent to $v = e_2 v'$. Moreover $\chi(y/e) = \chi(u') \chi(v')$. Hence the innermost sum is $e^{-1} e(-t \log e)$ times a sum over the $\tau(e)$ factorizations $e = e_1 e_2$ of products of two sums of the shape \eqref{eq:hybrid}, with $a_{u'} = \alpha_{e_1 u'} \mathbbm{1}_{(u', e_2) = 1}$ and $a_{v'} = \beta_{e_2 v'}$, over $u' \sim U/e_1$ and $v' \sim V/e_2$ respectively. Both lengths are at least $X^{\gamma}/R \geqslant T R^2$ by \eqref{eq:modelrange}. By Cauchy--Schwarz inequality in $d$, $\chi$ and $t$ and by Lemma~\ref{lem:hybrid}, the sum over $d \leqslant R/r$, $\chi$ and $t$ of the absolute value of the innermost sum is at most $X^{o(1)}/e$. Since $d/\varphi(d r) \leqslant X^{o(1)}/r$, the left-hand side of \eqref{eq:masssum} is
$$
\leqslant X^{o(1)} \sum_{\substack{r \leqslant R \\ l \mid r}} \frac{l}{r} \tau(r) \leqslant X^{o(1)}.
$$
Now the proof of Lemma~\ref{lem:mellin} is completed.
\end{proof}

\section{Large conductors or large Mellin frequencies}\label{sec:high}
At successive steps of the induction in Section~\ref{sec:uniformity}, we split the model $G$ at different heights. In this section we bound the Gowers norms of the part with large parameters.
\begin{lemma}\label{lem:high}
Let $2 \leqslant j \leqslant s$, $D := 2^j$ and $1 \leqslant Z \leqslant T$, and let $p_0$ be as in Proposition~\ref{prop:model}. Let $G_{\mathrm{high}}$ be the function obtained by restricting the parameters $(l, \chi, t)$ in \eqref{eq:mellin} to a measurable set on which $\max(d, |t|) \geqslant Z$, where $d$ is the modulus of $\chi$. Then
\begin{equation}\label{eq:high}
\|G_{\mathrm{high}}\|_{U^j(\F_{p_0})} \ll X^{o(1)} Z^{-\delta_j}, \qquad \delta_j := \frac{1}{48 D (D - 1)^2 (j + 1)}.
\end{equation}
\end{lemma}

\subsection{Local and real Gowers norms}
\begin{lemma}\label{lem:local}
Let $j \geqslant 2$ and $D = 2^j$. For every primitive character $\chi$ modulo $d$ we have
\begin{equation}\label{eq:local}
\|\chi\|_{U^j(\Z/d\Z)} \ll_j d^{-b_j + o(1)}, \qquad b_j := \frac{1}{6 D (D - 1)}.
\end{equation}
\end{lemma}
\begin{proof}
By the Chinese remainder theorem, $\chi$ is a product of primitive characters modulo the prime powers $p^e \| d$, and the Gowers norm of such a product is the product of the Gowers norms of the factors. Since a bound $O_j(1)$ at each prime factor of $d$ costs only $d^{o(1)}$, it suffices to show that $\|\chi\|_{U^j(\Z/p^e\Z)} \ll_j p^{-e b_j}$ for every primitive character $\chi$ modulo a prime power $p^e$. We write $L_{\omega} := x + \omega \cdot h$ for $\omega \in \{0, 1\}^j$.

Suppose first that $e = 1$. Then $\chi$ is non-trivial, of order $m \geqslant 2$ say, and $\ov{\chi}(y) = \chi(y^{m - 1})$ for all $y \in \F_p$. For all $h \in \F_p^j$ outside a set of proportion at most $D^2/p$, the $D$ elements $\omega \cdot h$ are distinct. For such $h$ we have $\prod_{\omega} \cC^{|\omega|} \chi(L_{\omega}) = \chi(f_h(x))$, where
$$
f_h(x) := \prod_{|\omega| \text{ even}} (x + \omega \cdot h) \prod_{|\omega| \text{ odd}} (x + \omega \cdot h)^{m - 1}
$$
has $D$ distinct roots, among which the root $x = 0$ is simple. Thus $f_h$ is not a constant multiple of an $m$-th power, and Lemma~\ref{lem:weilchar} gives $|\sum_{x} \chi(f_h(x))| \leqslant (D - 1) \sqrt{p}$. Hence $\|\chi\|_{U^j(\F_p)}^D \leqslant D^2/p + (D - 1) p^{-1/2}$, and the claim follows since $1/(2D) \geqslant b_j$.

Now let $e \geqslant 2$ and $k := \lfloor e/2 \rfloor$, so that $k \geqslant e/3$. Since $2(e - k) \geqslant e$, the map $y \mapsto 1 + p^{e - k} y$ is an injective homomorphism from $\Z/p^k\Z$ to the group of units modulo $p^e$. Hence there is an integer $u$ with $\chi(1 + p^{e - k} y) = e_{p^k}(u y)$ for all $y$, and $p \nmid u$, since the primitive character $\chi$ is non-trivial on the units $1 + p^{e - 1} y$. If all $L_{\omega}$ are units, then for $z \in \Z/p^k\Z$ we have
$$
\prod_{\omega} \cC^{|\omega|} \chi(L_{\omega} + p^{e - k} z) = e_{p^k}\left( u z \sum_{\omega} (-1)^{|\omega|} \ov{L_{\omega}} \right) \prod_{\omega} \cC^{|\omega|} \chi(L_{\omega}),
$$
where $\ov{L_{\omega}}$ denotes the inverse of $L_{\omega}$ modulo $p^k$. Replacing $x$ by $x + p^{e - k} z$ and averaging over $z$, we find that
$$
\|\chi\|_{U^j(\Z/p^e\Z)}^D \leqslant \mathbb{P}_{x, h}\left( P_h(x) \equiv 0 \pmod{p^k} \right), \qquad P_h(x) := \sum_{\omega} (-1)^{|\omega|} \prod_{\nu \neq \omega} (x + \nu \cdot h),
$$
where $x$ and $h$ are uniformly distributed modulo $p^e$. The polynomial $P_h(x)$ has integer coefficients and degree at most $D - 1$, and its coefficient of $x^{D - 1 - j}$ is $j! \, h_1 \cdots h_j$. Indeed, $P_h(x) = \prod_{\nu} (x + \nu \cdot h) \sum_{\omega} (-1)^{|\omega|} (x + \omega \cdot h)^{-1}$, and in the expansion of the last sum at infinity, all moments $\sum_{\omega} (-1)^{|\omega|} (\omega \cdot h)^i$ with $i < j$ vanish, while for $i = j$ only the monomial $h_1 \cdots h_j$ survives, with coefficient $(-1)^j j!$. This is an identity of polynomials in $x$ and $h$, so it also holds if some of the $\nu \cdot h$ coincide.

Except for a proportion $\ll_j p^{-e/(6j)}$ of the $h$, we have $v_p(j! \, h_1 \cdots h_j) < e/6$, since $p^{v_p(j!)} \leqslant j!$ and otherwise some $h_i$ would have $v_p(h_i) \geqslant (e/6 - \log_p j!)/j$. For the other $h$, let $v$ be the least $p$-adic valuation of a coefficient of $P_h$, so that $v < e/6$ and $k - v > e/6$, and put $w := \lceil (k - v)/(D - 1) \rceil$. We claim that the solutions of $p^{-v} P_h(x) \equiv 0 \pmod{p^{k - v}}$ lie in at most $D - 1$ residue classes modulo $p^w$. Otherwise, choose solutions $x_1, \ldots, x_D$ which are pairwise incongruent modulo $p^w$. By Lagrange interpolation, since $p^{-v} P_h$ has degree at most $D - 1$,
$$
p^{-v} P_h(x) = \sum_{i = 1}^{D} p^{-v} P_h(x_i) \prod_{l \neq i} \frac{x - x_l}{x_i - x_l}.
$$
Each denominator has $p$-adic valuation at most $(D - 1)(w - 1) < k - v$, while $v_p(p^{-v} P_h(x_i)) \geqslant k - v$. Hence all coefficients of $p^{-v} P_h$ are divisible by $p$, which contradicts the definition of $v$. It follows that for these $h$ the proportion of $x$ with $P_h(x) \equiv 0 \pmod{p^k}$ is at most $(D - 1) p^{-w} \leqslant (D - 1) p^{-e/(6(D - 1))}$. Since $D - 1 \geqslant j$, we obtain $\|\chi\|_{U^j(\Z/p^e\Z)}^D \ll_j p^{-e/(6(D - 1))}$, and the claim follows.
\end{proof}

\begin{lemma}\label{lem:step}
Let $j \geqslant 2$, $D = 2^j$, let $\chi$ be a character modulo $d$ and let $b', v$ be integers. Then
\begin{equation}\label{eq:step}
\left\| \chi(v + b' \cdot) \right\|_{U^j(\Z/d\Z)} \leqslant (b', d)^{(j + 1)/D} \|\chi\|_{U^j(\Z/d\Z)}.
\end{equation}
The same holds with $\Z/d\Z$ replaced by $\Z/d'\Z$ for every multiple $d'$ of $d$.
\end{lemma}
\begin{proof}
Put $g := (b', d)$. As $x$ and $h_1, \ldots, h_j$ run over $\Z/d\Z$, the elements $v + b' x$ and $b' h_i$ run uniformly over the class $v \pmod g$ and over the multiples of $g$ respectively. Hence the $D$-th power of the left-hand side of \eqref{eq:step} is the average of $\prod_{\omega} \cC^{|\omega|} \chi(y + \omega \cdot k)$ over $y, k_1, \ldots, k_j$ modulo $d$, conditioned on $y + \omega \cdot k \equiv v \pmod{g}$ for all $\omega$. The probability of this condition is $g^{-j - 1}$. Thus the $D$-th power is $g^{j + 1} \|\chi \mathbbm{1}_{\cdot \equiv v (\operatorname{mod} g)}\|_{U^j(\Z/d\Z)}^D$, and Lemma~\ref{lem:gowersbasic} (iii) gives the claim, since the indicator function of a residue class modulo $g$ is a combination of additive characters modulo $d$ with coefficients of total modulus one. The last assertion holds since the Gowers norm of a $d$-periodic function is the same on $\Z/d\Z$ and on $\Z/d'\Z$.
\end{proof}

For real $t$ we put $f_t(v) := \Psi(v) e(t \log v)$ for $v > 0$ and $f_t(v) := 0$ for $v \leqslant 0$.
\begin{lemma}\label{lem:real}
Let $j \geqslant 2$ and $D = 2^j$. Then
\begin{equation}\label{eq:real}
\|f_t\|_{U^j(\R)} \ll_j (1 + |t|)^{-b'_j}, \qquad b'_j := \frac{1}{2 j D}.
\end{equation}
\end{lemma}
\begin{proof}
We may assume that $|t| \geqslant 2$. The integrand in the definition of $\|f_t\|_{U^j(\R)}^D$ vanishes unless $1/2 < x < 5$ and $|h_i| < 5$ for all $i$. The region where $\min_i |h_i| \leqslant |t|^{-1/(2j)}$ has volume $O_j(|t|^{-1/(2j)})$ there. For fixed $h$ with $\min_i |h_i| > |t|^{-1/(2j)}$, the integrand is non-zero only on the interval of $x$ on which all $x + \omega \cdot h$ lie in $(1/2, 5)$, and there it is $w_h(x) e(t \phi_h(x))$ with a weight $w_h$ of bounded variation and with
$$
\phi_h'(x) = \sum_{\omega} \frac{(-1)^{|\omega|}}{x + \omega \cdot h} = j! \left( \prod_{i = 1}^{j} h_i \right) \int_{[0, 1]^j} (x + u \cdot h)^{-j - 1} \dd u.
$$
Since $x + u \cdot h$ lies in the convex hull of the points $x + \omega \cdot h$, the derivative $\phi_h'$ is monotone and satisfies $|\phi_h'(x)| \gg_j \prod_i |h_i| > |t|^{-1/2}$. The first derivative test gives the bound $O_j(|t|^{-1/2})$ for the integral over $x$. Hence $\|f_t\|_{U^j(\R)}^D \ll_j |t|^{-1/(2j)}$.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:high}}
We write $L_{\omega} := x + \omega \cdot h$. Since $G_{\mathrm{high}}$ is supported on $(X/2, 5X)$ and $p_0 > 1000(j + 1) X$, there is no wrap-around in a contributing cube: if all vertices of a cube in $\F_{p_0}$ lie in the support, then $x$ and the differences $h_i$ have integer representatives with $x \in (X/2, 5X)$ and $|h_i| < 5X$, and then all the integers $L_{\omega}$ are less than $p_0/2$ in absolute value. Hence
$$
\|G_{\mathrm{high}}\|_{U^j(\F_{p_0})}^D = p_0^{-j - 1} \sum_{(x, h) \in \Z^{j + 1}} \prod_{\omega} \cC^{|\omega|} G_{\mathrm{high}}(L_{\omega}).
$$
We insert \eqref{eq:mellin} at each vertex, with parameters $(l_{\omega}, \chi_{\omega}, t_{\omega})$, where $\chi_{\omega}$ is a primitive character modulo $d_{\omega}$. For fixed parameters we put
$$
F_{\omega}(y) := \mathbbm{1}_{l_{\omega} \mid y} \chi_{\omega}\left(\frac{y}{l_{\omega}}\right), \qquad P := \prod_{\omega} l_{\omega} d_{\omega} \leqslant R^D, \qquad C_{*} := \E_{(x, h) (\operatorname{mod} P)} \prod_{\omega} \cC^{|\omega|} F_{\omega}(L_{\omega}),
$$
and
$$
\mathcal{I}(\mathbf{t}) := \int_{\R^{j + 1}} \prod_{\omega} \cC^{|\omega|} f_{t_{\omega}}(\xi + \omega \cdot \eta) \dd \xi \dd \eta.
$$
The functions $F_{\omega}$ are periodic modulo $P$. We split the sum over $(x, h)$ into residue classes modulo $P$ and compare each sum over a class with an integral. The function $\prod_{\omega} \cC^{|\omega|} \Psi(L_{\omega}/X) e(t_{\omega} \log L_{\omega})$ is supported in a box of side $O(X)$ and its gradient is $O_j((1 + T)/X)$. After the change of variables $(x, h) = X(\xi, \eta)$, we obtain that the contribution of fixed parameters to $\|G_{\mathrm{high}}\|_{U^j}^D$ is, up to a factor of modulus one, the product of $\prod_{\omega} \cC^{|\omega|} B_{l_{\omega}, \chi_{\omega}}(t_{\omega})$ and
\begin{equation}\label{eq:cubeseparate}
\left(\frac{X}{p_0}\right)^{j + 1} C_{*} \mathcal{I}(\mathbf{t}) + O_j\left( \frac{P (1 + T)}{X} \right).
\end{equation}
By \eqref{eq:mass}, summed over $l_{\omega} \leqslant R$, the total contribution of the error term is $\ll X^{o(1)} R^{D} \cdot R^{D} (1 + T)/X \leqslant X^{-1/2}$, by \eqref{eq:modelrange}.

Let $\rho(\mathbf{l})$ denote the density of the $(x, h) \in \Z^{j + 1}$ with $l_{\omega} \mid L_{\omega}$ for all $\omega$, so that $|C_{*}| \leqslant \rho(\mathbf{l})$. Put $\tau_R(y) := \sum_{l \leqslant R} \mathbbm{1}_{l \mid y}$. For every fixed integer $k \geqslant 1$, expanding $\tau_R(y)^k$ into indicator functions of multiples of least common multiples gives
\begin{equation}\label{eq:tauR}
\E_{y} \tau_R(y)^k \leqslant \prod_{p \leqslant R} \left(1 + \sum_{v \geqslant 1} \frac{(v + 1)^k}{p^v}\right) \ll_k (\log R)^{2^k},
\end{equation}
where $y$ is uniformly distributed modulo the least common multiple of the integers up to $R$. Since each $L_{\omega}$ is uniformly distributed, H\"older's inequality gives $\sum_{\mathbf{l}} \rho(\mathbf{l}) \leqslant \E_y \tau_R(y)^D \leqslant X^{o(1)}$. Also $|\mathcal{I}(\mathbf{t})| \ll 1$.

We split the parameters at the vertex $\omega = 0$ according to whether $|t_0| \geqslant Z$, or $|t_0| < Z$ and $d_0 \geqslant Z$.

\textit{Case 1: $|t_0| \geqslant Z$.} By Lemma~\ref{lem:gowersbasic} (i) on $\R$ and Lemma~\ref{lem:real}, we have $|\mathcal{I}(\mathbf{t})| \ll \|f_{t_0}\|_{U^j(\R)} \ll Z^{-b'_j}$. Using $|C_{*}| \leqslant \rho(\mathbf{l})$, \eqref{eq:mass} at every vertex and $\sum_{\mathbf{l}} \rho(\mathbf{l}) \leqslant X^{o(1)}$, we see that these parameters contribute $\ll X^{o(1)} Z^{-b'_j}$.

\textit{Case 2: $d_0 \geqslant Z$.} Put $P_{*} := \prod_{\omega} l_{\omega}$ and $b' := \prod_{\omega \neq 0} l_{\omega}$. We fix a residue class $(x_0, h_0)$ modulo $P_{*}$ satisfying all the divisibilities $l_{\omega} \mid L_{\omega}$, and we write $(x, h) = (x_0, h_0) + P_{*}(z, k)$, where $(z, k)$ runs over the residues modulo $P/P_{*}$. Then the factor at the origin is $\chi_0(x_0/l_0 + b' z)$, and every other factor is a $1$-bounded function of $z + \omega \cdot k$ on $\Z/(P/P_{*})\Z$. By Lemma~\ref{lem:gowersbasic} (i), Lemma~\ref{lem:step} and Lemma~\ref{lem:local}, the conditional average is bounded by $(d_0, b')^{(j + 1)/D} d_0^{-b_j + o(1)}$, and so
$$
|C_{*}| \ll \rho(\mathbf{l}) (d_0, b')^{(j + 1)/D} d_0^{-b_j + o(1)}.
$$
Let $\zeta := b_j D/(4(j + 1))$. The parameters with $(d_0, b') \leqslant Z^{\zeta}$ satisfy
$$
|C_{*}| \ll \rho(\mathbf{l}) Z^{b_j/4} d_0^{-b_j + o(1)} \leqslant \rho(\mathbf{l}) Z^{-3 b_j/4 + o(1)},
$$
and as in Case 1 they contribute $\ll X^{o(1)} Z^{-3 b_j/4}$.

Now let $(d_0, b') > Z^{\zeta}$. Since $b'$ is a product of $D - 1$ factors, we have $(d_0, l_{\omega}) > Z_1 := Z^{\zeta/(D - 1)}$ for some $\omega \neq 0$, and hence $L_{\omega}$ is divisible by a divisor of $d_0$ larger than $Z_1$. We fix $l_0$ and $d_0$ and bound $|C_{*}| \leqslant \rho(\mathbf{l})$. Then
$$
\sum_{\substack{(l_{\omega})_{\omega \neq 0} \\ (d_0, b') > Z^{\zeta}}} \rho(\mathbf{l}) \leqslant \E_{x, h}\left( \mathbbm{1}_{l_0 \mid x} \mathbbm{1}_{\mathcal{A}} \prod_{\omega \neq 0} \tau_R(L_{\omega}) \right),
$$
where $\mathcal{A}$ is the event that some $L_{\omega}$ with $\omega \neq 0$ is divisible by a divisor of $d_0$ larger than $Z_1$. Conditionally on $l_0 \mid x$, each $L_{\omega}$ with $\omega \neq 0$ is still uniformly distributed, since one of the increments has coefficient one. Hence the conditional probability of $\mathcal{A}$ is at most $(D - 1) \tau(d_0)/Z_1$, while the conditional second moment of $\prod_{\omega \neq 0} \tau_R(L_{\omega})$ is at most $X^{o(1)}$ by H\"older's inequality and \eqref{eq:tauR}. By Cauchy--Schwarz inequality, the last sum is $\ll X^{o(1)} l_0^{-1} Z_1^{-1/2}$, uniformly in $d_0$. We use \eqref{eq:mass} first at the vertices $\omega \neq 0$, then at the origin, and finally we sum $1/l_0$ over $l_0 \leqslant R$. Thus these parameters contribute $\ll X^{o(1)} Z_1^{-1/2}$.

Collecting the bounds, we obtain
$$
\|G_{\mathrm{high}}\|_{U^j(\F_{p_0})}^D \ll X^{o(1)} \left( Z^{-b'_j} + Z^{-3 b_j/4} + Z^{-\zeta/(2(D - 1))} \right) + X^{-1/2}.
$$
Since $Z \leqslant T \leqslant X^{1/50}$ and
$$
\frac{\zeta}{2(D - 1)} = \frac{1}{48 (j + 1)(D - 1)^2} \leqslant \min\left( b'_j, \frac{3 b_j}{4} \right),
$$
this proves \eqref{eq:high}. Now the proof of Lemma~\ref{lem:high} is completed.

\section{Uniformity of the remainder}\label{sec:uniformity}
In this section we prove \eqref{eq:modelU}. We put $F := C - G$ and $\mathcal{H} := \F_{p_0}$, and we use the normalized Fourier transform on $\mathcal{H}$. By \eqref{eq:basicmodel} we have $\max_x |F(x)| \leqslant X^{o(1)}$.

\subsection{The induction}
Since $F$ is supported on $(0, p_0)$, its Fourier transform on $\mathcal{H}$ is $p_0^{-1} (\wh{C} - \wh{G})(\xi/p_0)$. By Lemma~\ref{lem:gowersbasic} (v), Parseval's identity and \eqref{eq:basicmodel},
$$
\|F\|_{U^2(\mathcal{H})}^4 = \sum_{\xi \in \mathcal{H}} |\wh{F}(\xi)|^4 \leqslant \max_{\xi} |\wh{F}(\xi)|^2 \E_x |F(x)|^2 \leqslant X^{o(1)} R^{-1}.
$$
Hence $\|F\|_{U^2(\mathcal{H})} \ll X^{-b_0/5} = X^{-c_2}$.

Now let $3 \leqslant j \leqslant s$, $D := 2^j$, and suppose that $\|F\|_{U^{j - 1}(\mathcal{H})} \ll X^{-c_{j - 1}}$. For functions $f, F_1 : \mathcal{H} \to \C$ we put
$$
\cU_j(f; F_1) := \E_{x, h_1, \ldots, h_j \in \mathcal{H}} f(x) \prod_{0 \neq \omega \in \{0, 1\}^j} \cC^{|\omega|} F_1(x + \omega \cdot h).
$$
Let $Z := X^{c_{j - 1}/4}$, so that $1 \leqslant Z \leqslant T$, and write $G = G_{\mathrm{low}} + G_{\mathrm{high}}$, where $G_{\mathrm{low}}$ is obtained by restricting the parameters in \eqref{eq:mellin} to $\max(d, |t|) < Z$. Then
\begin{equation}\label{eq:threeparts}
\|F\|_{U^j(\mathcal{H})}^D = \cU_j(F; F) = \cU_j(C; F) - \cU_j(G_{\mathrm{low}}; F) - \cU_j(G_{\mathrm{high}}; F).
\end{equation}
By Lemma~\ref{lem:gowersbasic} (i), Lemma~\ref{lem:high} and $\|F\|_{U^j} \leqslant X^{o(1)}$, we have
\begin{equation}\label{eq:highpart}
|\cU_j(G_{\mathrm{high}}; F)| \leqslant \|G_{\mathrm{high}}\|_{U^j} \|F\|_{U^j}^{D - 1} \ll X^{o(1)} Z^{-\delta_j} = X^{-c_{j - 1} \delta_j/4 + o(1)}.
\end{equation}
In the next two subsections we show that
\begin{equation}\label{eq:Cpart}
|\cU_j(C; F)| \ll X^{-c_{j - 1}/(2^{j + 4} \prod_{i = 1}^{j - 2} A_i) + o(1)}
\end{equation}
and
\begin{equation}\label{eq:lowpart}
|\cU_j(G_{\mathrm{low}}; F)| \ll X^{o(1)} Z^{1 + 4/D} X^{-c_{j - 1}} \leqslant X^{-c_{j - 1}/2 + o(1)}.
\end{equation}
Since $A_i \geqslant 2 P_i \geqslant 2^{14}$ for all $i \geqslant 1$, we have $2^{j + 2} \prod_{i = 1}^{j - 2} A_i \geqslant 1/\delta_j$, so that the exponent in \eqref{eq:Cpart} is the smallest of the three. Inserting \eqref{eq:highpart}, \eqref{eq:Cpart} and \eqref{eq:lowpart} into \eqref{eq:threeparts}, we obtain
$$
\|F\|_{U^j(\mathcal{H})} \ll X^{-c_{j - 1}/(2^{2j + 4} \prod_{i = 1}^{j - 2} A_i) + o(1)} \ll X^{-c_j}.
$$
By induction, this proves \eqref{eq:modelU}, and hence Proposition~\ref{prop:model}.

\subsection{The convolution vertex}
In $\cU_j(C; F)$ we write $x = u v$ and change variables to $y := u v + h_1$ and $w_i := h_i - h_1$, so that $w_1 = 0$. A vertex $\omega \neq 0$ of weight $k := |\omega|$ then has the argument
$$
u v + \omega \cdot h = k \left( y + \frac{1 - k}{k} u v \right) + \omega \cdot w.
$$
Grouping the factors according to $k$, as in [\cite{Pei}, Lemma 5.10], we obtain
$$
\cU_j(C; F) = \frac{1}{p_0} \E_{w} \sum_{u \sim U} \sum_{v \sim V} \alpha_u \beta_v \E_{y \in \mathcal{H}} \prod_{k = 1}^{j} \Phi_{k, w}\left(y + \frac{1 - k}{k} u v\right), \qquad \Phi_{k, w}(z) := \prod_{|\omega| = k} \cC^{k} F(k z + \omega \cdot w),
$$
where $w = (0, w_2, \ldots, w_j)$ is uniformly distributed. The $j$ slopes $(1 - k)/k$ are distinct elements of $\mathcal{H}$, and $\Phi_{j, w}(z) = \cC^j F(j z + w_2 + \cdots + w_j)$ is a single dilate and translate of $F$ or $\ov{F}$, so that $\|\Phi_{j, w}\|_{U^{j - 1}} = \|F\|_{U^{j - 1}} \ll X^{-c_{j - 1}}$ by Lemma~\ref{lem:gowersbasic} (v). We divide the functions $\Phi_{k, w}$ and the coefficients $\alpha_u, \beta_v$ by upper bounds $X^{o(1)}$ for their absolute values, and we apply Theorem~\ref{thm:Pei} with $s = j$, $c = c_{j - 1}/2 < \gamma$ and with $(M, N) = (U, V)$ or $(V, U)$, so that $M \leqslant N$ and $M N = X$. Since $X/p_0 \ll 1$, this gives
$$
|\cU_j(C; F)| \ll X^{-\varepsilon_{j - 2}(c_{j - 1}/2, \gamma)/2^j + o(1)},
$$
and \eqref{eq:Peibound} gives \eqref{eq:Cpart}.

\subsection{Small conductors and small Mellin frequencies}
For $h = (h_1, \ldots, h_{j-2}) \in \mathcal{H}^{j - 2}$ we use the iterated difference $\Delta_h$ defined in Section~\ref{sec:prelim}. The following estimate is a form of [\cite{Pei}, Lemma 5.7].
\begin{lemma}\label{lem:mixed}
Let $j \geqslant 3$, $D = 2^j$, and let $f, F_1 : \mathcal{H} \to \C$. Put
$$
\mathcal{M}(f) := \sum_{\xi \in \mathcal{H}} \max_{h \in \mathcal{H}^{j - 2}} \left| \wh{\Delta_h f}(\xi) \right|^2.
$$
Then
\begin{equation}\label{eq:mixed}
|\cU_j(f; F_1)| \leqslant \mathcal{M}(f)^{2/D} \|F_1\|_{U^{j - 1}} \|F_1\|_{U^j}^{D - 2}.
\end{equation}
\end{lemma}
\begin{proof}
Applying Cauchy--Schwarz inequality to the two opposite faces $\omega_j = 0$ and $\omega_j = 1$ of the cube, we obtain
$$
|\cU_j(f; F_1)|^2 \leqslant \|F_1\|_{U^j}^D \E_{y} \left| \cU_{j - 1}(\Delta_y f; \Delta_y F_1) \right|.
$$
For $j = 3$ we use Fourier inversion on $\mathcal{H}$, which gives $|\cU_2(\Delta_y f; \Delta_y F_1)| \leqslant \sum_{\xi} a(\xi) |\wh{\Delta_y F_1}(\xi)|^3$ with $a(\xi) := \max_{y} |\wh{\Delta_y f}(\xi)|$. By Parseval's identity and Cauchy--Schwarz inequality,
$$
\E_y |\wh{\Delta_y F_1}(\xi)|^2 = \sum_{\alpha} |\wh{F_1}(\alpha)|^2 |\wh{F_1}(\alpha - \xi)|^2 \leqslant \|F_1\|_{U^2}^4.
$$
Hence, by Cauchy--Schwarz inequality and Lemma~\ref{lem:gowersbasic} (iv), (v),
$$
\E_y |\cU_2(\Delta_y f; \Delta_y F_1)| \leqslant \mathcal{M}(f)^{1/2} \left( \sum_{\xi} \E_y |\wh{\Delta_y F_1}(\xi)|^2 \E_y |\wh{\Delta_y F_1}(\xi)|^4 \right)^{1/2} \leqslant \mathcal{M}(f)^{1/2} \|F_1\|_{U^2}^2 \|F_1\|_{U^3}^4,
$$
which proves \eqref{eq:mixed} for $j = 3$. For $j \geqslant 4$ we apply \eqref{eq:mixed} with $j - 1$ in place of $j$ to $\Delta_y f$ and $\Delta_y F_1$, noting that $\mathcal{M}(\Delta_y f) \leqslant \mathcal{M}(f)$ with the same envelope. H\"older's inequality in $y$ with exponents $D/4$ and $D/(D - 4)$ and Lemma~\ref{lem:gowersbasic} (iv) give
\begin{align}
\nonumber \E_y |\cU_{j - 1}(\Delta_y f; \Delta_y F_1)| \leqslant&\ \mathcal{M}(f)^{4/D} \left( \E_y \|\Delta_y F_1\|_{U^{j - 2}}^{D/4} \right)^{4/D} \left( \E_y \|\Delta_y F_1\|_{U^{j - 1}}^{D/2} \right)^{(D - 4)/D} \\
\nonumber =&\ \mathcal{M}(f)^{4/D} \|F_1\|_{U^{j - 1}}^2 \|F_1\|_{U^j}^{D - 4},
\end{align}
and \eqref{eq:mixed} follows.
\end{proof}

\begin{lemma}\label{lem:envelope}
Let $3 \leqslant j \leqslant s$, $D = 2^j$ and $1 \leqslant Z \leqslant T$. Then $\mathcal{M}(G_{\mathrm{low}}) \leqslant X^{o(1)} Z^{D/2 + 2}$.
\end{lemma}
\begin{proof}
Let $k := D/4 = 2^{j - 2}$ and fix $h \in \mathcal{H}^{j - 2}$. For $\omega \in \{0, 1\}^{j - 2}$ let $r_{\omega}$ be the centred representative of $\omega \cdot h$, so that $r_0 = 0$. In a non-zero value of $\Delta_h G_{\mathrm{low}}(x)$, the factor at the origin forces the centred representative of $x$ to lie in $(X/2, 5X)$, and since any difference of two points of the support is already centred, $x$ lies in the intersection of the intervals $(X/2 - r_{\omega}, 5X - r_{\omega})$ and all the arguments are the integers $x + r_{\omega}$. We insert \eqref{eq:mellin}, restricted to $\max(d, |t|) < Z$, at each of the $k$ factors. For fixed parameters, each factor $\mathbbm{1}_{l \mid x + r} \chi((x + r)/l)$ is a linear combination of at most $d \leqslant Z$ indicator functions of residue classes modulo $l d$, with coefficients of modulus at most one. The intersection of $k$ such classes is empty or a single class modulo $m := \operatorname{lcm}_{\omega}(l_{\omega} d_{\omega}) \leqslant R^k$. The product of the smooth weights $\Psi((x + r_{\omega})/X) e(t_{\omega} \log(x + r_{\omega}))$ has total variation $O_j(1 + Z)$ on the intersection of the intervals. Expanding the single residue class into additive characters modulo $m$ and summing by parts, we find that for fixed parameters the Fourier transform at $\xi$ is
$$
\ll Z^{k + 1} \frac{1}{m} \sum_{b' (\operatorname{mod} m)} \frac{1}{1 + X \|\xi/p_0 - b'/m\|}.
$$
For fixed $m$, each $l_{\omega}$ divides $m$, so there are at most $\tau(m)^k \leqslant X^{o(1)}$ choices of $(l_{\omega})_{\omega}$, and after fixing these divisors we use \eqref{eq:mass} to sum over all remaining parameters. Hence, uniformly in $h$,
$$
\left| \wh{\Delta_h G_{\mathrm{low}}}(\xi) \right| \leqslant X^{o(1)} Z^{k + 1} \sum_{m \leqslant R^k} \frac{1}{m} \sum_{b' (\operatorname{mod} m)} \frac{1}{1 + X \|\xi/p_0 - b'/m\|}.
$$
After reducing the fractions $b'/m$, a reduced fraction $b''/q$ receives the weight $\sum_{m \leqslant R^k,\, q \mid m} 1/m \ll (\log X)/q$. These fractions are separated by at least $R^{-2k} \geqslant 1/X$. Hence for the kernel $(1 + X \|\xi/p_0 - b''/q\|)^{-1}$, the sum over the fractions at each $\xi$ and the sum over $\xi \in \mathcal{H}$ at each fraction are both $O(\log X)$. By Cauchy--Schwarz inequality with these weights, we obtain
$$
\mathcal{M}(G_{\mathrm{low}}) \leqslant X^{o(1)} Z^{2k + 2} (\log X)^4 \sum_{q \leqslant R^k} \frac{\varphi(q)}{q^2} \leqslant X^{o(1)} Z^{D/2 + 2}.
$$
\end{proof}
By Lemma~\ref{lem:mixed}, Lemma~\ref{lem:envelope}, the induction hypothesis and $\|F\|_{U^j} \leqslant X^{o(1)}$, we have
$$
|\cU_j(G_{\mathrm{low}}; F)| \leqslant X^{o(1)} Z^{(D/2 + 2) \cdot 2/D} X^{-c_{j - 1}} = X^{o(1)} Z^{1 + 4/D} X^{-c_{j - 1}},
$$
and since $Z = X^{c_{j - 1}/4}$ and $D \geqslant 8$, this proves \eqref{eq:lowpart}.

\section{Returning to residue classes}\label{sec:periodic}
In this section we prove Theorem~\ref{thm:central} and Corollary~\ref{cor:SW}.

\subsection{Choice of the parameters}
Let $0 < \gamma < 1/2$. We put
$$
b_0 := \min\left(10^{-7}, \frac{\gamma}{20}\right), \qquad \omega := \frac{b_0}{10},
$$
so that \eqref{eq:modelrange} holds with $s = 7$, and we let $c_7$ be defined by \eqref{eq:cj} with this value of $b_0$. We apply Proposition~\ref{prop:raw} with $c := c_7/2$, and we let $\lambda$, $\nu_0$, $\kappa_0$, $\sigma_0$ be as in \eqref{eq:rawparams}. Finally we put
\begin{equation}\label{eq:centralparams}
\nu' := 2^{-19} \lambda, \qquad \kappa' := 2^{-11} \lambda, \qquad \sigma' := 2^{-13} \lambda, \qquad \nu := \kappa := 2^{-21} \lambda, \qquad \sigma := 2^{-20} \lambda.
\end{equation}
In particular, $\nu = 2^{-49} c_7$. We shall prove Theorem~\ref{thm:central} with these values of $\nu$, $\omega$, $\kappa$ and $\sigma$.

\subsection{The large sieve for intermediate conductors}
\begin{lemma}\label{lem:ls}
Let $Y \geqslant 2$, $\Theta \geqslant 1$ and $1 \leqslant M_1, N_1, D \leqslant Y^2$. Let $f$ and $g$ be complex sequences supported on $[1, 4M_1]$ and $[1, 4N_1]$, with $\|f\|_2^2 \leqslant M_1 \Theta$ and $\|g\|_2^2 \leqslant N_1 \Theta$. Let $\mathcal{X}$ be a set of pairs $(q, \chi)$, where $q \leqslant Y^2$ and $\chi$ is a character modulo $q$ with $D < \operatorname{cond}(\chi) \leqslant 2D$. Then
\begin{equation}\label{eq:ls}
\sum_{(q, \chi) \in \mathcal{X}} \frac{1}{\varphi(q)} \left| \sum_{m} f(m) \chi(m) \right| \left| \sum_{n} g(n) \chi(n) \right| \ll \Theta \log Y \left( \frac{M_1 N_1}{D} + \sqrt{M_1 N_1} D + M_1 \sqrt{N_1} + N_1 \sqrt{M_1} \right).
\end{equation}
\end{lemma}
\begin{proof}
We may assume that $\mathcal{X}$ contains all such pairs. A character $\chi$ modulo $q$ of conductor $d$ is induced by a primitive character $\chi^{*}$ modulo $d$, and writing $q = d j$ we have $\chi(m) = \chi^{*}(m) \mathbbm{1}_{(m, j) = 1}$. Since $\varphi(d j) \geqslant \varphi(d) \varphi(j)$, Cauchy--Schwarz inequality and Lemma~\ref{lem:largesieve} show that the contribution of a fixed $j$ is
\begin{align}
\nonumber \leqslant&\ \frac{1}{D \varphi(j)} \sum_{d \leqslant 2D} \frac{d}{\varphi(d)} \sideset{}{^{*}}\sum_{\chi^{*} (\operatorname{mod} d)} \left| \sum_{(m, j) = 1} f(m) \chi^{*}(m) \right| \left| \sum_{(n, j) = 1} g(n) \chi^{*}(n) \right| \\
\nonumber \ll&\ \frac{1}{D \varphi(j)} \sqrt{(D^2 + M_1)(D^2 + N_1)} \|f\|_2 \|g\|_2.
\end{align}
Summing over $j \leqslant Y^2$ gives \eqref{eq:ls}.
\end{proof}

\subsection{A single numerator}
\begin{proposition}\label{prop:single}
Let $Y$ be large and let $U, V, N, Q \geqslant 1$ satisfy $\min(U, V) \geqslant M^{\gamma}$ and $Y^{1 - \nu'} \leqslant M, N, Q \leqslant Y^{1 + \nu'}$, where $M := U V$. Put $W := M^{\omega}$. Let $a$ be an integer with $1 \leqslant |a| \leqslant Y^{\kappa'}$, and let $\alpha_u$, $\beta_v$, $\xi_n$ be $1$-bounded sequences supported on $u \sim U$, $v \sim V$ and $n \sim N$. Then
$$
\sum_{\substack{q \sim Q \\ (q, a) = 1}} \left| \sum_{u, v, n} \alpha_u \beta_v \xi_n \left( \mathbbm{1}_{u v n \equiv a (\operatorname{mod} q)} - P_{q, W}(u v n; a) \right) \right| \ll_{\gamma} Y^{2 - \sigma'}.
$$
\end{proposition}
\begin{proof}
Let $C := \alpha * \beta$, which is supported on $I := (M, 4M]$. Let $p_0$ be a prime with $8000 M < p_0 < 16000 M$, and let $G$ be the model \eqref{eq:model} of $C$ with $X = M$, $s = 7$ and $b_0$ as above, so that $R = M^{b_0}$ and $T = R^2$. Put $F := C - G$, so that $C = F \mathbbm{1}_{(M, 2M]} + F \mathbbm{1}_{(2M, 4M]} + G \mathbbm{1}_{I}$. For a sequence $f$ we write
$$
\Delta_q(f) := \sum_{m, n} f(m) \xi_n \left( \mathbbm{1}_{m n \equiv a (\operatorname{mod} q)} - P_{q, W}(m n; a) \right),
$$
so that the left-hand side of the claim is at most $\sum_{q} (|\Delta_q(F \mathbbm{1}_{(M, 2M]})| + |\Delta_q(F \mathbbm{1}_{(2M, 4M]})| + |\Delta_q(G \mathbbm{1}_I)|)$, where here and below $q$ runs over $q \sim Q$ with $(q, a) = 1$.

\textit{The uniform part.} Let $F_1$ be one of $F \mathbbm{1}_{(M, 2M]}$ and $F \mathbbm{1}_{(2M, 4M]}$, divided by an upper bound $M^{o(1)} \geqslant 1$ for $\max |F|$. By Proposition~\ref{prop:model}, we have $\|F_1\|_{U^7(\F_{p_0})} \ll M^{-c_7} \log M \leqslant Y^{-c_7/2}$. Proposition~\ref{prop:raw} with $c = c_7/2$ and $C_0 = 20000$, applied to the dyad $(M, 2M]$ or $(2M, 4M]$, shows that the sum of the absolute values of the counts $\sum_{m n \equiv a (\operatorname{mod} q)} F_1(m) \xi_n$ over $q$ is $\ll Y^{2 - \sigma_0}$; the hypotheses hold since $\nu' < \nu_0$ and $\kappa' < \kappa_0$. For the projection, let $\chi$ be a character modulo $q$ of conductor $d \leqslant W$, induced by $\chi^{*}$. Detecting $(m, q) = 1$ by M\"obius inversion and writing $\chi^{*}$ as a combination of at most $d$ indicator functions of residue classes, we see that $\chi(m)$ is a combination of $\tau(q) d$ indicator functions of single residue classes, each of which is a combination of additive characters with coefficients of total modulus one. By \eqref{eq:basicmodel} for $F \mathbbm{1}_{(M, 2M]}$ and $F \mathbbm{1}_{(2M, 4M]}$, we obtain
$$
\left| \sum_{m} F_1(m) \chi(m) \right| \leqslant Y^{o(1)} d M R^{-1/2}.
$$
There are at most $\tau(q) W$ characters in $P_{q, W}$, and so the projection contributes $\leqslant Y^{o(1)} M N W^2 R^{-1/2} = Y^{o(1)} M N M^{-3 b_0/10}$. Altogether,
$$
\sum_q |\Delta_q(F \mathbbm{1}_{(M, 2M]})| + \sum_q |\Delta_q(F \mathbbm{1}_{(2M, 4M]})| \ll Y^{2 - \sigma_0 + o(1)} + Y^{2 + 2\nu' - b_0/4} \ll Y^{2 - \sigma'}.
$$

\textit{Intermediate conductors.} Replacing $P_{q, W}$ by $P_{q, R}$ in $\Delta_q(G \mathbbm{1}_I)$ adds the characters with $W < \operatorname{cond}(\chi) \leqslant R$. Taking absolute values for each character and applying Lemma~\ref{lem:ls} on $O(\log Y)$ dyadic ranges $D$ with $W/2 \leqslant D \leqslant R$, with $f = G \mathbbm{1}_I$ and $g = \xi$, we see that the cost of this replacement is
$$
\ll Y^{o(1)} \left( \frac{M N}{W} + \sqrt{M N} R + M \sqrt{N} + N \sqrt{M} \right) \ll Y^{2 + 2 \nu' - b_0/11} \ll Y^{2 - \sigma'}.
$$

\textit{A single rational phase.} By \eqref{eq:model}, for $m \in I$ we have
$$
G(m) = \sum_{k \leqslant R} \sideset{}{^{*}}\sum_{h (\operatorname{mod} k)} \sum_{y} \frac{C(y)}{y} e_k(-h y) \cdot e_k(h m) w_y(m), \qquad w_y(m) := \Psi\left(\frac{m}{M}\right) \mathcal{K}_T\left(\log \frac{m}{y}\right).
$$
The substitution $w = T \log(m/y)$ shows that $w_y$ has supremum and total variation $O(T)$. There are at most $R^2$ pairs $(k, h)$, and $\sum_y |C(y)|/y \leqslant Y^{o(1)}$. By partial summation in $m$, it suffices to show that for every $k \leqslant R$, every $h$ with $(h, k) = 1$ and every interval $J \subseteq I$, which is common to all the moduli, we have
\begin{equation}\label{eq:singlephase}
\cS(k, h, J) := \sum_{q} \left| \sum_{n} \xi_n \sum_{m \in J} e_k(h m) \left( \mathbbm{1}_{m n \equiv a (\operatorname{mod} q)} - P_{q, R}(m n; a) \right) \right| \ll Y^{2 - 1/2000},
\end{equation}
since $R^2 T \cdot Y^{2 - 1/2000} \leqslant Y^{2 - 1/2000 + 5 b_0} \ll Y^{2 - \sigma'}$.

Fix $n$ and $q$. We may assume that $(n, q) = 1$, since otherwise both terms vanish. We claim that the means in $m$, over a common period, of $e_k(h m) \mathbbm{1}_{m n \equiv a (\operatorname{mod} q)}$ and of $e_k(h m) P_{q, R}(m n; a)$ are both equal to
\begin{equation}\label{eq:zeromode}
\frac{1}{q} \mathbbm{1}_{k \mid q} e_k(h a \ov{n}),
\end{equation}
where $\ov{n}$ is the inverse of $n$ modulo $q$. If $k \nmid q$, the sum of $e_k(h m)$ over the lifts of a residue class modulo $q$ to a common period vanishes, so both means vanish. If $k \mid q$, the first mean is clearly given by \eqref{eq:zeromode}. For the second one, we expand $e_k(h m)$ on the reduced residues modulo $q$ into characters modulo $q$; only characters induced from characters modulo $k$ occur, all of conductor at most $R$, and so the orthogonality of characters shows that the second mean is also given by \eqref{eq:zeromode}. Moreover, detecting $(m, q) = 1$ by M\"obius inversion as above, we see that on the multiples of each divisor of $q$, the product of $e_k(h m)$ and a character of conductor at most $R$ has period at most $R^2$ in the new variable. Hence replacing $\sum_{m \in J} e_k(h m) P_{q, R}(m n; a)$ by the number $|J|$ of integers in $J$ times \eqref{eq:zeromode} costs $O(R^3 \tau(q)^2/\varphi(q))$, which contributes $\ll N R^3 Y^{o(1)}$ to \eqref{eq:singlephase} in total.

Now write $q = z q'$, where $z$ is the largest divisor of $q$ composed of primes dividing $k$, so that $(q', z k) = 1$. For every fixed $\epsilon > 0$ we have $\sum_{z \mid k^{\infty}} z^{-\epsilon} = \prod_{p \mid k} (1 - p^{-\epsilon})^{-1} \leqslant Y^{o(1)}$, and so the number of $q \sim Q$ with $z > Y^{0.001}$ is $\ll Q Y^{-0.001 + o(1)}$. For these moduli we bound the count and $|J|$ times \eqref{eq:zeromode} trivially, which costs $O(N(1 + M/Q))$ for each of them, and $\ll Y^{2 - 0.001 + 2\nu' + o(1)}$ in total.

For the remaining moduli we detect the congruence $m \equiv a \ov{n} \pmod q$ by additive characters. For $i \pmod q$ we choose the lift of $i$ such that $\ell := k i - h q$ satisfies $-k q/2 < \ell \leqslant k q/2$. The term $\ell = 0$ occurs only if $k \mid q$, and it is exactly $|J|$ times \eqref{eq:zeromode}. Hence the count minus $|J|$ times \eqref{eq:zeromode} is
$$
\sum_{\substack{i (\operatorname{mod} q) \\ \ell \neq 0}} e_q(i a \ov{n}) \frac{1}{q} \sum_{m \in J} e\left( -\frac{\ell m}{k q} \right),
$$
and the inner weight is $O(k/|\ell|)$. We remove the absolute values on $q$ by $1$-bounded coefficients. We fix $z$, $\ell$ and a reduced residue class of $n$ modulo $z$. By the Chinese remainder theorem, $e_q(i a \ov{n})$ is the product of a factor modulo $z$, which now depends only on $q$, and of the factor
$$
e_{q'}\left( a \ell \, \ov{z k n} \right),
$$
since $k i \equiv \ell \pmod{q'}$ and $q'$ is coprime to $z k$. The conditions on $i = (\ell + h q)/k$ also depend only on $q$. We now apply Lemma~\ref{lem:BC} with $\vartheta = a \ell$, with the sequence $\nu_{a'}$ supported on $a' = 1$, with the first sequence supported on the multiples $z k n$ of $z k$, of length $O(z k N)$, and with the second sequence supported on $q' \asymp Q/z$, absorbing the weight $O(k/|\ell|)$ into its coefficients. Both lengths are $\leqslant Y^{1.002}$, their product dominates $|a \ell| \leqslant Y^{\kappa'} k Q$, and the product of the two $\ell^2$ norms is $\ll (k/|\ell|) \sqrt{N Q} \leqslant (k/|\ell|) Y^{1 + \nu'}$. Hence the corresponding sum is
$$
\ll \frac{k}{|\ell|} Y^{1 + \nu' + \epsilon} \left( Y^{2.004 \cdot 7/20 + 1.002/4} + Y^{2.004 \cdot 3/8 + 1.002/8} \right) \ll \frac{k}{|\ell|} Y^{1.953 + \nu' + \epsilon}.
$$
Summing over $\ell$, over $z \leqslant Y^{0.001}$ and over the classes modulo $z$, we obtain $\ll Y^{1.96}$. Together with the previous bounds this proves \eqref{eq:singlephase}, and hence Proposition~\ref{prop:single}.
\end{proof}

\subsection{Monomial cuts}
\begin{lemma}\label{lem:cuts}
Let $\cE$ be a fixed finite set of triples of integers, let $Y$ be large and let $U, V, N \leqslant Y^2$. There are an integer $P' \ll_{\cE} Y^{O_{\cE}(1)}$ and functions $a_{\mathbf{r}}(u)$, $b_{\mathbf{r}}(v)$, $c_{\mathbf{r}}(n)$ of modulus one, indexed by $\mathbf{r} = (r_e)_{e \in \cE}$ with integers $|r_e| \leqslant P'/2$, such that for every $\mathcal{I} \in \cJ$ there are coefficients $\theta_{\mathcal{I}}(\mathbf{r})$ with
$$
\mathbbm{1}_{\mathcal{I}}(u, v, n) = \sum_{\mathbf{r}} \theta_{\mathcal{I}}(\mathbf{r}) a_{\mathbf{r}}(u) b_{\mathbf{r}}(v) c_{\mathbf{r}}(n), \qquad |\theta_{\mathcal{I}}(\mathbf{r})| \ll_{\cE} \prod_{e \in \cE} \frac{1}{1 + |r_e|},
$$
for all $u \sim U$, $v \sim V$ and $n \sim N$.
\end{lemma}
\begin{proof}
Let $C := 3 \max_{(i, j, k) \in \cE} (|i| + |j| + |k|) + 3$, and fix $e = (i, j, k) \in \cE$. The values of $u^i v^j n^k$ for $u \sim U$, $v \sim V$, $n \sim N$ are positive rational numbers of height at most $Y^{C}$. Hence their logarithms lie in $[-C \log Y, C \log Y]$, and distinct values have logarithms which differ by at least $Y^{-3C}$. Let $B := \lceil Y^{3C + 2} \rceil$ and
$$
\Lambda_e(u, v, n) := \lfloor B i \log u \rfloor + \lfloor B j \log v \rfloor + \lfloor B k \log n \rfloor,
$$
which lies in $(B \log(u^i v^j n^k) - 3, B \log(u^i v^j n^k)]$. Thus $\Lambda_e$ respects the strict order between distinct values of the monomial, and consequently the set of $(u, v, n)$ with $u^i v^j n^k$ in a given interval is the set of $(u, v, n)$ with $\Lambda_e(u, v, n)$ in a certain interval $K_e$ of integers. Let $P'$ be an integer with $P' > 2 B C \log Y + 10$ and $P' \ll Y^{O(1)}$, chosen independently of $e$. On the integers of absolute value less than $P'/2$, the indicator function of $K_e$ is $\sum_{|r| \leqslant P'/2} \theta_{K_e}(r) e(r x/P')$ with $|\theta_{K_e}(r)| \ll 1/(1 + |r|)$, uniformly in $K_e$. Since $e(r \Lambda_e/P')$ is the product of three factors of modulus one depending only on $u$, on $v$ and on $n$ respectively, the claim follows by taking the product over $e \in \cE$.
\end{proof}
Since $\sum_{|r| \leqslant P'/2} 1/(1 + |r|) \ll \log Y$, Lemma~\ref{lem:cuts} allows us to take the maximum over $\mathcal{I} \in \cJ$ inside the sum over $q$ at the cost of a factor $(\log Y)^{O_{\cE}(1)}$, replacing the sequences $\alpha_u$, $\beta_v$, $\xi_n$ by twisted sequences $\alpha_u a_{\mathbf{r}}(u)$, $\beta_v b_{\mathbf{r}}(v)$, $\xi_n c_{\mathbf{r}}(n)$, which are independent of $q$ and satisfy the same bounds.

\subsection{Proof of Theorem~\ref{thm:central}}
By Lemma~\ref{lem:cuts}, it suffices to show that
\begin{equation}\label{eq:nocut}
\sum_{q \leqslant Y^{1 + \nu}} \max_{b \in \mathcal{R}_q(Y^{\kappa})} \left| \sum_{u, v, n} \alpha_u \beta_v \xi_n \left( \mathbbm{1}_{u v n \equiv b (\operatorname{mod} q)} - P_{q, W}(u v n; b) \right) \right| \ll Y^{2 - \nu' + o(1)}
\end{equation}
for all $1$-bounded sequences supported on $u \sim U$, $v \sim V$ and $n \sim N$, since $\nu'/2 = \sigma$. Let $C := \alpha * \beta$, so that $\|C\|_2^2 \ll M (\log Y)^3$.

\textit{Small moduli.} For $q \leqslant Y^{1 - \nu'}$, the orthogonality of characters gives
$$
\mathbbm{1}_{l \equiv b (\operatorname{mod} q)} - P_{q, W}(l; b) = \frac{1}{\varphi(q)} \sum_{\substack{\chi (\operatorname{mod} q) \\ \operatorname{cond}(\chi) > W}} \ov{\chi}(b) \chi(l)
$$
for every integer $l$. Taking absolute values for each character, which is uniform in $b$, and applying Lemma~\ref{lem:ls} on $O(\log Y)$ dyadic ranges $W/2 \leqslant D \leqslant Y^{1 - \nu'}$, we see that these moduli contribute
$$
\ll Y^{o(1)} \left( \frac{M N}{W} + \sqrt{M N} Y^{1 - \nu'} + M \sqrt{N} + N \sqrt{M} \right) \ll Y^{2 - \nu' + o(1)},
$$
since $M N/W \leqslant Y^2 M^{-b_0/10}$ and $\nu' < b_0/20$.

\textit{Large moduli.} Let $Y^{1 - \nu'} \leqslant Q \leqslant Y^{1 + \nu}$ and consider the moduli $q \sim Q$. For $b = a \ov{c}$ with $1 \leqslant |a| \leqslant Y^{\kappa}$, $1 \leqslant c \leqslant Y^{\kappa}$ and $(a c, q) = 1$, we put $\xi'_{n'} := \xi_{n'/c} \mathbbm{1}_{c \mid n'}$, which is supported on $n' \sim c N$. Then
$$
\mathbbm{1}_{u v n \equiv a \ov{c} (\operatorname{mod} q)} = \mathbbm{1}_{u v (c n) \equiv a (\operatorname{mod} q)}, \qquad P_{q, W}(u v n; a \ov{c}) = P_{q, W}(u v (c n); a).
$$
We bound the maximum over $b$ by the sum over the $O(Y^{2\kappa})$ pairs $(a, c)$, and for each pair we apply Proposition~\ref{prop:single} with $c N$ in place of $N$ and with the same $Y$. Its hypotheses hold, since $Y^{1 - \nu} \leqslant M, N \leqslant Y^{1 + \nu}$, $c N \leqslant Y^{1 + \nu + \kappa} \leqslant Y^{1 + \nu'}$ and $|a| \leqslant Y^{\kappa} \leqslant Y^{\kappa'}$. Summing over the $O(\log Y)$ dyadic values of $Q$, we see that these moduli contribute
$$
\ll Y^{2 - \sigma' + 2\kappa} \log Y \ll Y^{2 - \nu'},
$$
since $\sigma' - 2\kappa > \nu'$. This proves \eqref{eq:nocut}, and hence Theorem~\ref{thm:central} with the parameters \eqref{eq:centralparams}. The explicit value for $\gamma = 1/5$ is computed in Appendix~\ref{app:explicit}.

\subsection{Proof of Corollary~\ref{cor:SW}}
Dividing the sequences by upper bounds $Y^{o(1)}$, we see that Theorem~\ref{thm:central} gives a power saving for the sum in Corollary~\ref{cor:SW} with $P_{q, W}(u v n; b)$ in place of $\mathbbm{1}_{(u v n, q) = 1}/\varphi(q)$. Since
$$
P_{q, W}(l; b) - \frac{\mathbbm{1}_{(l, q) = 1}}{\varphi(q)} = \frac{1}{\varphi(q)} \sum_{\substack{\chi (\operatorname{mod} q),\ \chi \neq \chi_0 \\ \operatorname{cond}(\chi) \leqslant W}} \ov{\chi}(b) \chi(l),
$$
it remains to bound the contribution of the non-principal characters of conductor at most $W$, uniformly in $b$ and in the cuts. Let $A > 0$, and let $B_2$ be large in terms of $A$, $B_0$ and $\cE$.

For the characters with $(\log Y)^{B_2} < \operatorname{cond}(\chi) \leqslant W$, we replace the cuts by twisted sequences by Lemma~\ref{lem:cuts}, at the cost of a factor $(\log Y)^{O_{\cE}(1)}$, we take absolute values for each character and we apply Lemma~\ref{lem:ls} with $f = \alpha * \beta$ and $g = \xi$, whose $\ell^2$ norms satisfy the required bounds by the moments of the divisor function. On each dyadic range of conductors $D > (\log Y)^{B_2}/2$, the right-hand side of \eqref{eq:ls} is $\ll (\log Y)^{O_{B_0}(1)} (Y^2 (\log Y)^{-B_2} + Y W + Y^{1.6})$, and since $W = M^{\omega} \leqslant Y^{1/2}$, these characters contribute $\ll Y^2 (\log Y)^{-A}$.

For the non-principal characters with $\operatorname{cond}(\chi) = d \leqslant (\log Y)^{B_2}$, we write $q = d j$ and $\chi(l) = \chi^{*}(l) \mathbbm{1}_{(l, j) = 1}$ with $\chi^{*}$ primitive modulo $d$, $d > 1$. Suppose, for instance, that $\xi_n$ satisfies \eqref{eq:SW}; the other cases are identical. We fix $u$ and $v$. The cuts restrict $n$ to an interval $\mathcal{I}_{u, v} \subseteq (N, 2N]$ or to the empty set, and
$$
\sum_{\substack{n \in \mathcal{I}_{u, v} \\ (n, j) = 1}} \xi_n \chi^{*}(n) = \sideset{}{^{*}}\sum_{e (\operatorname{mod} d)} \chi^{*}(e) \sum_{\substack{n \in \mathcal{I}_{u, v},\ (n, j) = 1 \\ n \equiv e (\operatorname{mod} d)}} \xi_n.
$$
By \eqref{eq:SW} with $k = d$ and with $j$ in place of $d$, the inner sum is $\frac{1}{\varphi(d)} \sum_{n \in \mathcal{I}_{u, v},\, (n, d j) = 1} \xi_n + O_{A'}(N \tau(j)^{B_0} (\log N)^{-A'})$ for every $A' > 1$. The main term does not depend on $e$, so that it cancels against the non-principal character $\chi^{*}$. Summing over $u$ and $v$ and using $\sum_{u, v} |\alpha_u \beta_v| \ll M (\log Y)^{O_{B_0}(1)}$, we see that each such character contributes $\ll d \tau(j)^{B_0} Y^2 (\log Y)^{O_{B_0}(1) - A'}$, uniformly in $b$ and in the cuts. There are at most $d$ characters for given $d$ and $j$, and $1/\varphi(d j) \ll (\log \log Y)^2/(d j)$. Thus the total contribution is
$$
\ll Y^2 (\log Y)^{O_{B_0}(1) - A'} \sum_{d \leqslant (\log Y)^{B_2}} d \sum_{j \leqslant Y^{2}} \frac{\tau(j)^{B_0}}{j} \ll Y^2 (\log Y)^{-A},
$$
if $A'$ is large enough. Now the proof of Corollary~\ref{cor:SW} is completed.

\section{Selecting factors of a prime count}\label{sec:selection}
In this section and in the next two sections, $a \neq 0$ is a fixed integer. We reduce Theorem~\ref{thm:main} to Corollary~\ref{cor:SW}, following \cite{Pouly}. Let $\nu = 2^{-49} c_7$ be the value given in Section~\ref{sec:periodic} for $\gamma = 1/5$, and put
$$
\delta := \frac{\nu}{32}, \qquad \mathcal{L} := \log x, \qquad z := x^{0.16}, \qquad z_0 := \exp\left( \frac{\mathcal{L}}{(\log \mathcal{L})^3} \right).
$$
Let $H(w) := \mathbbm{1}_{w > 1} \mathbbm{1}_{P^{-}(w) > z}$. For $x < y \leqslant 2x$ and an arithmetic function $f$ we write
$$
\mathcal{D}_q(f) := \sum_{x < w \leqslant y} f(w) \left( \mathbbm{1}_{w \equiv a (\operatorname{mod} q)} - \frac{\mathbbm{1}_{(w, q) = 1}}{\varphi(q)} \right).
$$
We work with moduli in a dyadic range
\begin{equation}\label{eq:qrange}
\frac{1}{2} \sqrt{x} \mathcal{L}^{-B_1} \leqslant Q \leqslant x^{1/2 + \delta/2}, \qquad q \sim Q, \qquad (q, a) = 1,
\end{equation}
where $B_1 > 0$ is fixed. We say that a discrepancy is \textit{negligible} if the sum of $|\mathcal{D}_q(f)|$ over these moduli is $\ll x \mathcal{L}^{-A}$ for every fixed $A > 0$, uniformly in $y$ and $Q$. The implied constants may depend on $A$, $B_1$ and $a$.

\subsection{Rough factors and boxes}
Since $z^7 > 2x$, the convolution logarithm of $\mathbbm{1}_{\{1\}} + H$ is, on $w \leqslant 2x$,
\begin{equation}\label{eq:primeid}
\sum_{j = 1}^{6} \frac{(-1)^{j - 1}}{j} H^{* j}(w),
\end{equation}
and by the Euler product its value is $1/r$ at $w = p^r$ with a prime $p > z$, and zero otherwise. On $(x, 2x]$ it differs from the indicator function of the primes only at prime powers $p^r$ with $r \geqslant 2$ and $p > z$. All multiples of $p^2$ with $p > z$ in $(x, 2x]$ number $\ll x/z$, and each $w \neq a$ contributes at most
\begin{equation}\label{eq:pointcost}
\tau(|w - a|) + \sum_{q \leqslant x} \frac{1}{\varphi(q)} \leqslant x^{o(1)}
\end{equation}
to the sum of $|\mathcal{D}_q|$ over $q$. Hence their discrepancy is negligible.

The $j$ factors in $H^{* j}$ are ordered. We impose a bounded number of inequalities between monomials in the factors, including the total product and an ordering by size when desired, and we break the variables into dyadic intervals and then into intervals of ratio $1 + \mathcal{L}^{-B}$, with $B$ large. All scales are at least $z$. For each boundary box, one coordinate with a non-zero exponent is confined to a relative interval of length $O(\mathcal{L}^{-B})$ after fixing the other coordinates, so that the boundary boxes contain $O(x \mathcal{L}^{-B + O(1)})$ tuples in total. If a set of $T_0$ tuples with products $w \asymp x$ is removed, then by Cauchy--Schwarz inequality applied to \eqref{eq:pointcost}, using the bounded multiplicities of the products and the moments of the divisor function, the cost is
\begin{equation}\label{eq:lossbox}
\ll \sqrt{x T_0} \mathcal{L}^{O(1)} + T_0 \mathcal{L}.
\end{equation}
Thus the boundary boxes have negligible discrepancy if $B$ is large enough. The remaining boxes are products of intervals, and their number is $\mathcal{L}^{O_B(1)}$, so that it suffices to show that each of them has negligible discrepancy with a larger value of $A$.

\subsection{Siegel--Walfisz on a group of factors}
On a retained box, grouping a non-empty collection of coordinates gives a sequence $c(n)$ with bounded multiplicities, since the integers involved have a bounded number of prime factors. We claim that on every covering dyadic interval of scale $N$, $c(n)$ satisfies \eqref{eq:SW} with $B_0 = 1$. Indeed, write one of the grouped factors as $p v$ with $p = P^{-}(p v) > z$, so that $p \leqslant P^{-}(v)$. Fixing $v$ and all other coordinates, $p$ runs over the primes in an interval. If the product $m$ of the remaining factors is not coprime to $d k$ (in the notation of \eqref{eq:SW}), then both terms in \eqref{eq:SW} vanish. Otherwise, for $k$ up to any fixed power of $\log N$, we apply the Siegel--Walfisz theorem to the primes $p$ in the interval, after excluding the at most $\tau(d)$ primes dividing $d$. The remaining products $m$ have bounded multiplicity and size $O(N/z)$, their reciprocal sum is $O(\log N)$, and all the prime scales are polynomial in $N$. For larger $k$ we use the bounded multiplicity and $1/\varphi(k) \ll k^{-1/2}$. This proves the claim.

\subsection{Lowering the sifting limit in a coordinate}
We can replace any selected factors $H$ by $\mathbbm{1}_{P^{-}(n) \geqslant z_0}$ on their intervals, at the cost of a negligible discrepancy. We change them one at a time. In the difference, the changed factor runs over an interval above $z$, so that it can be written exactly as $p v$ with
$$
z_0 \leqslant p \leqslant z, \qquad p \leqslant P^{-}(v), \qquad p \text{ prime}.
$$
On each dyadic interval $p \sim N$ we subdivide the range of $p$ alone into intervals of ratio $1 + \mathcal{L}^{-B'}$, in order to separate the condition $p \leqslant P^{-}(v)$ and the membership of $p v$ in the given interval. At fixed $v$ and fixed other coordinates, the ambiguous values of $p$ form $O(N \mathcal{L}^{-B'} + 1)$ integers, and the number of possible remaining tuples is $\ll (x/N) \mathcal{L}^{O(1)}$. Since $N \geqslant z_0$, the cost is negligible by \eqref{eq:lossbox} if $B'$ is large. In the other terms, we group $v$ and the remaining factors into a single divisor-bounded sequence on a bounded number of dyadic intervals, and the other sequence is the indicator function of the primes in a subinterval of $(N, 2N]$, which satisfies \eqref{eq:SW} at scale $N$ by the Siegel--Walfisz theorem. We apply Lemma~\ref{lem:FR} with $\varepsilon = 10^{-4}$ to these two sequences, with the product of the dyadic scales $\asymp x$. Its hypotheses hold, since
$$
\exp\left( (\log x)^{10^{-4}} \right) \leqslant z_0 \leqslant N \leqslant z = x^{0.16} \leqslant x^{101/630 - 10^{-4}}, \qquad Q \leqslant x^{1/2 + \delta/2} \leqslant x^{53/105 - 10^{-4}},
$$
and the divisor bounds can be taken to be fixed powers of the divisor function by counting the factorizations. This proves the claim.

\subsection{Three estimates away from the centre}
We take the logarithms to base $x$ of the factors of a tuple in a retained box. Their dyadic scales agree up to bounded factors, which can be absorbed in all the strict margins below. Write $\theta := \log_x Q$. We group the factors into three non-empty blocks of scales $K$, $L'$, $M'$, with exponents $k$, $l$, $m'$, so that $K L' M' \asymp x$, and we write $s' := k + l$. We use the following tests only if $s' > 1/2 + \delta$, so that the gap between $s'$ and $\theta$ is at least $\delta/2 + O(1/\mathcal{L})$. Each test implies that the box has negligible discrepancy.

$\operatorname{(i)}$. If $s' \leqslant 0.565$ and $k, l \geqslant 0.16$, we may assume that $k \geqslant l$ by exchanging the blocks, and we apply Lemma~\ref{lem:Maynard86}. We have $L' \leqslant K \leqslant (K L')^{3/4}$, since $l > s'/4$ with room to spare. Also $s' < 4/7$ and $\theta < 127/224$ with fixed margins.

$\operatorname{(ii)}$. If the block of exponent $l$ is a single coordinate and
$$
3k - l + \theta < 0.99, \qquad k - l + 2\theta < 0.99,
$$
we lower its sifting limit and apply Lemma~\ref{lem:Maynard85}. The other two blocks keep their original coefficients.

$\operatorname{(iii)}$. If
$$
k + \theta < 0.97, \qquad s' + \frac{\theta}{7} < 0.68, \qquad s' + 3l + \theta < 1.77,
$$
we apply Lemma~\ref{lem:Maynard83}, since $0.68 < 153/224$ and $1.77 < 57/32$.

In (i) and (iii) both blocks are supported on integers with least prime factor larger than $z_0$, and \eqref{eq:SW} holds by the preceding subsection. All three tests allow a sufficiently small fixed loss in the exponents. For the lower bound on $Q$ in (iii), we take the logarithmic saving in Lemma~\ref{lem:Maynard83} larger than $B_1 + 2$.

\subsection{One partition suffices}
We order the logarithms to base $x$ of the factors as $t_1 \geqslant \cdots \geqslant t_j$, so that $t_j > 0.16$ and $1 \leqslant \Sigma := \sum_i t_i \leqslant 1 + \log_x 2$. A partition of the factors into two groups is called \textit{central} if both sums lie in $[1/2 - \delta, 1/2 + \delta]$. If a partition is not central, then one of its two sums exceeds $1/2 + \delta$.

For one or two factors, and for three factors with $t_1 \leqslant 0.41$, we use Lemma~\ref{lem:intervals} below. For three factors with $t_1 > 0.41$, we take $k = t_3$ and $l = t_1$. Then $t_3 \leqslant (\Sigma - t_1)/2 \leqslant 0.295 + o(1)$, and $t_1 + t_3 \geqslant (\Sigma + t_3)/2 \geqslant 0.58$, since $t_2 \leqslant t_1$. Moreover $3 t_3 - t_1 \leqslant 1.5 \Sigma - 2.5 t_1 < 0.475 + o(1)$ and $t_3 - t_1 < -0.11$, so that (ii) applies, with the blocks consisting of the third, the first and the second factor respectively.

For four factors we use the partition $(t_1, t_4) \mid (t_2, t_3)$. Since $t_2 + t_3 \leqslant 2(\Sigma - t_4)/3 \leqslant 0.56 + o(1)$, a sum larger than $0.565$ must be $t_1 + t_4$. In this case $t_4 \leqslant t_3 \leqslant (\Sigma - 0.565)/2 \leqslant 0.218$, so that $t_1 > 0.565 - t_4 \geqslant 0.347$, $3 t_4 - t_1 = 4 t_4 - (t_1 + t_4) < 0.31$ and $t_4 - t_1 < -0.12$. Hence (ii) applies with $k = t_4$ and $l = t_1$. If the larger sum lies in $(1/2 + \delta, 0.565]$, we use (i).

For five factors we use the partition $(t_1, t_2) \mid (t_3, t_4, t_5)$. The first sum is at most $0.52 + o(1)$, so that (i) applies if it exceeds $1/2 + \delta$. If the second sum exceeds $1/2 + \delta$, we take $k = t_3 + t_4$ and $l = t_5$. Then $s' \leqslant 0.6 + o(1)$, $l \leqslant 0.2 + o(1)$ and $k \leqslant 0.44 + o(1)$, so that (iii) applies.

For six factors we take $(t_1, t_2, t_3) \mid (t_4, t_5, t_6)$. The first sum is at most $0.52 + o(1)$, and the second one is at most $\Sigma/2 < 1/2 + \delta$. If necessary, we apply (i) to the first group, with two factors grouped against one. Thus only central partitions into two groups of at least two factors each remain. All the comparisons used above are among the allowed inequalities between monomials.

\section{The estimates with at most three intervals}\label{sec:intervals}
\begin{lemma}\label{lem:intervals}
On each retained box of Section~\ref{sec:selection}, one or two factors $H$ have negligible discrepancy. The same holds for three factors if all three scales are $\ll x^{0.41}$.
\end{lemma}
\begin{proof}
We use the correlation method for hyper-Kloosterman sums of [\cite{MaynardLargeModuliI}, Section 20] and a treatment of composite moduli as in \cite{ClaudeI3}, following \cite{Pouly}; here simple losses for the small bad parts suffice.

We lower all sifting limits to $z_0$ as in Section~\ref{sec:selection}. For $j \leqslant 3$ we expand the $j$ resulting indicator functions by inclusion-exclusion, retaining only the square-free divisors $d_i \leqslant x^{10^{-6}}$ composed of primes less than $z_0$. With $\vartheta := 1/\log z_0$, the sum of the reciprocals of the discarded divisors in one coordinate is
$$
\leqslant \exp\left( -10^{-6} (\log \mathcal{L})^3 \right) \prod_{p < z_0} \left(1 + p^{\vartheta - 1}\right) \ll \exp\left( -10^{-6} (\log \mathcal{L})^3 \right) \mathcal{L}^{O(1)},
$$
by Mertens' estimate. Counting multiples, also for the other divisors, costs only powers of $\mathcal{L}$, and \eqref{eq:lossbox} applies with the extra divisor multiplicities, so that the discarded terms have negligible discrepancy. In the retained terms we divide the intervals by the $d_i$ and use the class $b := a \ov{d_1 \cdots d_j} \pmod q$. If some $d_i$ is not coprime to $q$, both counts vanish.

One interval costs $O(1 + \tau(q)/\varphi(q))$ per modulus, by counting and M\"obius inversion. For two intervals $\mathcal{I}_1, \mathcal{I}_2$, let $G_i(h) := \sum_{n \in \mathcal{I}_i} e_q(-h n)$. By Fourier inversion, the discrepancy is
$$
\frac{1}{q^2} \sum_{h, k (\operatorname{mod} q)} G_1(h) G_2(k) \left( \sideset{}{^{*}}\sum_{x (\operatorname{mod} q)} e_q(h x + k b \ov{x}) - \frac{\mathfrak{c}_q(h) \mathfrak{c}_q(k)}{\varphi(q)} \right).
$$
The terms with $h = 0$ or $k = 0$ cancel. By Lemma~\ref{lem:kloosterman}, $|\mathfrak{c}_q(h)| \leqslant (h, q)$ and $|G_i(h)| \ll q/|h|$ for centred $h \neq 0$, the remaining terms are bounded in total by a constant times
$$
\sum_{1 \leqslant |h|, |k| \leqslant q/2} \frac{\tau(q) \sqrt{q} (h, k, q)^{1/2} + (h, q)(k, q)/\varphi(q)}{|h k|} \ll q^{1/2 + o(1)}.
$$
Both bounds allow the summations over the divisors and the moduli, since $Q \leqslant x^{1/2 + \delta/2}$.

\subsection{Three intervals}
Write $q = f r$, where $f$ is the product of the exact prime powers of exponent at least two in $q$, so that $r$ is square-free and $(r, f) = 1$. We omit the moduli with $f > x^{0.001}$ before the expansion into divisors. There are $O(Q x^{-0.0005})$ such moduli, since the sum of $1/f$ over powerful integers $f > F$ is $O(F^{-1/2})$, as one sees by writing $f = u^2 v^3$. Their cost per modulus is $\ll x^{1 + o(1)}/Q$ by the divisor bound for the product of the original intervals, so that their discrepancy is negligible.

Let $T_1 \leqslant T_2 \leqslant T_3$ be the divided scales, so that $T_3 \ll x^{0.41}$ and $T_1 T_2 \ll x^{2/3}$. For $h \pmod q$ let $G_i(h)$ be the sum of $e_q(-h n)$ over the $i$-th divided interval, and put
$$
F_q(\mathbf{h}; b) := \sum_{\substack{b_1, b_2, b_3 (\operatorname{mod} q) \\ b_1 b_2 b_3 \equiv b (\operatorname{mod} q)}} e_q(\mathbf{h} \cdot \mathbf{b}),
$$
so that $\operatorname{Kl}_3(t; m) = m^{-1} F_m((1, 1, 1); t)$. Fourier inversion gives the discrepancy as
\begin{equation}\label{eq:kl3}
\frac{1}{q^3} \sum_{\mathbf{h} (\operatorname{mod} q)} \prod_{i = 1}^{3} G_i(h_i) \left( F_q(\mathbf{h}; b) - \frac{\prod_i \mathfrak{c}_q(h_i)}{\varphi(q)} \right).
\end{equation}
The bracket vanishes if some $h_i = 0$. Otherwise, using $|\mathfrak{c}_q(h)| \leqslant (h, q)$ and $|G_i(h)| \ll q/|h|$ for centred representatives, we see that the Ramanujan term costs $\ll q^{-1 + o(1)}$. We fix signs and dyadic ranges $|h_i| \sim H_i$, allowing $H_i = 1/2$, and we put $B_i := \min(T_i, q/H_i)$ and $\zeta_i := H_i B_i/q$. Then $|G_i(h_i)| \ll B_i$ and $\zeta_i \leqslant 1$.

For each prime of $r$ we prescribe which $h_i$ vanish modulo that prime; there are $x^{o(1)}$ such patterns. Let $D$ be the product of the primes with at least one vanishing index, let $d_i'$ be the product of the primes at which $h_i$ vanishes, and let $g$ be the product of the primes at which all three indices vanish. At a prime $p \mid D$, the local factor for one, two or three vanishing indices is $1$, $-(p - 1)$ or $(p - 1)^2$ respectively, by summing over the remaining units. At $m := r/D$, the factor is $m \operatorname{Kl}_3(b \ov{(f D)^3} h_1 h_2 h_3; m)$, by the Chinese remainder theorem. By Lemma~\ref{lem:Kl3} (i) and $|F_f| \leqslant f^2$, we have
$$
|F_q(\mathbf{h}; b)| \leqslant x^{o(1)} q f g.
$$
Counting multiples of $d_i'$ and using $g/\prod_i d_i' \leqslant 1/D$, we see that this gives a contribution $\leqslant x^{o(1)} q f D^{-1} \prod_i \zeta_i$ to \eqref{eq:kl3}, which is $\leqslant q x^{-0.009 + o(1)}$ if $D > x^{0.01}$.

\subsection{Correlation on the square-free part}
Otherwise $m \geqslant x^{0.488}$ for large $x$. We fix $h_3$ modulo $f$, so that the remaining factor at $f$ depends only on $h_1$ and $h_2$. We put $J := H_1 H_2$ and $Z := H_3$, and we group the terms according to $l := |h_1 h_2|$ and $k := |h_3|$, absorbing the divisibility conditions, the normalized local factors and $G_i/B_i$ into the coefficients. We need the bound
\begin{equation}\label{eq:corr}
\sum_{\substack{J < l \leqslant 4J,\ k \sim Z \\ (l k, m) = 1}} A_l C_k \operatorname{Kl}_3(t l k; m) \leqslant x^{o(1)} J Z \left( Z^{-1/2} + \frac{m^{1/4}}{\sqrt{J}} + m^{-1/4} \right),
\end{equation}
where $|A_l| \ll \tau(l)$, $|C_k| \ll 1$ and $(t, m) = 1$. For $J < 2$ this follows from Lemma~\ref{lem:Kl3} (i). Otherwise we apply Cauchy--Schwarz inequality in $l$, keeping $(l, m) = 1$ in the second factor, majorize the interval of $l$ by two non-negative smooth cutoffs of scales $J$ and $2J$, and expand the square. By Lemma~\ref{lem:Kl3} (i) for the diagonal terms and Lemma~\ref{lem:Kl3} (ii) for the others, the square of the left-hand side of \eqref{eq:corr} is
$$
\leqslant x^{o(1)} J \left( J Z + \left(1 + \frac{J}{m}\right) \sqrt{m} \sum_{\substack{k, k' \sim Z \\ k \neq k'}} (k - k', m)^{1/2} \right).
$$
Counting the non-zero differences divisible by each divisor of $m$, we bound the last sum by $x^{o(1)} Z^2$. This proves \eqref{eq:corr}.

We return to \eqref{eq:kl3} and sum over the at most $f$ classes of $h_3$ modulo $f$. Since $\zeta_i/\sqrt{H_i} \leqslant \sqrt{T_i/q}$, the bound \eqref{eq:corr} gives the contribution
$$
\leqslant x^{o(1)} q f^2 g \left( \sqrt{\frac{T_3}{q}} + \frac{\sqrt{T_1 T_2}}{q^{3/4}} + m^{-1/4} \right) \ll q x^{-0.028},
$$
using $f^2 g \leqslant x^{0.012}$ and $q \geqslant x^{1/2 - o(1)}$. Thus the total discrepancy per divided box and modulus is $O(q x^{-0.008})$. Summing over the moduli and over the three divisors $d_i$, we obtain $O(Q^2 x^{3 \cdot 10^{-6} - 0.008})$, which saves a power of $x$ by \eqref{eq:qrange}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:primes}
We finish the argument for the central partitions of Section~\ref{sec:selection}. Fix a retained box and a central partition into two groups of at least two factors each. In one group, let $u$ be one coordinate and let $v$ be the product of the remaining coordinates of that group, and let $n$ be the product of the coordinates of the other group. The resulting coefficients $\alpha_u$, $\beta_v$, $\xi_n$ are bounded, independent of $q$, and satisfy \eqref{eq:SW} by Section~\ref{sec:selection}. We cover their supports by dyadic intervals $u \sim U$, $v \sim V$, $n \sim N$, cutting them into a bounded number of pieces if necessary. With $M := U V$ and $Y := \sqrt{M N}$, we have
$$
Y \asymp \sqrt{x}, \qquad x^{1/2 - \delta} \ll M, N \ll x^{1/2 + \delta}, \qquad \min(U, V) \gg x^{0.16}.
$$
Thus $\min(U, V) \geqslant M^{1/5}$, and $Y^{1 - \nu} \leqslant M, N \leqslant Y^{1 + \nu}$ since $2\delta < \nu$. Also $2Q \leqslant Y^{1 + \nu}$ by \eqref{eq:qrange}, and $a \in \mathcal{R}_q(Y^{\kappa})$ for $(q, a) = 1$ and large $x$. Corollary~\ref{cor:SW}, applied with $\gamma = 1/5$ and without cuts, shows that this box has negligible discrepancy. Summing over the boxes, and using Lemma~\ref{lem:intervals}, the three tests of Section~\ref{sec:selection} and \eqref{eq:primeid}, we see that the indicator function of the primes has negligible discrepancy.

\subsection{Completion of the proof}
For the primes, replacing the coprime average by the number of all primes in $(x, y]$ divided by $\varphi(q)$ costs at most $\tau(q)/\varphi(q)$ for each modulus. Summing over the dyadic ranges \eqref{eq:qrange}, and applying the Bombieri--Vinogradov theorem [\cite{IwaniecKowalski}, Theorem 17.1] for $q \leqslant \sqrt{x} \mathcal{L}^{-B_1}$ with $B_1$ large enough, we obtain
\begin{equation}\label{eq:dyadicresult}
\sum_{\substack{q \leqslant x^{1/2 + \delta/2} \\ (q, a) = 1}} \left| \pi(y; q, a) - \pi(x; q, a) - \frac{\pi(y) - \pi(x)}{\varphi(q)} \right| \ll_{a, A} x \mathcal{L}^{-A}
\end{equation}
for $x < y \leqslant 2x$. To take the maximum over $y$, we use a grid of $O(\mathcal{L}^{B_3})$ points with mesh at most $x \mathcal{L}^{-B_3}$, where $B_3 > A + 3$, and we sum the estimates \eqref{eq:dyadicresult} at the grid points with $A + B_3 + 2$ in place of $A$. Between consecutive grid points we use the monotonicity of both counts; for each modulus this costs at most $O((1 + x \mathcal{L}^{-B_3})/\varphi(q))$, which is acceptable.

Finally, put $\eta := \delta/4 = \nu/128 = 2^{-56} c_7$. We discard the range $(1, x \mathcal{L}^{-A - 5}]$ by counting all integers in the progressions and using $\sum_{q \leqslant x} 1/\varphi(q) \ll \mathcal{L}$. For the remaining dyadic intervals $(t, 2t]$, we have $x^{1/2 + \eta} \leqslant t^{1/2 + \delta/2}$ for large $x$, so that the estimates above apply. Summing over these intervals, we obtain
$$
\sum_{\substack{q \leqslant x^{1/2 + \eta} \\ (q, a) = 1}} \max_{2 \leqslant y \leqslant x} \left| \pi(y; q, a) - \frac{\pi(y)}{\varphi(q)} \right| \ll_{a, A} \frac{x}{(\log x)^A}.
$$
By Appendix~\ref{app:explicit} we have $\eta \geqslant 2^{-2^{319}}$, and this proves Theorem~\ref{thm:main} and the stronger estimate in the remark following it. The estimate for $\psi(y; q, a) - y/\varphi(q)$ follows by partial summation, since the prime powers of exponent at least two contribute $\ll x^{1/2 + o(1)}$ in total by \eqref{eq:pointcost} and the divisor bound, apart from a possible prime power equal to $a$, which contributes $O_a(x^{1/2 + \eta})$, and by the prime number theorem with the classical error term.

\appendix
\section{The explicit exponent}\label{app:explicit}
In this appendix we prove that for $\gamma = 1/5$ we have
\begin{equation}\label{eq:c7bound}
c_7 > 2^{56 - 2^{319}},
\end{equation}
so that the parameters of Sections~\ref{sec:periodic}--\ref{sec:primes} satisfy $\nu = 2^{-49} c_7 > 2^{7 - 2^{319}}$ and $\eta = 2^{-56} c_7 > 2^{-2^{319}}$. Since Theorem~\ref{thm:central} remains true if $\nu$ is decreased, this also proves the last assertion of Theorem~\ref{thm:central}.

For $\gamma = 1/5$ we have $b_0 = 10^{-7}$ and $c_2 = b_0/5 = 2 \cdot 10^{-8} > 2^{-26}$. Since $\sum_{j = 3}^{7} (2j + 5) = 75$, the definition \eqref{eq:cj} gives
$$
c_7 = \frac{c_2}{2^{75} A_1^5 A_2^4 A_3^3 A_4^2 A_5},
$$
and hence
\begin{equation}\label{eq:log2c7}
\log_2 \frac{1}{c_7} < 101 + 5 \log_2 A_1 + 4 \log_2 A_2 + 3 \log_2 A_3 + 2 \log_2 A_4 + \log_2 A_5.
\end{equation}
We bound $\log_2 A_j$ by means of Lemma~\ref{lem:PeiAj} and the following estimate for the numbers $G_k$ defined in \eqref{eq:Gk}.
\begin{lemma}\label{lem:Gk}
For every $k \geqslant 1$ we have $\log_2 G_k \leqslant k^4 (7 + 4 \log_2 k)$, and for every $k \geqslant 64$ we have $\log_2 G_k \leqslant k^4 (\log_2 k + 0.255)$.
\end{lemma}
\begin{proof}
For $k = 1$ we have $n_1 = 3$ and $G_1 = 9$. Let $k \geqslant 2$. For $k \leqslant l < n_k$ we have $\binom{l}{k - 1} \geqslant k \geqslant 2$, so that
$$
\log_2\left(2 + \binom{l}{k - 1}\right) \leqslant 1 + \log_2 \binom{n_k}{k - 1} \leqslant 1 + (k - 1) \log_2 \frac{e n_k}{k - 1},
$$
and therefore
\begin{equation}\label{eq:Gkbasic}
\log_2 G_k \leqslant (n_k - k) \left( 1 + (k - 1) \log_2 \frac{e n_k}{k - 1} \right).
\end{equation}
Since $n_k = (k^3 + k^2 + 4k)/2 \leqslant 2k^3$ and $k - 1 \geqslant k/2$, we have $e n_k/(k - 1) \leqslant 4 e k^2$, and \eqref{eq:Gkbasic} gives $\log_2 G_k \leqslant 2k^3 \cdot k (\log_2(4e) + 2 \log_2 k) \leqslant k^4 (7 + 4 \log_2 k)$.

Now let $k \geqslant 64$. Polynomial division gives
$$
\frac{n_k}{k - 1} = \frac{1}{2} \left( k^2 + 2k + 6 + \frac{6}{k - 1} \right) \leqslant \frac{k^2}{2} \left( 1 + \frac{2}{k} + \frac{7}{k^2} \right) \leqslant 1.0331 \cdot \frac{k^2}{2},
$$
so that $\log_2(e n_k/(k - 1)) \leqslant 2 \log_2 k + 0.4897$. Moreover $n_k - k = (k^3 + k^2 + 2k)/2$ and $(k^3 + k^2 + 2k)(k - 1) \leqslant k^4 + k^2$. Hence \eqref{eq:Gkbasic} gives
$$
\log_2 G_k \leqslant (k^4 + k^2) \left( \log_2 k + 0.24485 \right) + \frac{k^3 + k^2 + 2k}{2} \leqslant k^4 \log_2 k + 0.255 k^4,
$$
since $(\log_2 k + 0.245)/k^2 \leqslant 0.0016$ and $(k^3 + k^2 + 2k)/(2k^4) \leqslant 0.008$ for $k \geqslant 64$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:c7bound}]
Let $t := t_j$. By Lemma~\ref{lem:PeiAj} we have
\begin{equation}\label{eq:PeiAjagain}
\log_2 A_j \leqslant \log_2(1000 t^7) + 6t + \sum_{k = 1}^{t} \left(7 + 5 \log_2 k + k + \log_2 G_k \right).
\end{equation}
By the first bound in Lemma~\ref{lem:Gk}, each summand is at most $k^4 (14 + 4 \log_2 k)$. For $1 \leqslant j \leqslant 4$ we have $t \leqslant t_4 = 2^{15}(2^{16} - 1) < 2^{31}$, and so the sum in \eqref{eq:PeiAjagain} is at most
$$
(14 + 4 \log_2 t) \sum_{k = 1}^{t} k^4 \leqslant (14 + 4 \cdot 31) \frac{(t + 1)^5}{5} < 2^{159.8}.
$$
Hence $\log_2 A_j < 2^{160}$ for $1 \leqslant j \leqslant 4$.

For $j = 5$ we have $t = t_5 = 2^{31}(2^{32} - 1) < 2^{63}$. The summands with $k < 64$ contribute less than $2^{36}$ to \eqref{eq:PeiAjagain}, and the first two terms in \eqref{eq:PeiAjagain} are less than $2^{66}$. For $k \geqslant 64$, the second bound in Lemma~\ref{lem:Gk} shows that each summand is at most $k^4 (\log_2 k + 0.256)$. Hence
$$
\log_2 A_5 < 2^{67} + (\log_2 t + 0.256) \frac{(t + 1)^5}{5} < 2^{67} + \frac{63.256}{5} \cdot 2^{315} < 2^{318.67}.
$$
Inserting these bounds into \eqref{eq:log2c7}, we obtain
$$
\log_2 \frac{1}{c_7} < 101 + 14 \cdot 2^{160} + 2^{318.67} < 2^{319} - 56,
$$
which is \eqref{eq:c7bound}.
\end{proof}

\begin{remark*}
The bound $\log_2 A_j \leqslant 2^{16 \cdot 2^j}$ of Lemma~\ref{lem:PeiAj} gives only $\log_2 A_5 \leqslant 2^{512}$, and the bound $2^{-s} \varepsilon_{s - 2} \geqslant 2^{-2^{2^{s + 3}}} \min(c, \gamma)$ of [\cite{Pei}, Corollary C.1] would lead to $\eta = 2^{-2^{1025}}$. A numerical evaluation of the recursion in [\cite{Pei}, Appendix C] gives slightly smaller values than above, namely $\log_2 A_1 < 5087$, $\log_2 A_2 < 3.2 \cdot 10^{10}$, $\log_2 A_3 < 2^{76.5}$, $\log_2 A_4 < 2^{157.6}$ and $\log_2 A_5 < 2^{318.64}$, which do not change the final exponent. The exponent is dominated by the factor $A_5$, which enters through the application of Theorem~\ref{thm:Pei} with $s = 7$ in the last step of the induction of Section~\ref{sec:uniformity}.
\end{remark*}

\section*{AI declaration}
Claude Opus 5.5 (Anthropic) was used in checking the proofs in \cite{Pouly} and \cite{Pei}, numerical calculations and in the preparation of the manuscript, including language editing and formatting.

\bibliographystyle{plain}
\bibliography{bib}

@article{BFI,
  title={Primes in arithmetic progressions to large moduli},
  author={Bombieri, E. and Friedlander, J. and Iwaniec, H.},
  journal={Acta Math.},
  year={1986},
  pages={203--251},
  volume = {156},
  number = {3--4},
}

@article{BFI2,
  title={Primes in arithmetic progressions to large moduli. {II}},
  author={Bombieri, E. and Friedlander, J. and Iwaniec, H.},
  journal={Math. Ann.},
  year={1987},
  pages={361--393},
  volume = {277},
  number = {3},
}

@article{BFI3,
  title={Primes in arithmetic progressions to large moduli. {III}},
  author={Bombieri, E. and Friedlander, J. and Iwaniec, H.},
  journal={J. Amer. Math. Soc.},
  year={1989},
  pages={215--224},
  volume = {2},
  number = {2},
}

@article{MaynardLargeModuliI,
  title={Primes in Arithmetic Progressions to Large Moduli {I}: Fixed Residue Classes},
  author={Maynard, J.},
  journal={Mem. Amer. Math. Soc.},
  year={2025},
  volume = {306},
  number = {1542},
}

@article{Polymath8a,
  title={New equidistribution estimates of {Z}hang type},
  author={Polymath, D. H. J.},
  journal={Algebra \& Number Theory},
  year={2014},
  pages={2067--2199},
  volume = {8},
}

@article{FouvryA1,
  title={Autour du théorème de {B}ombieri--{V}inogradov},
  author={Fouvry, É.},
  journal={Acta Math.},
  year={1984},
  pages={219--244},
  volume = {152},
  number = {3--4},
}

@article{FouvryRadziwill1,
  title={Level of distribution of unbalanced convolutions},
  author={Fouvry, É. and Radziwiłł, M.},
  journal={Ann. Sci. Éc. Norm. Supér. (4)},
  year={2022},
  pages={537--568},
  volume = {55},
  number = {2},
}

@article{FouvryIwaniec,
  title={Primes in arithmetic progressions},
  author={Fouvry, É. and Iwaniec, H.},
  journal={Acta Arith.},
  year={1983},
  pages={197--218},
  volume = {42},
}

@article{BombieriBV,
  title={On the large sieve},
  author={Bombieri, E.},
  journal={Mathematika},
  year={1965},
  pages={201--225},
  volume = {12},
}

@article{VinogradovBV,
  title={The density hypothesis for {D}irichlet ${L}$-series},
  author={Vinogradov, A. I.},
  journal={Izv. Akad. Nauk SSSR Ser. Mat.},
  year={1965},
  pages={903--934},
  volume = {29},
}

@incollection {ElliottHalberstam,
    AUTHOR = {Elliott, P. D. T. A. and Halberstam, H.},
     TITLE = {A conjecture in prime number theory},
 BOOKTITLE = {Symposia Mathematica, Vol. IV (INDAM, Rome, 1968/69)},
     PAGES = {59--72},
 PUBLISHER = {Academic Press, London},
      YEAR = {1970},
}

@ARTICLE{LRBMultilinear1,
       author = {Li, R.},
        title = "{Primes in arithmetic progressions to large moduli with multilinear weights}",
      journal = {arXiv e-prints},
         year = 2026,
          eid = {arXiv:2611.29075},
        pages = {arXiv:2611.29075. See also \href{https://hexagonmath.org/2612.01824v1}{Hexagon:2612.01824v1}},
          doi = {10.48550/arXiv.2611.29075},
archivePrefix = {arXiv},
       eprint = {2611.29075},
 primaryClass = {math.GM},
       adsurl = {https://scixplorer.org/abs/2026arXiv261129075L}
}

@article {ClaudeI3,
    AUTHOR = {Claude Opus 5.5},
     TITLE = {\href{https://runbolicarey.com/assets/ai4math/Claude_I3.pdf}{Type-I$_3$ estimates for general moduli beyond $x^{1/2}$ with a fixed residue class}},
   JOURNAL = {},
  FJOURNAL = {},
    VOLUME = {},
      YEAR = {2026},
    NUMBER = {},
     PAGES = {},
      ISSN = {},
   MRCLASS = {},
  MRNUMBER = {},
MRREVIEWER = {},
       DOI = {},
       URL = {},
}

@article{Pouly,
  title={Primes in a fixed residue class beyond the square root},
  author={Pouly, B.},
  journal={Hexagon},
  year={2026},
  pages={\href{https://hexagonmath.org/2612.08760v1}{Hexagon:2612.08760v1}},
}

@article{Pei,
  title={Higher Gowers Uniformity of the Primes with Power Savings},
  author={Pei, Z.},
  journal={Hexagon},
  year={2026},
  pages={\href{https://hexagonmath.org/2612.08435v1}{Hexagon:2612.08435v1}},
}

@article{Thrubwell,
  title={Determinant equations in primes},
  author={Thrubwell, N.},
  journal={Hexagon},
  year={2026},
  pages={\href{https://hexagonmath.org/2612.03390v1}{Hexagon:2612.03390v1}},
}

@article{DFI97,
  title={Bilinear forms with {K}loosterman fractions},
  author={Duke, W. and Friedlander, J. and Iwaniec, H.},
  journal={Invent. Math.},
  year={1997},
  pages={23--43},
  volume = {128},
}

@article{BettinChandee,
  title={Trilinear forms with {K}loosterman fractions},
  author={Bettin, S. and Chandee, V.},
  journal={Adv. Math.},
  year={2018},
  pages={1234--1262},
  volume = {328},
}

@book{IwaniecKowalski,
  title={Analytic Number Theory},
  author={Iwaniec, H. and Kowalski, E.},
  series={Amer. Math. Soc. Colloq. Publ.},
  volume={53},
  publisher={American Mathematical Society, Providence, RI},
  year={2004},
}

@book{LidlNiederreiter,
  title={Finite Fields},
  author={Lidl, R. and Niederreiter, H.},
  edition={Second},
  series={Encyclopedia of Mathematics and its Applications},
  volume={20},
  publisher={Cambridge University Press, Cambridge},
  year={1997},
}
\end{document}